\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[margin=1.07in,headheight=15pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{fancyhdr,xcolor,enumitem}
\definecolor{ink}{RGB}{20,58,90}
\usepackage[colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,
 pdftitle={Overlap distributions and ultrametricity in long-range Ising spin glasses},
 pdfauthor={Tom Light}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\Law}{\mathcal L}
\newcommand{\cF}{\mathcal F}

\newcommand{\one}{\mathbf 1}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\ex}[1]{\E\left\langle #1\right\rangle}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\mathrm d}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Lip}{Lip}

\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}

\newcommand{\mix}{\mathsf M}
\newcommand{\same}{\mathsf S}
\newcommand{\diff}{\mathsf D}
\newcommand{\base}{\mathsf P}

\DeclareMathOperator*{\argmax}{arg\,max}

\newcommand{\delt}{\varepsilon}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Overlap distributions and ultrametricity\\[3pt] in long-range Ising spin glasses\par}
\vspace{.7em}
{\large Tom Light\par}
\vspace{.25em}
{\small December 31, 2026\par}
\end{center}

\begin{abstract}
We study the Dyson hierarchy and the one-dimensional Kotliar--Anderson--Stein ring with Gaussian bond variances of exponent $1<\rho<2$. Using the spatial estimate of Franz, Parisi and Ricci-Tersenghi, we prove that the overlap array has a unique limiting law at every positive temperature, with or without an independent Gaussian field. The absolute overlaps are ultrametric. We recover their distribution from fractional moments of the partition function and give a finite approximation with a computable Wasserstein error bound. Using also the marked-pair estimate of the same authors, we show that at least $cT\log(1/T)$ probability lies outside any single atom at low temperature $T$. We identify the first-order distribution away from one as a limit of Gaussian surface integrals over ground-state ties. In a separate limit, as $\rho$ decreases to one after the thermodynamic limit, the rescaled law away from one converges to the zero-temperature Sherrington--Kirkpatrick Parisi measure. Whether the averaged law has a continuous component at fixed $\rho$ and fixed low temperature remains open.
\end{abstract}

\section{The overlap law}\label{sec:intro}
Two equilibrium configurations of a spin glass are sampled independently in the same random environment. Their overlap is the average of the sitewise products of the spins. For two long-range Ising models, Franz, Parisi and Ricci-Tersenghi \cite[Theorem 1]{FPRT} proved that at low temperature the squared overlap has variance of order $T$. They asked in Section~9 whether the overlap law has a unique infinite-volume limit, whether the overlaps are ultrametric and what form the distribution $P(q)$ takes.

We prove uniqueness in law and ultrametricity of the absolute overlaps. To determine the probability of an interval, we introduce a weak independent field and vary the order $x$ of a fractional moment of the partition function. The resulting response gives the integral of the overlap quantile over the ranks from $x$ to one. We use this identity both to recover the law at fixed parameters and to study two limiting regimes. We write $P$ for the signed overlap distribution averaged over the disorder, and $\mu$ for the corresponding distribution of the absolute overlap. Section~\ref{edge:random} treats the random conditional distribution.

\subsection{Models and notation}
Both models have sites $V_N=\{0,\ldots,N-1\}$, $N\ge2$. On the ring $d(i,j)$ is the shorter circular distance. In the hierarchy, $N$ is a power of two and $d(i,j)$ is the size of the smallest aligned dyadic block containing $i,j$. Fix $1<\rho<2$, $0<T<\infty$, $\beta=1/T$, and $H\ge0$. Set
\[
 v_{ij}=\begin{cases}
 d(i,j)^{-\rho}&\text{on the ring},\\
 d(i,j)^{-\rho}-(2N)^{-\rho}&\text{in the hierarchy}.
 \end{cases}
\]
For $\sigma\in\{-1,1\}^{V_N}$ define
\begin{equation}\label{eq:model}
 h_g(\sigma)=\beta\sum_{i<j}\sqrt{v_{ij}}\,g_{ij}\sigma_i\sigma_j
                    +\beta H\sum_i g_i\sigma_i,\qquad
 Z_N(g;y)=\sum_\sigma e^{h_g(\sigma)+y\cdot\sigma}.
\end{equation}
All coordinates of $g$ are independent standard Gaussians. Given $g$, sample independent configurations $\sigma^a$ from the Gibbs law proportional to $e^{h_g}$. Write $\av{\cdot}$ for Gibbs expectation, including independent replicas when appropriate. Denote the joint expectation over $g$ and the replicas by $\E_\base$. Write
\[
 q_{ab}=N^{-1}\sum_i\sigma_i^a\sigma_i^b,\qquad
 q_{ab,B}=|B|^{-1}\sum_{i\in B}\sigma_i^a\sigma_i^b.
\]

\subsection{Recovering the distribution}
For a probability measure $\mu$ on $[0,1]$ we use the quantile
$Q(u)=\inf\{r:\mu([0,r])\ge u\}$ for $0<u<1$. All temperatures refer to the energy units of \eqref{eq:model}.
For $0<x<1$ and $t>0$, let $z$ be an independent vector of standard Gaussian variables and put
\begin{align}
 D_N(x,t)&=\frac1{Nx}\E_g\log\E_z
   \left(\frac{Z_N(g;\sqrt t\,z)}{Z_N(g;0)}\right)^x,\label{eq:response}\\
 B_N(x,t)&=1-\frac{2D_N(x,t)}{t}.\label{eq:B}
\end{align}
In particular, $t$ is a variance in exponent units. The partition ratio is raised to the power $x$ before integration in $z$. Let
\[
 C_\rho=8\left(1+\frac1{2-\rho}+\frac1{\rho-1}\right).
\]
Define a function using only the parameters of \eqref{eq:model} and finite Gaussian integrals,
\begin{equation}\label{eq:inf}
 \boxed{\displaystyle
 A(x)=\inf_{\substack{m=2^k,\ k\ge1\\ t\in\mathbb Q,\ t>0}}
 \left\{B_m(x,t)+\frac{2C_\rho\beta^2m^{1-\rho}}{t}\right\},\quad 0<x<1.}
\end{equation}
The endpoint values are defined by continuity. The use of dyadic sizes in this calculation applies also to the ring.

\begin{thm}\label{thm:formula}
In both models, along all admissible volumes the law of $|q_{12}|$ under $\E_\base$ converges to a probability measure $\mu$ on $[0,1]$. Write $Q$ for its increasing quantile. Then
\begin{equation}\label{eq:tail}
 A(x)=\int_x^1 Q(u)\,\dd u
     =\lim_{t\downarrow0}\lim_{N\to\infty}B_N(x,t),\qquad 0<x<1 .
\end{equation}
More generally, $B_N(x,t_N)\to A(x)$ whenever $t_N\to0$ and $Nt_N\to\infty$. The function $A$ is concave, nonincreasing and $1$-Lipschitz. For $r\in[0,1]$ let
\begin{equation}\label{eq:inverse}
 J_r=\argmax_{0\le x\le1}\{A(x)+rx\}.
\end{equation}
The distribution function and the atom at $r$ are given by
\[
 \boxed{\displaystyle\mu([0,r])=\max J_r,\qquad
          \mu(\{r\})=\max J_r-\min J_r.}
\]
The signed overlap law $P$ is
\begin{equation}\label{eq:signed}
 P=\begin{cases}
 \mu,&H>0,\\
 (\mu+\check\mu)/2,&H=0,
 \end{cases}
 \qquad \check\mu(E)=\mu(-E).
\end{equation}
\end{thm}

For example, in the case of two masses $w,1-w$ at $a<b$, $A(x)$ is $(w-x)a+(1-w)b$ up to $w$ and $(1-x)b$ thereafter. A gap in the support gives a jump of $Q$ and hence a corner of $A$. An atom gives a linear segment of $A$. These statements are exact even when other parts of the measure are singular. Section~\ref{sec:error} gives an error bound for finite evaluations of \eqref{eq:inf}.

\subsection{The array of overlaps}
Write $q^{[n]}=(q_{ab})_{1\le a<b\le n}$ and use the same convention for other arrays. We consider simultaneous convergence of every finite subarray under the joint law of the Gaussian variables and replicas. The following theorem concerns the physical system \eqref{eq:model}, with the additional field $y$ set to zero.

\begin{thm}\label{thm:main}
For each model and fixed $(\rho,T,H)$ as above, $(q_{ab})$ has a unique limiting law. Write $R$ for an array with this law, $U_{ab}=|R_{ab}|$, $\mu=\Law(U_{12})$, and $\cF_n=\sigma(R^{[n]})$. The following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em,itemsep=3pt]
\item For $1\le i\le n$ and $n\ge2$,
\begin{equation}\label{eq:gg}
 \Law(U_{i,n+1}\mid\cF_n)=\frac{\mu}{n}+
               \frac1n\sum_{\substack{j\le n\\ j\ne i}}\delta_{U_{ij}}.
\end{equation}
Almost surely $U_{12}\ge\min(U_{13},U_{23})$. The law of $U$ is determined by $\mu$.
\item If $H>0$, then $R=U$ almost surely. If $H=0$, then
\[
 (R_{ab})\ \stackrel{\rm law}{=}\ (\varepsilon_a\varepsilon_b U_{ab}),
\]
where the $\varepsilon_a$ are independent fair signs independent of $U$.
\item For every bounded set of Gaussian field strengths and all sufficiently small $T>0$,
$\Var(U_{12}^2)\asymp T$, uniformly on that set. For every continuous $f$ on $[0,1]$,
\begin{equation}\label{eq:third}
 \lim_{N\to\infty}\Var\big(\av{f(|q_{12}|)}\big)=\tfrac13\Var(f(U_{12})).
\end{equation}
\end{enumerate}
\end{thm}

In particular, the information in the one-variable function $A$ determines the entire signed array. The convergence concerns the law under averaging. At low temperature, the conditional law for a given sample fluctuates even along well separated sizes, as shown in Appendix~\ref{sec:size}.

\subsection{Shape of the distribution}
Fix the exponent $\rho$ and take the thermodynamic limit. Write $\mu_T$ for the absolute overlap law at temperature $T$. For bounded $H$, Theorem~\ref{thm:levels} shows that for every integer $k$ there exist $k$ disjoint closed intervals in $[0,1)$ that each receive probability at least $T$ for all sufficiently small $T$. The intervals and the temperature threshold may depend on $k$. It follows that the number of support points tends to infinity on cooling. Corollary~\ref{cor:outside} gives the stronger bound
\[
 \inf_{r\in[0,1]}\big(1-\mu_T(\{r\})\big)\ge cT\log(1/T).
\]
For fixed $H$, Theorem~\ref{thm:first} identifies the locally finite limit $\Lambda$ of $T^{-1}\mu_T$ on $[0,1)$. The same limit holds if the size tends to infinity and the temperature to zero at arbitrary relative speeds. The measure $\Lambda$ has infinite total mass, but $\int (1-r^2)\,\dd\Lambda$ is finite and positive. We compute it and the other weighted moments by comparing finite systems at configurations tied for maximal energy.

A different limit gives a smooth distribution away from one. Let
\[
 S_\rho=\lim_{N\to\infty}\sum_{j\ne i}v_{ij}=
 \begin{cases}
 2\zeta(\rho)&\text{on the ring},\\
 [2(2^{\rho-1}-1)]^{-1}&\text{in the hierarchy}.
 \end{cases}
\]
The ring has two sites at each fixed distance in the limit. The hierarchical shell of distance $2^j$ contains $2^{j-1}$ sites, and the total subtraction in a row tends to zero. For fixed $T>0$ and bounded $H$, Theorem~\ref{edge:main} gives
\[
 \frac{\sqrt{S_\rho}}{T}\,\mu_{\rho,T,H}([0,r])\longrightarrow \gamma_*(r)
 \qquad(0\le r<1,\ \rho\downarrow1)
\]
after the thermodynamic limit. Here $\mu_{\rho,T,H}=\mu$ displays all three parameters and $\gamma_*$ is the zero-temperature Parisi minimizer of the Sherrington--Kirkpatrick (SK) model. The Stieltjes measure $\dd\gamma_*$ has a smooth density of full support on $[0,1)$ by Hong-Bin Chen \cite[Theorem 1.3]{HBC}. Theorem~\ref{edge:positive} describes temperatures growing in proportion to $\sqrt{S_\rho}$.

These results quantify the mass away from the peak in \cite[Figure 13]{FPRT}. They leave open the existence of a non-atomic component at each fixed low temperature and exponent. In particular a family of finite discrete distributions may have increasingly many support points and converge to a smooth law.

\subsection{Inputs and organization}
\paragraph{External input.}
For Theorem~\ref{thm:formula} the only spatial input is \cite[Lemma 1.3, Eq.~(6.3)]{FPRT}. For every circular interval or aligned dyadic window $B$ of length $L$ it gives
\begin{equation}\label{eq:window}
 \E_\base(q_{12,B}-q_{12})^2\le W_\rho T L^{-\gamma},
 \qquad
 \gamma=1-\rho/2,\quad
 W_\rho=\frac{16384}{\sqrt{(1-2^{-\rho})2^{1-\rho}}(1-2^{-\gamma})}.
\end{equation}
The displayed constant follows by summing the geometric series after \cite[Eq.~(B.12)]{FPRT}. The proof of Theorem~\ref{thm:formula} only needs convergence to zero uniformly in $N$ as $L$ increases at fixed parameters. The low-temperature variance bound in \cite[Theorem 1]{FPRT} separately implies that $\mu$ is nondegenerate there.

The marked-pair estimate \cite[Lemma 1.6]{FPRT} enters only in the analysis of cooling at fixed exponent in Sections~\ref{sec:low} and~\ref{sec:joint}. We state its normalization in \eqref{eq:small}. The results on the summability threshold in Sections~\ref{edge:sec1}--\ref{edge:ident} use the spatial estimate and a separate comparison argument.

\paragraph{Relation to earlier work.}
Numerical studies tested ultrametricity in related power-law models at zero field \cite{KH} and in a field \cite{KJKH}. On the rigorous side, the prediction rule \eqref{eq:gg} is the extended Ghirlanda--Guerra identity \cite{GG}. Panchenko's theorem \cite{Pan} converts the identities into ultrametricity for a Gram array. The difficulty here is to obtain all the identities for the physical overlaps, without retaining a perturbation. We use the Gaussian disorder seen from one replica, as in the work of Pei \cite{Pei} on stationarity and uniqueness for a single sample. We also use the joint concavity of the ordinary pressure in the interaction variances proved by Pei \cite{PeiVar}. Prescribing finitely many of its coordinates and eliminating auxiliary spins allows us to test every even power of the overlap. Positive bond variance at every fixed separation is important for this argument. The local overlap limits for high-dimensional short-range models in \cite{ALMP,GoelLocal} concern a different geometry.

\paragraph{Proof strategy.}
The logarithm of a fractional moment also appears in the one-step case of enriched free energies \cite{MP}. We interpret the derivative in $t$ by sampling pairs in two ways. They can share the same tilted field, with probability $1-x$, or use independent tilted fields, with probability $x$. We prove three facts.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=3pt]
\item For vanishing extra fields the mixture of these pairs has the same limiting law of absolute overlaps in any fixed window as the physical system. The key is an identity for the density of the disorder viewed from a single spin sample.
\item In a range of variances tending to zero, the physical window estimate transfers to the mixture on the whole volume. With extra arbitrarily small Gaussian terms, the overlap and the indicator of sharing the field satisfy joint Ghirlanda--Guerra identities. Ultrametricity then assigns the shared pairs to precisely the upper fraction $1-x$.
\item Concavity in the field variance extends the resulting lower bound to larger variances. The local comparison from the first step bounds the shared fraction from above. This yields the thermodynamic formula and its finite-volume bounds.
\end{enumerate}

Sections~\ref{sec:sampling}--\ref{sec:thermo} prove Theorem~\ref{thm:formula}. Section~\ref{sec:signs} proves Theorem~\ref{thm:main} for the unperturbed physical array. Sections~\ref{edge:random} and~\ref{edge:ends} describe sample fluctuations and bound the support. Section~\ref{sec:error} gives the finite approximation. Appendices~\ref{sec:size}--\ref{sec:chaos} examine changes of size, vanishing fields and correlated disorder.
\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section{Sampling under a fractional moment}\label{sec:sampling}
We first give estimates for a finite spin system. Allow independent groups of standard Gaussian coordinates $g,z$ and an exponent
\[
 h(\sigma)=\sum_e b_e g_e\chi_e(\sigma)+\sum_e d_e z_e\chi_e(\sigma),
 \qquad \chi_e(\sigma)=\prod_{i\in e}\sigma_i .
\]
Features can repeat and can include an empty product. Write $Z$ for the partition function, $G_{g,z}$ for the Gibbs law, and
\[
 J(g)=\E_z Z(g,z)^x,\qquad
 \nu_g(\dd z)=Z(g,z)^x\,\dd\gamma(z)/J(g),\qquad
 F=\frac1{Nx}\E_g\log J(g).
\]
Here $\gamma$ denotes standard Gaussian measure in the appropriate dimension, distinguished by its argument from the exponent in \eqref{eq:window}. We call $F$ the pressure per spin. For the physical common variables and a private site field as in \eqref{eq:response}, the difference between this pressure and its value at $t=0$ is $D_N(x,t)$. The common disorder $g$ is drawn without tilting. A single sample consists of $z$ drawn from $\nu_g$ followed by $\sigma$ drawn from $G_{g,z}$. For a pair of samples, $\same$ uses the same draw of $z$ for both spins and $\diff$ uses two independent draws from $\nu_g$, always conditional on the common disorder. Define
\begin{equation}\label{eq:mix}
 \mix=(1-x)\same+x\diff.
\end{equation}
All three laws include the average over $g$. For one-sample expectations we write $\E_1$. When $z$ does not occur in the exponent, both pair laws reduce to ordinary physical sampling for the given common amplitudes.

\begin{lem}\label{lem:derivative}
For a common coordinate of variance $b_e^2$ and a private coordinate of variance $d_e^2$,
\begin{align}
 \partial_{b_e^2} F
   &=\frac1{2N}\big(1-\E_\mix\chi_e(\sigma^1)\chi_e(\sigma^2)\big),\label{eq:common}\\
 \partial_{d_e^2} F
   &=\frac1{2N}\big(1-(1-x)\E_\same\chi_e(\sigma^1)\chi_e(\sigma^2)\big).\label{eq:private}
\end{align}
Each derivative lies in $[0,1/(2N)]$. The function $t\mapsto D_N(x,t)$ is concave. In particular
\begin{equation}\label{eq:slope}
 B_N(x,t)=\frac1t\int_0^t (1-x)\E_{\same,s}q_{12}\,\dd s
\end{equation}
is nondecreasing in $t$. Here $\same,s$ uses the extra site field of variance $s$ in \eqref{eq:response}.
\end{lem}
\begin{proof}
Differentiate the finite sums and integrate by parts. For a common coordinate, the logarithmic derivative of $\nu_g$ contributes $x b_e(\langle\chi_e\rangle-\int\langle\chi_e\rangle\,\dd\nu_g)$ when differentiating in $g_e$. For a private coordinate, integration in $z_e$ differentiates the numerator $Z^x$ but leaves $J(g)$ fixed. These two rules yield \eqref{eq:common} and \eqref{eq:private}. Each replica product has expectation equal to an average of squares of conditional means. The formulas extend to zero variance by continuity. For fixed system size all derivatives used here are justified on bounded amplitude sets by Gaussian integrability of polynomials times exponentials of linear growth, with Jensen's inequality giving a lower bound on $J(g)$.

We record the concentration underlying concavity. Gauging the disorder by one sampled configuration is related to the method of Pei \cite{Pei}. Define
\[
 Y=\big((g_e\chi_e(\sigma))_e,(z_e\chi_e(\sigma))_e\big).
\]
Conditional on the sampled $\sigma$, the density of $Y=(y,w)$ is proportional to
\begin{equation}\label{eq:gauge}
 \exp\big\{-\tfrac12\|(y,w)\|^2+b\cdot y+d\cdot w
               -(1-x)\log Z(y,w)-\log J(y)\big\}.
\end{equation}
To see this, flip each Gaussian coordinate by its spin product and relabel all configurations by multiplication by $\sigma$. The partition function is unchanged. In $J$ the private coordinate flips are absorbed by the Gaussian integral. The density is independent of $\sigma$. Both logarithms are convex by the log-sum-exp inequality and H\"older's inequality. Brascamp--Lieb \cite{BL} therefore gives
\begin{equation}\label{eq:BL}
 \Var_1 f(Y)\le \E_1\|\nabla f(Y)\|^2 .
\end{equation}

For the site probe write $a=\sqrt t$, $V=z\cdot\sigma$, and use subscripts on variances to indicate conditional laws. Differentiating in $a$ gives
\[
 N F_{aa}=(1-x)\E\Var_{G_{g,z}} V
                    +x\E\Var_{z,\sigma\mid g}V .
\]
The second expected variance is at most $N$ by \eqref{eq:BL}. For the first, condition under $\same$ on both spins. The negative log density in $(g,z)$ consists of the Gaussian quadratic, a linear function, $(2-x)\log Z$ and $\log J$. Its Hessian dominates the identity. Simultaneously flipping all Gaussian coordinates by the spin products of $\sigma^1\sigma^2$ exchanges the two configurations in the exponent and reverses $z\cdot(\sigma^1-\sigma^2)$. This variable has conditional mean zero. Brascamp--Lieb applied under this conditioning gives
\[
 \E\Var_{G_{g,z}}V=\tfrac12\E_\same\big[(z\cdot(\sigma^1-\sigma^2))^2\big]
 \le N(1-\E_\same q_{12}).
\]
Thus $F_{aa}\le 1-(1-x)\E_\same q_{12}=F_a/a$ for $a>0$. In fact $\partial_t^2 F=(F_{aa}-F_a/a)/(4a^2)\le0$. This proves concavity and \eqref{eq:slope} follows from \eqref{eq:private}.
\end{proof}

\begin{lem}\label{lem:lipschitz}
For a Lipschitz function $f$ of the gauged coordinates $Y$, changing the vector of amplitudes from $a=(b,d)$ to $\tilde a$ changes $\E_1 f(Y)$ by at most $\Lip(f)\|a-\tilde a\|_2$.
\end{lem}
\begin{proof}
Interpolate linearly and put $V=(\tilde a-a)\cdot Y$. At fixed Gaussians and spins $Y$ does not depend on the amplitudes. The derivative is
\[
 (1-x)\E\Cov_{G_{g,z}}(f,V)+x\E\Cov_{z,\sigma\mid g}(f,V).
\]
Each term before weighting is bounded by the product of the joint standard deviations, by conditional Cauchy--Schwarz and total variance. Apply \eqref{eq:BL}.
\end{proof}

\section{The local law under vanishing extra interactions}\label{sec:local}
In addition to the physical common coordinates in \eqref{eq:model}, allow common and private Gaussian terms with total variance $N\delta_N$, where $\delta_N\to0$. We require their coordinate lists and amplitudes to be invariant under the site translations used below. We also require that the sum of their variances meeting any single site tends to zero uniformly in the site. These conditions hold for the site probe and for the auxiliary Gaussian terms used in Section~\ref{sec:marks}. Keep $0<x<1$ fixed.

\begin{prop}\label{prop:local}
For every fixed finite set $I$ of sites, write $X_I=\prod_{i\in I}\sigma_i^1\sigma_i^2$. If $|I|$ is even, then $\E_\base X_I$ converges and
\begin{equation}\label{eq:local}
 \E_\mix X_I-\E_\base X_I\longrightarrow0 .
\end{equation}
When $H>0$ this holds also for odd $|I|$. In particular the two laws of $|q_{12,B}|$ approach the same limit for every fixed window $B$. For $H>0$ the conclusion holds for $q_{12,B}$ itself.
\end{prop}

We give the details because applying a global perturbation of vanishing variance per site can change the law of a pair sampled from the same field. The mixture in \eqref{eq:local} is essential.

\subsection{A marginal density of the common coordinates}
Translate sites by addition modulo $N$ on the ring and by bitwise exclusive-or on the hierarchy. Fix a finite list $D$ of physical singletons and pairs whose labels lie in a fixed initial interval. For $w$ Lipschitz on $\R^D$, let $\bar w$ be the average of $w(Y_D)$ over the $N$ translations, with the order of the list preserved. Any given coordinate occurs in at most $2|D|$ translates, since the image of one endpoint fixes the translation. Cauchy--Schwarz gives
\[
 \Lip(\bar w)\le \sqrt{2|D|/N}\,\Lip(w).
\]
Translation invariance and Lemma~\ref{lem:lipschitz} show that the change in $\E_1 w(Y_D)$ due to all extra terms is at most $\sqrt{2|D|\delta_N}\,\Lip(w)$.

\begin{lem}\label{lem:block}
On splitting a size $N$ system into consecutive independent size $m$ systems, with $m$ admissible and dividing $N$, the sum of absolute changes in the physical bond variances in exponent units is at most
\begin{equation}\label{eq:block}
 C_\rho\beta^2N m^{1-\rho}.
\end{equation}
For arbitrary $N\ge2m$ on the ring use full blocks and delete bonds meeting the remainder. The bound then has an additional term $O_\rho(\beta^2m)$. Consequently $\E_1 w(Y_D)$ has a unique limit for each bounded Lipschitz $w$, shared with the unperturbed system.
\end{lem}
\begin{proof}
On the ring, the bonds of distance greater than $m$ cost at most $\beta^2 N m^{1-\rho}/(\rho-1)$. For $r\le m$, at most $2r$ bonds of distance $r$ cross a given cut along their shorter arcs. Closing each block into a ring changes at most $r$ bonds of new distance $r<m/2$, each by at most $\beta^2 r^{-\rho}$. Use $\sum_{r\le m}r^{1-\rho}\le m^{2-\rho}/(2-\rho)$. A remainder of fewer than $m$ sites costs the stated extra term by bounded row sums. In the hierarchy a row outside its block has sum at most $\beta^2m^{1-\rho}/[2(2^{\rho-1}-1)]$ by summing dyadic shells. Each squared amplitude inside changes by at most $\beta^2(2m)^{-\rho}$. These estimates give \eqref{eq:block}.

By $(\sqrt a-\sqrt b)^2\le|a-b|$ for $a,b\ge0$, Lemma~\ref{lem:lipschitz} bounds the change in the average test by $O_{D,w,\rho,\beta}((m^{1-\rho}+m/N)^{1/2})$. In the split system its expectation differs from the size $m$ expectation by $O_{D,w}(1/m+m/N)$ on the ring, accounting for translates crossing cuts. In the hierarchy the equality is exact once the labels lie in the first block. Compare any two large volumes with the same size $m$ and then let $m\to\infty$. The comparison with the extra terms above proves the last assertion.
\end{proof}

For a function $f$ of the spins of a single sample, a same-field pair, or a different-field pair, let $K_D(f,u)$ denote the density relative to standard Gaussian measure of the measure $\E[f\,\one_{\{Y_D\in\dd u\}}]$, using the first spin for the gauge. In the finite spin sum it is computed by substituting
\begin{equation}\label{eq:pin}
 g_e=u_e\chi_e(\sigma^1),\qquad e\in D,
\end{equation}
in every probability factor, including each $J(g)$, and integrating the remaining coordinates. This follows by a change of variables in each summand. The mass $K_D(1,u)$ only involves the first sample.

For clarity, the weight of a group of $k=1$ or $2$ specified spins sharing one private field, conditional on $g$, is
\begin{equation}\label{eq:group}
 \frac{\int Z(g,z)^{x-k}\exp\{\sum_{a=1}^k h(\sigma^a)\}\,\dd\gamma(z)}
      {J(g)}.
\end{equation}
Use the product of two such weights with $k=1$ under $\diff$. A change of the exponent bounded in absolute value by $c$ changes a product for $n$ spins by a factor in $[e^{-2nc},e^{2nc}]$. Indeed each numerator has logarithmic change at most $(2k-x)c$, and each denominator at most $xc$. At $u=0$ the weights in the sum are ordinary probabilities. In particular, with $c(u)=\sum_{e\in D}|b_eu_e|$, the difference between the kernels at $u$ and $v$ is bounded for $|f|\le1$ by
\[
 e^{2nc(v)}\big(e^{2nc(u-v)}-1\big).
\] Thus the kernels for $|f|\le1$ are uniformly bounded and equi-Lipschitz on compact sets of $u$ for fixed $D$. The same bounds hold under translations.

\begin{lem}\label{lem:mass}
For $u_N\to u$, $K_D(1,u_N)$ converges, with the same limit under the extra terms and at zero extra amplitudes. For $k$ disjoint translates $D_j$ of a fixed list $D$ and a spin test $|f|\le1$ in any of the three sampling laws, one has
\begin{equation}\label{eq:restore}
 \left|k^{-1}\sum_{j=1}^k K_{D_j}(f,0)-\E f\right|
 \le C_D\eta+\frac{2\Lip(w_\eta)}{\sqrt{k}},\qquad 0<\eta<1 .
\end{equation}
Here $w_\eta$ is any nonnegative Lipschitz function supported in the $\eta$-ball around zero with standard Gaussian integral one.
\end{lem}
\begin{proof}
Average the mass over an $\eta$-ball about $u$ against a Lipschitz probability density relative to Gaussian measure. Lemma~\ref{lem:block} gives convergence for fixed $\eta$. The approximation error is $O_D(\eta+\|u_N-u\|)$ on a fixed compact neighborhood of $u$. This proves the first assertion. For \eqref{eq:restore}, the averaged test $k^{-1}\sum_j w_\eta(Y_{D_j})$ has variance at most $\Lip(w_\eta)^2/k$ by disjointness and \eqref{eq:BL}. Its expectation differs from one by $O_D(\eta)$ since $K_{D_j}(1,0)=1$. Use Cauchy--Schwarz against $f$ and the equi-Lipschitz estimate once more. No invariance of $f$ is needed.
\end{proof}

\subsection{Removing a fixed set of sites}
Let $A_0$ be a fixed finite set of auxiliary sites disjoint from $I$. The sites are chosen from the original system. Only their incident couplings will be changed. A superscript $\circ$ denotes deletion of all interactions meeting $A_0$, including all extra terms there. One can retain independent fair spins on $A_0$.

We use the following deletion bound. Suppose an independent centered Gaussian exponent $V$ has pointwise variance at most $\epsilon$. With all other variables fixed write $R=G(e^V)$ for its partition ratio against an arbitrary spin law $G$. For $k\ge1$, $0\le a\le1$, Jensen's inequality gives
\begin{equation}\label{eq:deletion}
 e^{-(k-a)\epsilon/2}\le
 \E_V\left[e^{\sum_{j\le k}V(\sigma^j)}R^{a-k}\right]
 \le e^{2k^2\epsilon},\qquad
 1\le\E_V R^a\le e^{a\epsilon/2}.
\end{equation}
For the first lower bound use $\E_V\log R\le\epsilon/2$. For the upper bound use $\log R\ge G(V)$ so that the remaining exponential has Gaussian variance at most $4k^2\epsilon$. The last bounds follow by Jensen's inequality. Applied to the integrals in \eqref{eq:group}, this deletes a set of private coordinates up to a factor $e^{O_k(\epsilon)}$ in either direction.

For common coordinates the denominator in \eqref{eq:group} is inside the disorder average. Insert one common coefficient at a time. In the physical coefficient $y$ of any spin product, $|\partial_y\log Z|\le1$ and $0\le\partial_y^2\log Z\le1$. The first log derivative of the numerator integrand is bounded by $2k$ and the second by $k$. After integration the log second derivative acquires a variance bounded by $4k^2$. The same estimates with bounds $1,2$ apply to the two log derivatives of $J$. Consequently a product $P$ of group probabilities with at most two replicas satisfies $|\partial_y^2 P|\le C P$ for a numerical $C$. Interpolation of the variances by Gaussian integration by parts costs $O(\epsilon)$ after summing the weights, when the sum of the deleted variances is $\epsilon$. Under a prescription \eqref{eq:pin} the sum is at most $e^{2n\sum_{e\in D}|b_eu_e|}$ by comparison with $u=0$. Thus the deletion cost is uniform in the number of prescribed zeros.

For a large fixed dyadic $M$ let $D$ consist of the physical fields on $A_0$ and the bonds incident to $A_0$ with both endpoints in a surrounding window of size $M$ in the hierarchy or $2M+1$ on the ring. Use the initial aligned block in the hierarchy and $[-M,M]$ modulo $N$ on the ring for fixed labels near zero. Translation puts the latter in a fixed initial interval. For other fixed positions translate the neighborhoods accordingly. Take $M$ large enough to contain $A_0\cup I$ well inside the ring window. The remaining physical bonds incident to $A_0$ have total variance $O_{\rho,\beta}(|A_0|M^{1-\rho})$. All extra terms meeting $A_0$ have total variance $o_N(1)$. The bounds just proved apply with $N\to\infty$ first and then $M\to\infty$.

\subsection{Reading one local moment from a density}
Eliminating auxiliary spins is a standard way to represent many-spin interactions \cite{YAK}. We choose the signs to cancel all lower-order nonconstant terms. For even $p=|I|\ge2$ use the $p$ visible spins. For odd $p$ and $H>0$, append a visible spin fixed at $+1$, with label $0'$ distinct from the sites. Write $d$ for the resulting even length. A bond to $0'$ denotes the physical field on the auxiliary spin, which has nonzero amplitude in the odd case.

Take $|A_0|=2^{d-2}$. Index its rows by $\varepsilon\in\{\pm1\}^d$ with $\varepsilon_1=1$ and $\prod_i\varepsilon_i=1$, and set $T_{\varepsilon i}=r\varepsilon_i$. Prescribe $b_eu_e=T_{\varepsilon i}$ between auxiliary and visible sites, and zero elsewhere in $D$. The nonzero prescriptions converge for each fixed finite geometry since all required amplitudes have positive limits. The product obtained by summing the auxiliary spins is
\begin{equation}\label{eq:parity}
 W_r(v)=\prod_{\varepsilon}\cosh\left(\sum_iT_{\varepsilon i}v_i\right)
       =C(r)\exp\left(\lambda(r)\prod_i v_i\right),\qquad v\in\{\pm1\}^d .
\end{equation}
Indeed multiplication of $v$ by any vector of product one permutes the rows up to reversal. Thus there are only two possible values. Moreover,
\[
 \lambda(r)=2^{d-2}d!\,[z^d]\log\cosh z\, r^d+O_d(r^{d+2}).
\]
To see this, take the coefficient of the product of all the signs in $\log W_r$. The first possible power uses each variable exactly once. The coefficient is nonzero since the alternating Taylor coefficients of $\tanh z$ are nonzero, by the recursion from $(\tanh z)'=1-\tanh^2 z$. Thus $\lambda(r)$ approaches zero through nonzero values. For four visible spins the two values of $W_r$ are $\cosh(4r)$ and $\cosh^4(2r)$.

Write $B_\lambda(s,z)=G^\circ_{g,z}[\exp\{\lambda X_I(s,\sigma)\}]$, where $X_I(s,\sigma)=\prod_{i\in I}s_i\sigma_i$. Define
\begin{equation}\label{eq:L}
 L_N(\lambda)=\E_g\int\nu_g^\circ(\dd z)G^\circ_{g,z}(\dd s)
 \frac{B_\lambda(s,z)^{x-1}}
      {\int B_\lambda(s,z')^x\,\nu_g^\circ(\dd z')}.
\end{equation}
Apply the prescription to $K_D(1,u_N)$ and delete the remaining interactions meeting $A_0$. The resulting mass is exactly
\begin{equation}\label{eq:masscalc}
 \frac{\exp(\sum_{\varepsilon,i}T_{\varepsilon i})}{C(r)} L_N(\lambda(r)).
\end{equation}
To verify this, hold the first configuration $s$ fixed. In its exponent the prescribed terms sum to $\sum T_{\varepsilon i}$, since the gauge signs cancel. For any private field $z'$, the ratio of partition functions relative to the deleted system is $W_r$ averaged under $G^\circ_{g,z'}$ with $v_i=s_i\sigma_i$ and $v_{0'}=1$ when present. Summing each auxiliary spin uses its fair reference weight, giving exactly the cosh factor. Hence the ratio is $C(r)B_\lambda(s,z')$, independent of the auxiliary entries of $s$. Formula \eqref{eq:group} with $k=1$ uses this ratio to power $x-1$ in the numerator and power $x$ under the denominator integral. This proves \eqref{eq:masscalc}.

By Lemma~\ref{lem:mass} and the uniform deletion bounds, $L_N(\lambda(r))$ converges to a common limit for the perturbed and unperturbed models. More explicitly, for fixed $r$ the limsup of the difference along any two sequences is bounded by a constant times $M^{1-\rho}$ for every sufficiently large $M$. Let $M\to\infty$. On $|\lambda|\le1$ all $B_\lambda$ lie between $e^{-1}$ and $e$ and their first two derivatives are bounded by $e$. Therefore the second derivative in \eqref{eq:L} is uniformly bounded. Difference quotients at $0,\lambda(r)$ approximate the derivative at zero with error $O(|\lambda(r)|)$ uniformly in $N$. Since $L_N(0)=1$, the derivative has a common limit as well. Differentiating yields
\begin{equation}\label{eq:mixture}
 -L_N'(0)=(1-x)\E_{\same^\circ}X_I+x\E_{\diff^\circ}X_I
          =\E_{\mix^\circ}X_I .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
It remains to replace the deleted measures in \eqref{eq:mixture} by the full ones for a fixed local test. Choose a reference neighborhood of the auxiliary sites of size $M$ as above, now without requiring it to contain $I$. Take $k$ disjoint translated copies avoiding $I$. All positions are fixed before $N$ grows. For each of these auxiliary sets the conclusion of \eqref{eq:mixture} holds, since for that argument one may take a larger neighborhood containing $I$ and then send its size to infinity.

For each copy, pin the physical coordinates incident to its auxiliary sites within the size $M$ neighborhood to zero. By the deletion bounds, $K_{D_j}(X_I,0)$ differs from the corresponding deleted expectation by $O(M^{1-\rho})+o_N(1)$, uniformly over the copies. Average these comparisons and use \eqref{eq:restore} separately under $\same$ and $\diff$. For both the original and the perturbed systems the limsup of the error in replacing the full expectation by this average of deleted expectations is bounded by
\[
 C M^{1-\rho}+C_M\eta+2\Lip(w_\eta)/\sqrt{k}.
\]
After the volume limit send $k\to\infty$, then $\eta\downarrow0$, then $M\to\infty$. The common limits for fixed deleted sets prove convergence and \eqref{eq:local}. The empty product is constant. On a fixed window the monomials in the pair spins form a basis of all functions, and even monomials span the functions invariant under global reversal of the pair spins. This gives the last assertion.
\end{proof}

\section{Identifying the upper fraction of pairs}\label{sec:marks}
\subsection{From windows to the whole volume}
First take the physical system. By \eqref{eq:window}, for each $1$-Lipschitz $f$ on $[0,1]$,
\begin{equation}\label{eq:physicalwindow}
 \abs{\E_\base f(|q_{12}|)-\E_\base f(|q_{12,B}|)}
       \le (W_\rho T)^{1/2}L^{-\gamma/2}.
\end{equation}
The second expectation converges for fixed $L$ by Proposition~\ref{prop:local}. Taking $L\to\infty$ through powers of two gives a unique physical limit $\mu$ for $|q_{12}|$. If $H>0$, the same argument gives a unique signed limit, still to be identified. For $H=0$ the signed distribution is symmetric in every volume. Write
\[
 A_*(x)=\int_x^1 Q(u)\,\dd u
\]
until its identification with \eqref{eq:inf}.

For any extra terms as in Section~\ref{sec:local}, the mixture has the same limit on fixed windows. To transfer this to global overlaps, we first impose
\begin{equation}\label{eq:fast}
 \delta_N N^{\rho-1}\longrightarrow0.
\end{equation}
Let $K=(N/L^2)\E_B\one_B\one_B^\top$ where the average is over translates of the window and $\one_B$ is its indicator column. Let $P_0=\one\one^\top/N$. Each matrix has row sums one. With $\tau_i=\sigma_i^1\sigma_i^2$,
\[
 N^{-1}\tau^\top(K-P_0)\tau=\E_B(q_{12,B}-q_{12})^2 .
\]
For physical bond amplitude $b_{ij}=\beta\sqrt{v_{ij}}$ and $Y_{ij}=g_{ij}\sigma_i^1\sigma_j^1$, integration by parts as in \eqref{eq:common} gives
\begin{equation}\label{eq:windowtest}
 1-\E_\mix\E_B q_{12,B}^2=\E_1 T_K,\qquad
 T_K=\frac2N\sum_{i<j}\frac{K_{ij}}{b_{ij}}Y_{ij}.
\end{equation}
Indeed $\E_1Y_{ij}=b_{ij}(1-\E_\mix\tau_i\tau_j)$. The corresponding formula with $P_0$ uses $q_{12}^2$. Set $\alpha=1-2^{-\rho}$. A positive entry of $K$ is at most $1/L$ and has distance at most $L$. Thus $v_{ij}\ge\alpha L^{-\rho}$ for contributing pairs and
\begin{equation}\label{eq:lipschitz}
 \Lip(T_K)^2\le\frac{2L^{\rho-1}}{N\beta^2\alpha}.
\end{equation}
The bound for $P_0$ uses $L=N$. The extra amplitudes have norm $\sqrt{N\delta_N}$. Lemma~\ref{lem:lipschitz}, translation invariance and \eqref{eq:window} give
\begin{equation}\label{eq:pertwindow}
 \E_\mix(q_{12,B}-q_{12})^2
 \le W_\rho T L^{-\gamma}+
       \frac{2\sqrt2}{\beta\sqrt\alpha}\sqrt{\delta_N N^{\rho-1}}.
\end{equation}
Consequently under \eqref{eq:fast}, $|q_{12}|$ under $\mix$ converges to $\mu$, and for $H>0$ the signed overlap under $\mix$ has the same limit as in the physical system.

\subsection{A partition recording which replicas share their field}
For fixed $0<x<1$ generate a partition of the positive integers, independently of the common Gaussian disorder. Start with one block. If the first $n$ labels occupy $k$ blocks, the next label joins an existing block $B$ with probability $(|B|-x)/n$ or starts a new block with probability $kx/n$. The probability of a specified partition of $n$ labels is
\[
 \frac{x^{k-1}(k-1)!}{(n-1)!}
     \prod_{B}\prod_{j=1}^{|B|-1}(j-x).
\]
This follows by multiplying the successive probabilities and proves exchangeability. Conditional on $g$, draw one private Gaussian vector from $\nu_g$ for each block independently. Sample spins independently conditional on these vectors and $g$, using the vector of the block containing each label. Let $I_{ab}$ indicate that labels $a,b$ are in the same block. The marginal law of the first pair is exactly $\mix$.

For every $p\ge1$, a Gaussian process with covariance $Nq(\sigma,\sigma')^p$ can be realized by
\[
 X_p(\sigma)=N^{-(p-1)/2}\sum_{i_1,\ldots,i_p}
          \xi_{i_1\ldots i_p}\sigma_{i_1}\cdots\sigma_{i_p}
\]
with independent standard normals. Use independent copies of this process in the common and private coordinates for $1\le p\le p_N$, where $p_N\to\infty$ is finite at each $N$. Their respective multipliers are $\sqrt{a_{N,p}^0}$ and $\sqrt{a_{N,p}^1}$. Suppose that for every fixed $p$,
\begin{equation}\label{eq:aux}
 Na_{N,p}^0\to\infty,\qquad Na_{N,p}^1\to\infty.
\end{equation}
We will use these processes with sufficiently small total variance to satisfy Section~\ref{sec:local} and \eqref{eq:fast}.

\begin{lem}\label{lem:joint}
Take a subsequential limit $(R_{ab},I_{ab})$ of the overlaps and the partition indicators along \eqref{eq:aux}. Denote by $\mathcal F_n$ their joint history up to label $n$ and by $\pi$ the law of $(R_{12},I_{12})$. For $n\ge2$,
\begin{equation}\label{eq:joint}
 \Law((R_{1,n+1},I_{1,n+1})\mid\mathcal F_n)
    =\frac1n\pi+\frac1n\sum_{j=2}^n\delta_{(R_{1j},I_{1j})}.
\end{equation}
\end{lem}
\begin{proof}
Let $f$ be a bounded continuous test of the first $n$ overlaps and indicators, and let $\mathbb E$ in this proof include all the sampling. Write $X_p^0$ for a common process and $X_p^1$ for the private process of the block containing label 1. In each case $X_p^i(\sigma^1)$ is a linear function of gauged coordinates with squared gradient $N$. Its joint variance is at most $N$ by \eqref{eq:BL}, regardless of how many other replicas are sampled.

For the common process Gaussian integration by parts gives
\begin{equation}\label{eq:ibp0}
 \frac{\E[fX_p^0(\sigma^1)]}{N\sqrt{a_{N,p}^0}}
 =\E\left[f\left(\sum_{j=1}^n q_{1j}^p-n q_{1,n+1}^p\right)\right].
\end{equation}
To check the coefficients, condition on the partition of the first $n$ labels. For each block $B$ the weight before integrating its private vector is proportional to $Z_B^{x-|B|}\exp(\sum_{a\in B}h_B(\sigma^a))/J(g)$. Differentiating the exponential produces the sum of the observed terms. Differentiating $Z_B^{x-|B|}$ subtracts $|B|-x$ copies of the expectation against an extra replica in this block. The $k$ factors $J(g)^{-1}$ subtract $kx$ copies against a new block. These are $n$ times the probabilities of the partition rule.

For the private coordinates of the first block only that block's numerator is differentiated. This yields
\begin{equation}\label{eq:ibp1}
 \frac{\E[fX_p^1(\sigma^1)]}{N\sqrt{a_{N,p}^1}}
 =\E\left[f\left(\sum_{j=1}^n I_{1j}q_{1j}^p
                     -n I_{1,n+1}q_{1,n+1}^p\right)\right].
\end{equation}
Subtract each identity at $f=1$ multiplied by $\E f$. The residual left side is bounded by $\|f\|_\infty/\sqrt{Na_{N,p}^i}$. On the right the diagonal term is constant, and the expectation of the parenthesis is $1-\E q_{12}^p$ or $1-\E I_{12}q_{12}^p$, respectively. This proves the limiting identity for the functions $r^p$ and $ir^p$ of $(r,i)$. For $p=0$ the constant is immediate and the indicator follows from the partition rule. Polynomial approximation and uniqueness of measures give \eqref{eq:joint}.
\end{proof}

\begin{prop}\label{prop:split}
In any limit of Lemma~\ref{lem:joint}, $R_{12}\ge0$ almost surely. If \eqref{eq:fast} and the hypotheses of Section~\ref{sec:local} also hold, then
\begin{equation}\label{eq:split}
 \E[I_{12}f(R_{12})]=\int_x^1 f(Q(u))\,\dd u
\end{equation}
for every bounded Borel $f$.
\end{prop}
\begin{proof}
Each finite matrix of $R$ is positive semidefinite with diagonal one, by closedness of the Gram condition. If $p=\PP(R_{12}<-\eta)>0$ for some $\eta>0$, then on the event that all distinct pairs among the first $n$ have overlap below $-\eta$, each new pair has conditional probability $(1-p)/n$ of violating this inequality. A union bound leaves probability at least $p$ of extending the event. Arbitrarily many such vectors contradict nonnegativity of the squared norm of their sum.

Both $R$ and $(R+2I)/3$ are exchangeable positive semidefinite arrays with diagonal one, since the block matrix $I$ is itself a Gram matrix. Each satisfies the Ghirlanda--Guerra identities \cite{GG} by \eqref{eq:joint}. The Gram representation \cite{DS} and Panchenko's theorem \cite{Pan} give ultrametricity of both arrays. On $I_{12}=1$, $I_{13}=0$ one has $I_{23}=0$. The first pair is the strictly largest in $(R+2I)/3$, forcing $R_{13}=R_{23}$. Ultrametricity of $R$ gives $R_{12}\ge R_{13}$.

If $\pi\{i=1,r\le b\}$ and $\pi\{i=0,r>b\}$ were both positive, \eqref{eq:joint} at $n=2$ would realize the two events in pairs $12$ and $13$ with probability at least half the product, a contradiction. Thus the submeasure with $i=1$ has all its values above those with $i=0$, allowing equality at a dividing atom. Its mass is $1-x$. By \eqref{eq:pertwindow} and nonnegativity the marginal of $R_{12}$ is $\mu$. The ordered split of this measure with the specified masses is precisely \eqref{eq:split}.
\end{proof}

\subsection{From the selected pairs to the measured response}
Suppose $Nt_N\to\infty$ and $N^{\rho-1}t_N\to0$. In the pressure difference at variances $0,t_N$, add the same extra Gaussian families of both types at both endpoints, with
\[
 a_{N,p}^0=a_{N,p}^1=2^{-p}\sqrt{t_N/N},\qquad
 1\le p\le p_N=\lfloor\log_2 N\rfloor.
\]
Write $v_N=\sqrt{t_N/N}=o(t_N)$. By Lemma~\ref{lem:derivative} these additions change each pressure by at most $v_N$. They satisfy \eqref{eq:aux}. At any site the variances of degree $p$ meeting it sum to at most $p a_{N,p}^i$ in family $i$, by counting tuples. Including the private site variance $s\le t_N$, the extra variance per site is at most $t_N+2v_N$, and the conditions for \eqref{eq:pertwindow} hold.

Apply \eqref{eq:private} to the site variance along this enlarged system and rescale $s=ut_N$. Then
\begin{equation}\label{eq:fastlimit}
 B_N(x,t_N)=\int_0^1 \E_{u,N}[I_{12}q_{12}]\,\dd u+O(v_N/t_N)
            \longrightarrow A_*(x).
\end{equation}
Here $\E_{u,N}$ denotes the partition sampling law at the indicated variance with both extra families. At each $u$, every subsequential limit gives the same integral in \eqref{eq:split} with $f(r)=r$, so bounded convergence applies. If $H>0$, the physical signed limit was shown to agree with this mixture's signed limit by \eqref{eq:pertwindow}. Its nonnegativity proves \eqref{eq:signed}.

\section{The variational formula}\label{sec:thermo}
\subsection{An upper bound at every vanishing variance}
Consider only the private site field at a variance $s_N\to0$. No condition on $N^{\rho-1}s_N$ is needed. For any fixed window $B$ and $b\in[0,1]$, translation invariance gives
\begin{align*}
 (1-x)\E_\same q_{12}
 &= (1-x)\E_\same q_{12,B}\\
 &\le (1-x)b+\E_\mix(|q_{12,B}|-b)_+ .
\end{align*}
For fixed $B$ the last expectation has the physical window limit by Proposition~\ref{prop:local}. Let $L\to\infty$ and use \eqref{eq:physicalwindow}. The infimum over $b$ of the resulting bound is
\[
 \inf_{0\le b\le1}\left\{(1-x)b+\int(r-b)_+\,\dd\mu(r)\right\}
 =\int_x^1 Q(u)\,\dd u.
\]
Indeed, writing $r=Q(u)$ under Lebesgue measure proves the inequality for every $b$, with equality at a quantile of rank $x$. The bound holds for any sequence $s_N\to0$, hence uniformly for $0\le s_N\le t_N$ for every $t_N\to0$. Equation \eqref{eq:slope} gives
\begin{equation}\label{eq:cap}
 \limsup_N B_N(x,t_N)\le A_*(x).
\end{equation}
If additionally $Nt_N\to\infty$, put $t_N'=\min(t_N,N^{-\rho/2})$. Then $Nt_N'\to\infty$ and $N^{\rho-1}t_N'\to0$. Monotonicity in Lemma~\ref{lem:derivative} and \eqref{eq:fastlimit} yield the reverse bound. This proves convergence on the entire indicated range.

\subsection{Finite systems suffice}
For fixed $x,t$ the limit $D(x,t)=\lim_N D_N(x,t)$ exists and satisfies
\begin{equation}\label{eq:blockerror}
 |D(x,t)-D_m(x,t)|\le C_\rho\beta^2m^{1-\rho}
\end{equation}
for every admissible $m$. Indeed, use Lemma~\ref{lem:block} and the common variance derivative \eqref{eq:common} on both pressures in the difference $D_N$. The split pressures are additive before dividing by the volume, since both the spin sums and the private Gaussian integrals factor over the blocks. A remainder contributes $O(tm/N)$ in the difference by \eqref{eq:private}. First let $N\to\infty$ at fixed $m$ for the limsup and liminf comparisons, then let $m\to\infty$ to obtain existence. The same comparison proves \eqref{eq:blockerror}.

Write $B(x,t)=1-2D(x,t)/t$. The function is continuous for $t>0$ by \eqref{eq:private} and nondecreasing in $t$. For any sequence $s_j\downarrow0$ choose increasing volumes $N_j$ with $N_js_j\ge j$ and $|B_{N_j}(x,s_j)-B(x,s_j)|\le1/j$. The preceding convergence gives $B(x,s_j)\to A_*(x)$. Thus $\inf_{t>0}B(x,t)=A_*(x)$. By \eqref{eq:blockerror}, each expression inside \eqref{eq:inf} is an upper bound on $B(x,t)$ and approaches it at fixed $t$ as $m\to\infty$. Density of the rational numbers proves \eqref{eq:tail}.

Finally $A_*(x)+rx$ has one-sided slopes $r-Q(x\pm)$ in the interior. Equivalently, its increment on $[a,b]$ is $\int_a^b(r-Q(u))\,\dd u$. Its maximizing interval is therefore $[\mu([0,r)),\mu([0,r])]$, including the possibilities of endpoints $0$ and $1$. This proves Theorem~\ref{thm:formula}.

\paragraph{Order of limits.}
At fixed $N$ one has $B_N(x,0+)=(1-x)\E_\base q_{12}$. In zero field this is zero even in the low-temperature regime where $A_*(x)$ is positive. The order of limits in \eqref{eq:tail} matters.

\section{The array without the auxiliary field}\label{sec:signs}

The sampling scheme of Section~\ref{sec:marks} gives identities for a perturbed array and determines a particular two-replica marginal of that array. To prove Theorem~\ref{thm:main} for the unperturbed array, we now use the prescribed coordinates of Section~\ref{sec:local} with $n$ ordinary replicas. In this section we also allow $H_N\to H\ge0$ with fixed $T$. The absolute marginal still has limit $\mu_{\rho,T,H}$. Indeed changing the field amplitudes costs at most $\sqrt{2|D|}\,\beta|H_N-H|\Lip(w)$ in a local averaged test by Lemma~\ref{lem:lipschitz}. The even prescriptions in Proposition~\ref{prop:local} have zero field coordinates on the auxiliary sites. The bounds there are therefore uniform for bounded field strengths, and \eqref{eq:physicalwindow} gives the claim. We include the field coordinates in the reference Gaussian vector even when their amplitudes are zero.

\subsection{Conditioning on the signed history}\label{sec:history}
\begin{lem}\label{edge:GG}
Every subsequential limit $R$ of the signed array satisfies \eqref{eq:gg} with $U_{ab}=|R_{ab}|$. The absolute array is ultrametric and its law depends only on $\mu_{\rho,T,H}$.
\end{lem}
\begin{proof}
Fix $n\ge2$ and a continuous function $f=f(q^{[n]})$ of the \emph{signed} overlaps with $|f|\le1$. Use the density $K_D(f,u)$ of Section~\ref{sec:local} for $n$ physical replicas, gauging by the first. For any fixed list and $u_N\to u$,
\begin{equation}\label{edge:pinF}
 K_D(f,u_N)-\E_\base f\,K_D(1,u_N)\longrightarrow0 .
\end{equation}
To prove this, replace evaluation at $u_N$ by integration against a nonnegative Lipschitz function of Gaussian integral one supported within distance $\eta$ of $u$. The error is $O_{D,n,u}(\eta+\|u_N-u\|)$ by the probability ratio bound following \eqref{eq:group}, with $n$ replicas. Translation averaging leaves this integral unchanged since $f$ is invariant. The averaged test has variance $O_{D,\eta,u}(1/N)$ by \eqref{eq:BL}. Cauchy--Schwarz bounds its covariance with $f$. Let $N\to\infty$ and then $\eta\downarrow0$.

Fix a set $I$ of even size $p\ge2$ and a disjoint set $A_0$ of $2^{p-2}$ auxiliary sites. Define $X_{ab}=\prod_{i\in I}\sigma_i^a\sigma_i^b$. Under the law deleting the interactions meeting $A_0$, write $G^\circ$ for the single-replica Gibbs law, $\E_\circ$ for the joint expectation and $f^\circ$ for the test with the contributions of $A_0$ omitted from each off-diagonal overlap, still dividing by $N$. Uniform continuity gives $\|f-f^\circ\|_\infty=o_N(1)$. Put
\[
 B_\lambda(s)=\int e^{\lambda\prod_{i\in I}s_i\sigma_i}\,\dd G^\circ(\sigma),
 \qquad
 L_f(\lambda)=\E_\circ\left[
 f^\circ\frac{\exp\{\lambda\sum_{a=2}^n X_{1a}\}}
 {B_\lambda(\sigma^1)^n}\right].
\]
Here $f$ may be taken continuous on the full cube of off-diagonal entries.

Use \eqref{eq:parity} in \eqref{edge:pinF}. In each fixed neighborhood the omitted bonds cost $O_{n,r,I,A_0}(M^{1-\rho})$ after summation. Indeed the product $P$ of $n$ Gibbs probabilities satisfies $|\partial_y^2P|\le(4n^2+n)P$ in a single exponent coefficient $y$. The fixed-prescription bound from Section~\ref{sec:local} applies independently of the number of prescribed zeros. After the deletion, the first replica contributes $\exp(\sum T_{\varepsilon i})$, each subsequent replica contributes $C(r)e^{\lambda X_{1a}}$, and each normalizer contributes $C(r)B_\lambda(\sigma^1)$. Thus the density is $\exp(\sum T_{\varepsilon i})L_f(\lambda)/C(r)$ up to the deletion and test errors. For $\lambda=\lambda(r)$ take $N\to\infty$ and then $M\to\infty$ to obtain
\[
 L_f(\lambda)-(\E_\base f)L_1(\lambda)\longrightarrow0 .
\]
This holds also at zero. The second derivatives are bounded uniformly on $|\lambda|\le1$ since $e^{-1}\le B_\lambda\le e$ and the first two derivatives of $B_\lambda$ are bounded by $e$. Difference quotients at $0,\lambda(r)$ therefore approximate the derivatives at zero uniformly, with error $O_n(|\lambda(r)|)$. Letting $r\downarrow0$ after the volume limit, and integrating the derivative of $B_\lambda$ with an extra replica, gives
\begin{equation}\label{eq:unpin}
 n\E_\circ[f^\circ X_{1,n+1}]-\sum_{a=2}^n\E_\circ[f^\circ X_{1a}]
  -(\E_\base f)\E_\circ X_{12}\longrightarrow0 .
\end{equation}
In particular the coefficient $n$ comes from all $n$ normalizers. For $f=1$ the derivative $L_1'(0)$ is $-\E_\circ X_{12}$.

We restore the full measure in \eqref{eq:unpin} before using any window estimate. For a fixed $M$ take $k$ disjoint translated neighborhoods avoiding $I$. Each auxiliary set satisfies \eqref{eq:unpin} by first using a larger neighborhood that contains $I$. Replace $f^\circ$ by $f$ at uniform cost $o_N(1)$. Apply \eqref{eq:restore} to the tests $fX_{1a}$ and $X_{12}$, using $n+1$ physical replicas. Its proof only requires the one-sample variance bound and the fixed-$n$ kernel estimates above. The limsup error of the averaged replacement is at most
\[
 C_{n,I} M^{1-\rho}+C_{n,M}\eta+C_n\Lip(w_\eta)/\sqrt{k}.
\]
Take $k\to\infty$, then $\eta\downarrow0$, then $M\to\infty$.

Average the resulting identity over all $p$-subsets of a fixed window of length $L\ge p$. Sampling with replacement changes each monomial average to $q_{ab,B}^p$ at cost at most twice the collision probability, bounded by $p(p-1)/L$. Replacing these powers by $q_{ab}^p$ costs at most $p(W_\rho T)^{1/2} L^{-\gamma/2}$ per term by \eqref{eq:window}. Taking first the subsequential limit in volume and then $L\to\infty$ gives
\[
 n\E[f(R^{[n]})U_{1,n+1}^p]=
 \sum_{a=2}^n\E[f(R^{[n]})U_{1a}^p]
    +\E f(R^{[n]})\int r^p\,\dd\mu(r).
\]
Polynomials in $r^2$ are dense in $C[0,1]$. Measure uniqueness and exchangeability give \eqref{eq:gg} for the signed history, including bounded Borel tests.

Every finite submatrix of $R$ is positive semidefinite by closedness, has diagonal one and is invariant in law under simultaneous permutations of labels.
The array $(R_{ab}^2)$ is positive semidefinite by the Schur product theorem. It satisfies the Ghirlanda--Guerra identities \cite{GG} with respect to its own past. The Dovbysh--Sudakov representation \cite{DS} and Panchenko's ultrametricity theorem \cite[Theorem 1]{Pan} therefore give ultrametricity of $(R_{ab}^2)$ and hence of $U$. The representation uses inner products for off-diagonal entries, which are all that enter the identities.

For completeness, conditional on $U^{[n]}$, the law of the new vector $(U_{i,n+1})_{i\le n}$ is determined by its one-coordinate conditional laws. Indeed, events $\{U_{i,n+1}\ge t_i\}$ are membership tests in ultrametric balls. In any finite intersection choose $j$ with largest threshold. If $U_{ij}<t_i$ for some other $i$, the intersection is impossible. Otherwise it equals $\{U_{j,n+1}\ge t_j\}$. These upper rectangles determine the joint law. By \eqref{eq:gg} this recursion determines the whole array $U$ from $\mu$.

\end{proof}

\subsection{A sign constraint from the signed past}
Absolute ultrametricity alone allows negative sign products. The next lemma uses the stronger conditioning in \eqref{eq:gg}.

\begin{lem}\label{lem:sign}
Almost surely $R_{12}R_{13}R_{23}\ge0$.
\end{lem}
\begin{proof}
For $b>0$, let $E_n(b)$ be the event that $U_{ij}<b$ for all distinct $i,j\le n$. On $E_n(b)$, the events $\{U_{i,n+1}\ge b\}$ for $1\le i\le n$ are disjoint by ultrametricity. Each has conditional probability $\mu([b,\infty))/n$ given $\cF_n$, by \eqref{eq:gg}. Consequently,
\begin{equation}\label{eq:extend}
 \PP(E_{n+1}(b)\mid\cF_n)=\one_{E_n(b)}\,\mu([0,b)).
\end{equation}
If $\mu([0,b))>0$, the laws of the \emph{signed} arrays of size $n$ given $E_n(b)$ are therefore consistent. They define an infinite exchangeable positive semidefinite array with diagonal one.

By the Dovbysh--Sudakov representation its off-diagonal entries are inner products of conditionally independent vectors from a common random measure on the unit ball of a separable Hilbert space. Almost surely this measure is supported on vectors of squared norm at most $b$. Otherwise a support point of squared norm greater than $b$ would have a neighborhood of positive mass with all mutual inner products greater than $b$. Hence, under the conditional law, replacing the diagonal by $b$ preserves positive semidefiniteness, since the new diagonal dominates the vector squared norms.

Apply this conclusion for every positive rational $b$ to a triple from the original law. Thresholds with $\mu([0,b))=0$ give null events. Decreasing $b$ to $m=\max_{i<j\le3}|R_{ij}|$ shows that the matrix with unchanged off-diagonal entries and diagonal $m$ is positive semidefinite. If $m>0$, the two Gram vectors attaining the maximum absolute inner product are equal or opposite. Their inner products with the third have the corresponding signs. This gives the claim, including the trivial case $m=0$.
\end{proof}

At $H=0$ with $H_N$ identically zero, the finite-volume law is invariant under independent sign flips of replicas. The relation $U_{ij}>0$ partitions the labels into classes by ultrametricity. Within each class choose its least index as representative, and use the signs of its overlaps to orient all vectors. Lemma~\ref{lem:sign} makes every nonzero entry positive after this change. Thus conditionally on the absolute values each finite array lies in a single orbit under sign flips. The invariant law on this finite orbit is uniform. This proves the sign representation at zero field.

\subsection{A positive field selects the nonnegative array}
The following argument also covers sequences tending to zero slowly. For the field in \eqref{eq:model} denote its site Gaussians $g_i$ by $z_i$ and write $s^a=\sigma^a$. Put $h_N=\beta H_N$.
\begin{lem}\label{lem:positive}
If $h_N\sqrt N\to\infty$, then $R_{12}\ge0$ almost surely.
\end{lem}
\begin{proof}
The field identity \cite[Eq.~(H.3)]{FPRT} at two replicas yields
\begin{equation}\label{eq:linear}
 \E[R_{13}+R_{23}\mid R_{12}]=m+R_{12},\qquad m=\E R_{12}.
\end{equation}
Indeed $\sum_i z_i s_i^1$ has joint variance at most $N$ by \eqref{eq:BL}. Integrating this variable by parts against a bounded spin test $f(q_{12})$ gives
\[
 \abs{2\E_\base[fq_{13}]-\E_\base[fq_{12}]-(\E_\base f)\E_\base q_{12}}
 \le \frac{\|f\|_\infty}{h_N\sqrt N}.
\]
Pass to the limit for continuous tests, exchange replicas 1 and 2, and add.

Suppose negative overlaps have positive probability, and let $b>0$ be the essential supremum of $(-R_{12})_+$. On $R_{12}=-a<0$, $0<a\le b$, we claim
\begin{equation}\label{eq:negsign}
 R_{13}+R_{23}\ \ge\ (U_{13}-a)_++(U_{23}-a)_+-2(b-a).
\end{equation}
The two entries have opposite signs when both are nonzero, by Lemma~\ref{lem:sign}. If both magnitudes are at most $a$, they are equal by ultrametricity. Otherwise one magnitude is $a$ and the other is $x>a$. A positive larger entry gives sum $x-a$. A negative larger entry implies $x\le b$ and gives sum $-(x-a)\ge x-a-2(b-a)$. This proves \eqref{eq:negsign}.

Conditioning on $R_{12}$, equations \eqref{eq:gg} and \eqref{eq:linear} now give
\[
 m-a\ \ge\ \int(x-a)_+\,\dd\mu(x)-2(b-a).
\]
Take $a$ approaching $b$ through values on this event where the inequality holds, allowing an atom at $b$. We obtain $m\ge\int\max(x,b)\,\dd\mu(x)\ge\E |R_{12}|$, contradicting positive probability of negative overlaps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Compactness gives subsequential limits. The preceding arguments identify the same law for every such limit at each fixed field, proving (i) and (ii). The low-temperature bound is the limit of \cite[Eq.~(3.1)]{FPRT}. To prove \eqref{eq:third}, put $F_{ij}=f(U_{ij})$ and $\bar f=\E F_{12}$. By \eqref{eq:gg} at two and three replicas,
\[
 \E F_{12}F_{13}=\tfrac12(\bar f^2+\E F_{12}^2),\qquad
 \E F_{12}F_{34}=\tfrac13(\bar f^2+2\E F_{12}F_{13}).
\]
Subtracting $\bar f^2$ from the second equality yields \eqref{eq:third} by conditional independence of disjoint replica pairs.
\end{proof}

\section{The conditional law at fixed parameters}\label{edge:random}
There are two distributions to distinguish. The measure $\mu$ includes the disorder average. We now retain the random conditional distribution. Write $\Pi_N$ for the probability measure of $|q_{12}|$ under two independent draws given the physical disorder, with no probes. We fix $1<\rho<2$, $T>0$ and $H\ge0$ throughout the thermodynamic limit. The discreteness consequence of the extended Ghirlanda--Guerra identities is due to Parisi and Talagrand \cite{PT}. Billoire et al.\ \cite[Eqs.~(7)--(9)]{BM} discuss the power at zero and the logarithmic scale of the median predicted by mean-field theory. We derive these laws here from \eqref{eq:gg} and ultrametricity, with a uniform relative error and a joint limit at several thresholds.

\begin{thm}\label{edge:sample}
The random measure $\Pi_N$ converges in distribution in the space of probability measures on $[0,1]$ with the weak topology. Its limit $\Pi$ satisfies $\E\Pi=\mu$ and is almost surely purely atomic with closed support $\supp\mu$. For $r\in[0,1]$ put $p=\mu([0,r])$ and $Z=\Pi([0,r])$. For $0<p<1$,
\begin{equation}\label{edge:smalltail}
 \boxed{\displaystyle
 \PP(Z\le z)=\frac{\sin(\pi p)}{\pi p}
    \left(\frac z2\right)^p\big(1+O(z)\big),\qquad 0<z\le1/4 ,}
\end{equation}
with an absolute error constant in the relative factor. If $p=0$ or $p=1$, then $Z=p$ almost surely.
\end{thm}

Convergence here is in law over the disorder. It does not assert almost sure convergence in a fixed coupling of the systems across sizes. At a discontinuity of the averaged CDF, the assertion about $Z$ refers to the limiting measure, without taking a limit of finite-volume CDFs at that threshold.

\begin{proof}[Proof of Theorem~\ref{edge:sample}]
\emph{Conditioning on one replica.}

Apply the Gram representation \cite{DS} to the entrywise square $(R_{ab}^2)$, which is positive semidefinite by the Schur product theorem. There is a random probability measure $G$ on a separable Hilbert ball such that the off-diagonal entries are $U_{ab}=u(X_a,X_b)$, for conditionally independent $X_a\sim G$ and $u(v,w)=\sqrt{\langle v,w\rangle}$ on the support. The inner products are nonnegative there by continuity. Write $\Pi$ for the conditional law of $u(X_1,X_2)$ given $G$. For products of integrals of continuous tests against $\Pi_N$, sample disjoint pairs of replicas. Lemma~\ref{edge:GG} gives convergence of all such moments to those of $\Pi$. Compactness and Stone--Weierstrass give convergence in distribution of the random measures.

Given $G,X_1$ let $W(B)=G\{v:u(X_1,v)\in B\}$. For a finite measurable partition $B_1,\ldots,B_j$ of $[0,1]$, the vector of $W$-masses has the Dirichlet distribution of parameters $\mu(B_i)$, with zero parameters interpreted as absent cells. Indeed \eqref{eq:gg} gives the predictive probability $(\mu(B_i)+n_i)/(1+\sum n_i)$ after observing counts $n_i$ in the row of label one. Multiplying these probabilities gives the Dirichlet moments, which determine the law. In particular $W([0,r])$ has the beta distribution of parameters $p,1-p$.

\emph{Support and atoms.} Every interval of positive $\mu$-mass in a countable base has positive $W$-mass almost surely, so the same holds for $\Pi$ by averaging over $X_1$. A null interval gives zero almost surely by its expectation. Along the first row, the expected number of distinct values among $m$ observations is at most $\sum_{j=1}^m1/j$ by the predictive probabilities. Conditional independent sampling from $W$ would contribute at least $m$ times its diffuse mass. Hence $W$ is purely atomic. For $W$-almost every $r$ the shell $u(X_1,v)=r$ has positive mass. If the set $u(X_1,w)>r$ also has positive mass, then the two sets together produce a positive $\Pi$-atom at $r$ by ultrametricity. Otherwise $r$ is the top of $\supp\mu$ almost surely by the support property of $W$. Two draws from this shell have similarity at least $r$ and at most the top, hence give the same conclusion. Consequently a pair sampled conditionally on $G$ always gives an atom of $\Pi$, proving pure atomicity.

\emph{The lower tail of the cumulative mass.}
Put $V=W([0,r])$. Pairs with one point in the root cluster $\{u(X_1,\cdot)>r\}$ and one outside have similarity at most $r$. Two points in the cluster have similarity greater than $r$. Thus, almost surely,
\begin{equation}\label{edge:ZV}
 2V(1-V)\le Z\le 2V-V^2,\qquad \E[V\mid G]=Z.
\end{equation}
For $0<z\le1/4$ put $w_z=(1-\sqrt{1-2z})/2$. On $Z\le z$ one has $V\le w_z$ or $V\ge1-w_z$. For each $G$ with $Z\le z$, Markov's inequality and $\E[V\mid G]=Z$ bound the conditional probability of the latter event by $z/(1-w_z)=2w_z$. If $B_p$ is the CDF of a beta variable of parameters $p,1-p$, then
\[
 B_p(z/2)\le \PP(Z\le z)\le B_p(w_z)/(1-2w_z).
\]
By integration of its density,
$B_p(v)=(\sin(\pi p)/(\pi p))v^p(1+O(v))$ uniformly for $0<p<1$ and $v\le1/4$, since $1\le(1-v)^{-p}\le(1-v)^{-1}$. Now $w_z=z/2+O(z^2)$. \end{proof}

\begin{cor}\label{edge:extremal}
Along any parameters and thresholds for which $p\downarrow0$ through positive values,
\[
 p\log(1/Z)\ \Longrightarrow\ \mathrm{Exp}(1),\qquad
 \E\log Z=\log 2-1/p+O(p).
\]
For the joint statement below we use $b=\sqrt{S_\rho+2}/T$ and the zero-temperature SK coefficient $\gamma_*$ from Section~\ref{edge:sec1}. In the setting of Theorem~\ref{edge:main}, fix $0<r_1<\cdots<r_k<1$ and put $r_0=0$. Then jointly in distribution
\begin{equation}\label{edge:extreme}
 \left(\frac1b\log\frac1{\Pi([0,r_j])}\right)_{j=1}^k
 \ \Longrightarrow\ \left(\min_{i\le j}E_i\right)_{j=1}^k ,
\end{equation}
where the $E_i$ are independent exponentials with rates
$\gamma_*(r_i)-\gamma_*(r_{i-1})$. In particular the mean mass of $[0,r]$ is asymptotic to $\gamma_*(r)/b$, whereas any median has logarithm asymptotic to $-b\log(2)/\gamma_*(r)$.
\end{cor}
\begin{proof}
The first limit follows from \eqref{edge:smalltail} at $z=e^{-v/p}$, $v>0$. The logarithmic bounds from \eqref{edge:ZV} differ from $\log(2V)$ by at most $-\log(1-V)$. The beta integral gives $\E\log V=\Psi(p)-\Psi(1)=-1/p+O(p)$ and $\E\log(1-V)=\Psi(1-p)-\Psi(1)=O(p)$, with $\Psi$ the digamma function. These estimates follow from the recurrence and smoothness near one.

For the joint statement split the row masses into the intervals ending at the $r_j$, including zero in the first, and the remainder. Use independent unit-rate gamma variables divided by their sum to represent this Dirichlet vector. The sum has the unit exponential distribution. By \eqref{edge:cdf} each of the first $k$ shapes is $a_b$ with $b a_b\to\lambda>0$, the corresponding stated rate. For a gamma variable $Y$ of this shape, integration over $(0,e^{-bv})$ gives
$\PP(Y\le e^{-bv})\sim e^{-ba_b v}/\Gamma(1+a_b)\to e^{-\lambda v}$ for $v>0$. Hence $-b^{-1}\log Y$ converges to that exponential. Finite partial sums correspond to minima up to $(\log k)/b$ on the logarithmic scale. The common normalizer contributes $o_{\PP}(1)$. Finally $V$ tends to zero in probability at each of the thresholds, so \eqref{edge:ZV} transfers the limits from $V$ to $Z$. The median assertion follows from convergence to a continuous strictly increasing exponential CDF on $(0,\infty)$.
\end{proof}

\section{Bounds on the support at a fixed exponent}\label{edge:ends}
For $r_-=\min\supp\mu$ and $r_+=\max\supp\mu$, Theorem~\ref{thm:formula} identifies the endpoints as $-A'(0+)$ and $-A'(1-)$. In this section we bound them without computing the response. Let $G,Z$ be independent standard normals. Use physical units and write
\[
 \beta=1/T,\quad B=\beta\sqrt{H^2+S_\rho},\qquad
 f(a)=\E_Z\tanh\big(\beta(Ha+\sqrt{S_\rho}Z)\big).
\]
\begin{thm}\label{edge:bounds}
For every $1<\rho<2$, $T>0$ and $H\ge0$ in either geometry,
\begin{equation}\label{edge:bracket}
 \boxed{\displaystyle
 \E[f(G)^2]\ \le\ r_-\ \le\ r_+\ \le\
       1-e^{-B^2/2}\E\frac1{\cosh(BZ)}\ <1.}
\end{equation}
Also $r_-\ge\beta^2 H^2(1-\int r\,\dd\mu(r))^2$. In particular for every fixed $H>0$ the lower endpoint is positive and
\begin{equation}\label{edge:arcsin}
 \liminf_{T\downarrow0}r_-(\rho,T,H)
 \ \ge\ \frac2\pi\arcsin\left(\frac{H^2}{H^2+S_\rho}\right)>0 .
\end{equation}
The lower estimates use the overlap identities. The upper one applies to every subsequential limit without these identities.
\end{thm}

\begin{proof}
\emph{Projection onto the external fields.}
For an odd Lipschitz function $w$ and replica $a$ the statistic
$N^{-1}\sum_i w(g_i)\sigma_i^a$ has variance at most $\Lip(w)^2/N$ by \eqref{eq:BL}, since it is the average of $w$ applied to the gauged field coordinates. Denote its mean by $m_N(w)$. Then
\begin{equation}\label{edge:projection}
 \limsup_{N\to\infty} m_N(w)^2\le r_-\,\E[w(G)^2] .
\end{equation}
In fact, for every $s>r_-$ and each $n\ge2$ there is positive probability in the limiting array that all the off-diagonal absolute overlaps among the first $n$ labels are less than $s$. For two labels this probability is $p=\mu([0,s))>0$ (taking the measure on the real line). Given this event for $n$ labels, \eqref{eq:gg} bounds the chance of failure for each new pair by $(1-p)/n$. A union bound proves induction. The finite systems therefore have probabilities bounded away from zero for this open event with $n,s$ fixed. Simultaneously, all $n$ statistics concentrate about their common mean and $N^{-1}\sum_i w(g_i)^2\to\E[w(G)^2]$ in probability. Apply Cauchy--Schwarz to the vector $(w(g_i))_i$ and the sum of the $n$ replicas on this intersection to obtain
\[
 n^2\limsup_N m_N(w)^2\le \E[w(G)^2]\,[n+n(n-1)s].
\]
Let $n\to\infty$, then $s\downarrow r_-$. The linear choice $w(a)=a$ and integration by parts give the second lower bound, since $m_N(w)=\beta H(1-\ex{q_{12}})$ and the signed limit equals $\mu$ when $H>0$.

\emph{A lower estimate on the field projection.}
At a fixed site $i$, remove that site, writing $\av{\cdot}_0$ for the remaining Gibbs average. Let $W=(g_{ij})_{j\ne i}$ be the independent incident Gaussian vector and $L=\sum_{j\ne i}\sqrt{v_{ij}}g_{ij}\sigma_j$. The marginal spin mean in the full system equals
\[
 \tanh\big(\beta(Hg_i+D(W))\big),\qquad
 D(W)=\frac1{2\beta}\log\frac{\av{e^{\beta L}}_0}{\av{e^{-\beta L}}_0}.
\]
Conditional on the cavity disorder, $D$ is odd with Lipschitz constant at most $\sqrt{S_N}$, where $S_N=\sum_{j\ne i}v_{ij}$, by differentiation. Its median is zero. Gaussian isoperimetry \cite{Borell} applied to its two median sets implies
$\PP(|D|>u)\le\PP(\sqrt{S_N}|Z|>u)$ for every $u>0$. For $a\ge0$ the function
\[
 y\longmapsto
 \tfrac12[\tanh(\beta(Ha+y))+\tanh(\beta(Ha-y))]
\]
is nonnegative and nonincreasing for $y\ge0$ by differentiation. Hence, after averaging over $W$, the marginal spin mean at $g_i=a\ge0$ is at least $f_N(a)$, defined like $f$ with $S_N$ in place of $S_\rho$. The reversed inequality holds at $a<0$ by oddness. Thus $m_N(f)\ge\E[f(G)f_N(G)]\to\E[f(G)^2]$. Applying \eqref{edge:projection} gives the first lower bound, also trivially true when $H=0$. For $H>0$ it is strictly positive. As $T\downarrow0$, bounded convergence gives for $\E[f(G)^2]$ the correlation of the signs of two centered normal variables $HG+\sqrt{S_\rho}Z_j$ with independent noises $Z_1,Z_2$, independent of $G$. Their coefficient of correlation is $H^2/(H^2+S_\rho)$. The angular formula for two Gaussian signs gives \eqref{edge:arcsin}.

\emph{Replacing spins by their conditional means.}
Put $u_i=\tanh h_i$, where $h_i=\beta(Hg_i+\sum_{j\ne i}\sqrt{v_{ij}}g_{ij}\sigma_j)$, and $R_i=\sigma_i-u_i$. Conditional on the disorder and all other spins $R_i$ has mean zero. For $i\ne j$, subtract from $R_j$ its version with the term involving $\sigma_i$ removed from $h_j$. The latter version is measurable without $\sigma_i$, so
\[
 |\av{R_iR_j}|\le 2\beta\sqrt{v_{ij}}\,|g_{ij}|.
\]
It follows for bounded weights $|a_i|\le1$ depending only on the disorder and another independent replica that $\ex{(N^{-1}\sum_i a_iR_i)^2}=O(N^{-1}+\beta\sqrt{S_N/N})$. Indeed the off-diagonal sum is bounded using $\sum_{j\ne i}\sqrt{v_{ij}}\le\sqrt{NS_N}$. Applying this first to one replica and then to the other gives $q_{12}-N^{-1}\sum_i u_i(\sigma^1)u_i(\sigma^2)\to0$ in mean square. Also $N^{-1}\sum_i u_i^2$ concentrates about its mean. In gauged coordinates $u_i^2$ is $\tanh^2$ of a linear form, each bond occurs in just two forms and $\tanh^2$ is $2$-Lipschitz. Thus \eqref{eq:BL} bounds the variance by $8\beta^2(H^2+S_N)/N$. Cauchy--Schwarz now bounds the upper support point by $\limsup_N\ex{u_i^2}$, using transitivity.

\emph{The thermal deficit.}
Condition again on the cavity disorder and include $g_i$ in the incident vector $W'=(g_i,W)$. Given a cavity configuration $\tau$, the field $h_\tau=h_i(\tau)$ is a linear form of norm $B_N'=\beta\sqrt{H^2+S_N}$. Define $C(W')=\av{\cosh h_\tau}_0$. By summing the spin at $i$,
\[
 \E_{W'}\av{1-u_i^2}
  =\E_{W'}\frac{\av{1/\cosh h_\tau}_0}{C(W')}.
\]
For each fixed $\tau$, the conditional expectation of $1/C(W')$ given $h_\tau=y$ is even and log-concave in $y$. Indeed $\log C$ is convex and even, and integration against the perpendicular Gaussian preserves log-concavity by the marginal theorem \cite{BL}. The conditional expectation is therefore nonincreasing in $|y|$. Its covariance with $1/\cosh y$ is nonnegative, by the independent-copy formula for covariance. Integrate first for each $\tau$, then average the cavity weights to get
\[
 \E_{W'}\av{1-u_i^2}\ge
 \E\frac{1}{\cosh(B_N'Z)}\,\E_{W'}\frac1{C(W')}
 \ge e^{-(B_N')^2/2}\E\frac{1}{\cosh(B_N'Z)} .
\]
The last inequality uses Jensen's inequality and $\E_{W'} C(W')=\exp((B_N')^2/2)$. Passing to the limit proves the claimed upper bound.
\end{proof}

These bounds exclude an interval next to one for every positive temperature and, in a nonzero field, an interval next to zero even as temperature tends to zero. They do not decide whether the law has atoms at its own endpoints.
\section{How many overlap values are needed at low temperature?}\label{sec:low}
For mean-field mixed spin glasses, Auffinger, Chen and Zeng \cite{ACZ} showed that the number of levels in the Parisi formula diverges on cooling. We prove a corresponding conclusion for the physical absolute overlap law of the two models in \eqref{eq:model}. We now use a second input from \cite{FPRT}, their estimate on small groups of marked pairs. It can be used after removing a prescribed lower fraction of the absolute overlap distribution. This exclusion of the lower fraction is important. A variance of order $T$ alone would be consistent with a single exceptional atom of mass of order $T$.

Fix $\rho$ and a bound $H_{\max}<\infty$. In this section constants can depend on these two quantities, and the conclusions are uniform in $0\le H\le H_{\max}$ and both geometries. We write $\mu_T,Q_T$ to display the temperature dependence and set $d_T(u)=1-Q_T(u)^2$.

\begin{thm}\label{thm:levels}
In addition to \eqref{eq:window}, assume the estimate \eqref{eq:small} below. There are $c,C,\kappa,T_0>0$ such that for $0<T\le T_0$ and $1\le y\le\kappa\log(1/T)$,
\begin{align}
 \int_{Ty}^1 d_T(u)^2\,\dd u&\ge cT e^{-Cy},\label{eq:trimmed}\\
 c e^{-Cy}\ \le\ d_T(Ty+)&\le C/y .\label{eq:scale}
\end{align}
In particular, for every integer $k\ge1$ there are $k$ pairwise separated closed intervals $J_1,\ldots,J_k$ in $[0,1)$, independent of $T$ and $H$, with
\begin{equation}\label{eq:levels}
 \mu_T(J_j)\ge T,\qquad 1\le j\le k,
\end{equation}
for all sufficiently small $T>0$ depending on $k$. Consequently the number of points in $\supp\mu_T$ tends to infinity as $T\downarrow0$.
\end{thm}

\subsection{A mark within the selected fraction}
Use the partition sampling of Section~\ref{sec:marks} at rank $x\in(0,1/2]$. Take $a_{N,p}^i=2^{-p}N^{-\rho/2}$ in \eqref{eq:aux} for both families up to $p_N=\lfloor\log_2 N\rfloor$. No other site probe is needed. These terms satisfy \eqref{eq:fast} and all the per-site conditions. For each fixed $T,x$ we thus have, by \eqref{eq:split},
\begin{equation}\label{eq:select}
 \lim_N \E[I_{12}(1-q_{12}^2)^2]=\int_x^1 d_T(u)^2\,\dd u.
\end{equation}
A direct pair $e=\{i,j\}$ consists of two neighboring sites on the ring or two siblings in the hierarchy. Write $S_e(\sigma)=\sigma_i\sigma_j$ and $M_e=\one_{\{S_e(\sigma^1)\ne S_e(\sigma^2)\}}$.

\begin{lem}\label{lem:one}
For all sufficiently large $N$ and $\beta\ge1$,
\[
 \E[I_{12}M_e]\ge c\,\beta^{-1} e^{-C x\beta}.
\]
\end{lem}
\begin{proof}
We first bound an effective field in exponent units. Let $L_i(\sigma)$ be the sum of all terms in the exponent whose spin products change sign when site $i$ is flipped. This is a linear function of the gauged Gaussians with squared gradient at most $C\beta^2$ by bounded physical row sums and the per-site bound on the extra variances. Hence $\Var_1 L_i\le C\beta^2$ by \eqref{eq:BL}.

The mean contribution of each term to the sampled exponent is nonnegative by \eqref{eq:common}--\eqref{eq:private}, since it equals twice its variance times the corresponding derivative of $NF$. The physical terms contribute to at most two $L_i$ each. The expected physical exponent of a sample is bounded by $\E_g\max_\sigma h_g(\sigma)\le C\beta N$, since each of the $2^N$ centered Gaussians has variance at most $C\beta^2N$. The extra terms in $L_i$ have total mean at most their total variance, which is bounded. By translation invariance, $\E_1 L_i\le C\beta$. We have proved
\begin{equation}\label{eq:siteabs}
 \E_1 |L_i|\le C\beta .
\end{equation}

Fix the other common Gaussians and use $v$ for the physical standard normal on $e$. Its amplitude $a$ satisfies $c_\rho\beta\le a\le\beta$. Conditional also on $z$, the half log odds of $S_e=1$ equal
\[
 D(v,z)=av+\ell(z),
\]
where $\ell$ depends on the remaining common coordinates but not on $v$. For fixed other spins, each choice of $S_e$ has conditional probability at least $\tfrac12\exp(-2|L_i|)$, by resampling spin $i$. Taking the Gibbs expectation and using Jensen gives $|D(v,z)|\le\langle |L_i|\rangle+\tfrac12\log2$. Indeed the smaller of the two marginal probabilities is at most $e^{-2|D(v,z)|}$. By \eqref{eq:siteabs} and Markov's inequality there is a constant $K$ such that
\[
 \PP\{|v|\le K,\ |D(v,z)|\le K\beta\}\ge\tfrac12
\]
under the joint draw of common disorder and tilted private field. Call this event $E$.

Let $w_v(z)=Z(v,z)^x/J(v)$ be the density of the private field relative to its reference Gaussian law, suppressing the other common coordinates. For every $u,v,z$,
\[
 w_u(z)\ge e^{-2xa|u-v|}w_v(z).
\]
For each $(v,z)\in E$ take $u$ in the interval $[-\ell(z)/a,-\ell(z)/a+1/a]$. Then $0\le D(u,z)\le1$, $a|u-v|\le K\beta+1$, and $|u|$ is bounded by a constant. With $\phi$ the standard normal density it follows that
\[
 \int_{\R}\phi(u)w_u(z)\tfrac12\operatorname{sech}^2 D(u,z)\,\dd u
 \ \ge\ c\beta^{-1}e^{-Cx\beta} w_v(z)\one_E(v,z).
\]
The left side is independent of $v$. Integrate against $\phi(v)\,\dd v$, the reference Gaussian law of $z$, and the remaining common variables. The factor $\tfrac12\operatorname{sech}^2D$ is the conditional mark probability of two draws from the same field. Finally $1-x\ge1/2$ gives the result.
\end{proof}

\subsection{Transferring the group estimate}
Choose $\rho/2<\theta<1$. In a window of $2m$ sites starting at zero, pair the consecutive sites and let $J$ be the number of marked pairs. By \cite[Lemma 1.6, Eq.~(6.9)]{FPRT}, there are $p>0$, $m_0$, and constants $C_0,C_1$ such that for dyadic $m\ge m_0$, $N\ge2m$ and $\beta\ge C_0m^4$,
\begin{equation}\label{eq:small}
 \E_\base[(J/m)\one_{\{J\le m^\theta\}}]\le C_1 Tm^{-p}.
\end{equation}
In \cite[Section 6]{FPRT} the inverse temperature for this estimate is $b=\beta/\sqrt{c_{\rm G}}$ and the field coefficient is $h=\beta H$, where
\[
 c_{\rm ring}=(2\zeta(\rho)+2-2^{-\rho})^{-1},\qquad
 c_{\rm tree}=\frac{2^{\rho-1}-1}{1-2^{-\rho}} .
\]
At fixed $\rho$ these factors are absorbed in $C_0,C_1$. For every such fixed $m$, the left side under $\mix$ has the same limit as under $\base$ by Proposition~\ref{prop:local}, since each mark is $(1-\tau_i\tau_j)/2$. This application requires convergence of the joint law of the marks in a fixed window.

\begin{proof}[Proof of Theorem~\ref{thm:levels}]
Put $x=Ty$. We will take $T$ small enough that $x\le1/2$. Summing Lemma~\ref{lem:one} and subtracting the contribution in \eqref{eq:small} gives
\begin{align}
 \liminf_N \E[I_{12}(J/m)^2]
 &\ge m^{\theta-1}\liminf_N
           \E[I_{12}(J/m)\one_{\{J>m^\theta\}}]\notag\\
 &\ge T m^{\theta-1}\left(c_0e^{-C_2y}-C_1m^{-p}\right).
 \label{eq:manymarks}
\end{align}
Every mark cancels two summands of the window overlap. Hence
\[
 J/m\le1-|q_{12,B}|\le 1-q_{12}^2+|q_{12,B}-q_{12}|.
\]
By \eqref{eq:select} and \eqref{eq:pertwindow},
\begin{equation}\label{eq:uppermarks}
 \limsup_N \E[I_{12}(J/m)^2]
 \le 2\int_x^1 d_T(u)^2\,\dd u+2W_\rho T(2m)^{-\gamma}.
\end{equation}
Choose the least dyadic $m\ge K_0 e^{K_1y}$. Since $p>0$ and $\theta-\rho/2>0$, $K_0,K_1$ can be fixed large enough that $m\ge m_0$ and
\[
 C_1m^{-p}+2W_\rho 2^{-\gamma}m^{-(\theta-\rho/2)}
       \le \tfrac12 c_0 e^{-C_2y}.
\]
Choose $\kappa>0$ with $4K_1\kappa<1$. Then $\beta\ge C_0m^4$ and $Ty\le1/2$ for $1\le y\le\kappa\log\beta$ once $\beta$ is sufficiently large. Combining \eqref{eq:manymarks} and \eqref{eq:uppermarks}, and using $m<2K_0e^{K_1y}$, gives \eqref{eq:trimmed}.

The window estimate at $L=1$ gives $\int_0^1 d_T(u)\,\dd u\le W_\rho T$. Since $d_T$ is nonincreasing,
\[
 \int_{Ty}^1 d_T(u)^2\,\dd u\le W_\rho T d_T(Ty+),\qquad
 Ty\, d_T(Ty+)\le W_\rho T .
\]
This proves \eqref{eq:scale}. Enlarge $C$ and decrease $c$ if needed. Start with $y_1>\max(1,2C)$ and choose $y_{j+1}>y_j+1$ so large that
\[
 C/y_{j+1}<\tfrac12 c e^{-C(y_j+1)}.
\]
On the interval $Ty_j<u<T(y_j+1)$, $d_T(u)$ belongs to
$[c e^{-C(y_j+1)},C/y_j]$ whenever $y_j+1\le\kappa\log(1/T)$. These closed intervals are separated. Their images under $d\mapsto\sqrt{1-d}$ prove \eqref{eq:levels}.
\end{proof}

\begin{cor}\label{cor:vague}
Every sequence $T\downarrow0$, allowing $H$ to vary in a bounded interval, has a subsequence on which $T^{-1}\mu_T$ converges vaguely on $[0,1)$. Every such limit has infinite total mass and infinitely many support points accumulating at one.
\end{cor}
\begin{proof}
For each $r<1$ the mass of $[0,r]$ is at most $W_\rho/(1-r^2)$ after rescaling. This gives vague relative compactness by exhaustion. Use the same sequence of intervals from the proof of Theorem~\ref{thm:levels} for all $k$. Each is compact in $[0,1)$, so the upper bound of the Portmanteau theorem for compact sets gives limiting mass at least one in each. The intervals approach one.
\end{proof}

\subsection{Where the first-order mass lies}\label{sec:mass}
The quantity $1-r^2$ weights the discrepancy between replicas. A priori an order-$T$ expectation could come partly from a shift of size $T$ in a large atom near one. The group estimate excludes this contribution at first order.

\begin{thm}\label{thm:weight}
Under the assumptions of Theorem~\ref{thm:levels},
\begin{equation}\label{eq:nomass}
 \lim_{\epsilon\downarrow0}\limsup_{T\downarrow0}
 \frac1T\int_{[1-\epsilon,1]}(1-r^2)\,\dd\mu_T(r)=0 .
\end{equation}
Consequently $1-Q_T(u)^2=o(T)$ at each fixed $0<u<1$. For fixed field strength $H$ the following limit exists with $0<c_{\rho,H}<\infty$ for each geometry,
\begin{equation}\label{eq:massrate}
 \int(1-r^2)\,\dd\mu_T(r)=c_{\rho,H}T+O_\rho(T^{1+\gamma}).
\end{equation}
Each vague limit $\lambda$ in Corollary~\ref{cor:vague} at that fixed field satisfies
$\int_{[0,1)}(1-r^2)\,\dd\lambda(r)=c_{\rho,H}$.
\end{thm}

\begin{proof}
\emph{Local marks near total agreement.}
Work first under the original physical law in finite volume. Write $E_\epsilon=\{1-|q_{12}|\le\epsilon\}$. For a direct pair $e$ and a block of $m$ pairs as in \eqref{eq:small}, the expectation of $M_e\one_{E_\epsilon}$ equals that of $(J/m)\one_{E_\epsilon}$ by symmetry. With $\theta$ as in \eqref{eq:small}, use that estimate below the cutoff and $J/m\le m^{1-\theta}(J/m)^2$ above the cutoff. The bounds $J/m\le1-|q_{12,B}|$, $(1-|q_{12}|)^2\one_{E_\epsilon}\le\epsilon(1-q_{12}^2)$ and \eqref{eq:window} give
\[
 T^{-1}\E_\base[M_e\one_{E_\epsilon}]
 \le C_1m^{-p}+2W_\rho m^{1-\theta}
                   \big(\epsilon+(2m)^{-\gamma}\big).
\]
First take the limsups in $N$ and then $T\downarrow0$, keeping $m$ fixed to ensure $\beta\ge C_0m^4$. Send $\epsilon\downarrow0$ and then $m\to\infty$. The last power tends to zero since $\theta>\rho/2$.

On the ring, a union bound along consecutive edges now gives the same vanishing conclusion for a disagreement between any two fixed pair spins $\tau_i,\tau_j$. For the hierarchy choose a fixed dyadic block containing the two sites. Permute it so the pair becomes a direct pair. The event $E_\epsilon$ is invariant. Only the variances of bonds internal to this fixed block can change, since every exterior site is equidistant from all its members. On a box where all internal physical couplings have absolute value at most $K$, the density ratio of the two Gaussian laws is bounded uniformly in $N$ by a constant depending on the block and $K$. Indeed all the finitely many variances are uniformly bounded above and below away from zero. Under the permuted law the contribution from outside the box, divided by $T$, tends to zero uniformly as $K\to\infty$. To verify this, condition on all but the direct physical coupling $u$. The probability of a mark is $\tfrac12\operatorname{sech}^2(\beta u+\ell)$, whose integral in $u$ is $T$. For a tail of $u$ use the supremum of its Gaussian density outside the box. For each other internal coordinate use its Gaussian tail probability times a uniform bound on the density of $u$. This proves the claim by a finite union bound.

Thus for any fixed window of length $L$ the same iterated limit vanishes for
$T^{-1}\E_\base[(1-q_{12,B}^2)\one_{E_\epsilon}]$, by expanding the square. Averaging over translates gives the exact identity
\[
 \E_\base[(1-q_{12}^2)\one_{E_\epsilon}]
 =\E_\base[(1-q_{12,B}^2)\one_{E_\epsilon}]
       +\E_\base[(q_{12,B}-q_{12})^2\one_{E_\epsilon}].
\]
The second term divided by $T$ is at most $W_\rho L^{-\gamma}$. In passing to $\mu_T$ use a continuous cutoff equal to one on $[1-\epsilon,1]$ and zero below $1-2\epsilon$. Let $L\to\infty$ to prove \eqref{eq:nomass}. For fixed $u>0$, $Q_T(u/2)\to1$ by the first-moment bound for $d_T$. Since $d_T$ is nonincreasing, \eqref{eq:nomass} on the quantile interval $[u/2,u]$ gives $d_T(u)=o(T)$.

\emph{Convergence of the coefficient.}
Write $\mathcal H=h_g/\beta$, which is independent of $\beta$ at fixed $H$. Use the window matrix of \eqref{eq:windowtest} and set
\[
 Y_L=\frac2N\sum_{i<j}\frac{K_{ij}}{\sqrt{v_{ij}}}\,
                          g_{ij}\sigma_i\sigma_j,\qquad
 \E_\base Y_L=\beta(1-\E_\base q_{12,B}^2).
\]
Hold $N,H,L$ fixed during differentiation. Denote the Gibbs law by $G$ and let $a_{ij}=2K_{ij}/(N\sqrt{v_{ij}})$. Conditional on two replicas the Gaussian law is strongly log-concave and the difference of their $Y_L$ values has conditional mean zero by the same exchange as in Lemma~\ref{lem:derivative}. Hence
\[
 \E_g\Var_G Y_L
 \le\sum_{i<j} a_{ij}^2(1-\E_\base\tau_i\tau_j)
 \le \frac{C_\rho' L^{\rho-1}}{N\beta}.
\]
For the last inequality use \eqref{eq:lipschitz} without the factor $\beta^{-2}$, and
$1-\E_\base\tau_i\tau_j\le2(1-\E_\base|q_{12}|)\le2W_\rho/\beta$.
Indeed $1-\tau_i\tau_j\le(1-s\tau_i)+(1-s\tau_j)$ with $s$ the sign of $q_{12}$, taking $s=1$ at zero, and transitivity gives $\E_\base s\tau_i=\E_\base|q_{12}|$.

The derivative of $\E_\base Y_L$ in $\beta$ equals $\E_g\Cov_G(Y_L,\mathcal H)$. The derivative of the expected Gibbs entropy is $-\beta\E_g\Var_G\mathcal H$. For $b'>b>0$, Cauchy--Schwarz and the entropy bound $N\log2$ yield
\begin{align*}
 \abs{\E_{\base,b'}Y_L-\E_{\base,b}Y_L}
 &\le\left(\int_b^{b'} u\,\E_g\Var_{G_u}\mathcal H\,\dd u\right)^{1/2}
      \left(\int_b^{b'} \frac{C_\rho' L^{\rho-1}}{N u^2}\,\dd u\right)^{1/2}\\
 &\le C_\rho'' L^{(\rho-1)/2}b^{-1/2}.
\end{align*}
Here the subscripts $b,b'$ denote inverse temperatures. The window estimate allows us to replace either expectation by its global counterpart $u(1-\E_{\base,u}q_{12}^2)$ at cost at most $W_\rho L^{-\gamma}$. Pass to infinite volume and take $L$ dyadic in $[b,2b)$ for $b\ge1$. The resulting bound is $O_\rho(b^{-\gamma})$, uniform in $b'>b$. This proves the Cauchy criterion and \eqref{eq:massrate}. Positivity follows from \eqref{eq:trimmed} at $y=1$. Finally truncate away from one and apply \eqref{eq:nomass} to pass the weighted integral through vague convergence.
\end{proof}

\subsection{Mass outside a peak}
Figure 13 and the paragraph preceding it in \cite{FPRT} motivate a distinction between discrepancies of a fixed size and the entire mass outside a peak. The following bounds do not require a density or an atom at the top of the support. Write $L_1(T)=\log(1/T)$ and $L_{j+1}(T)=\log L_j(T)$, using any fixed number of iterations at sufficiently small $T$.

\begin{cor}\label{cor:outside}
Under the assumptions of Theorem~\ref{thm:levels}, there are $c_1,c_2>0$ such that for all sufficiently small $\epsilon,T>0$,
\begin{equation}\label{eq:far}
 c_1 T\min\{\log(1/\epsilon),\log(1/T)\}
 \le \mu_T([0,1-\epsilon])\le W_\rho T/\epsilon .
\end{equation}
For $s\ge0$ and $s+T$ sufficiently small, every interval $J$ of length at most $s$ satisfies
\begin{equation}\label{eq:onepeak}
 1-\mu_T(J)\ \ge\ c_2 T\log\frac1{s+T}.
\end{equation}
For every fixed $k\ge1$, all sufficiently small $T>0$ and every set $S$ of at most $k$ points,
\begin{equation}\label{eq:manypeaks}
 1-\mu_T(S)\ \ge\ c_2 T L_k(T).
\end{equation}
\end{cor}
\begin{proof}
Put $y=\delta\min\{\log(1/\epsilon),\log(1/T)\}$ with $0<\delta<\kappa$ and $C\delta<1$. For small enough $\epsilon,T$, $y\ge1$ and \eqref{eq:scale} gives $d_T(Ty+)\ge c\epsilon^{C\delta}>2\epsilon$. All ranks below $Ty$ thus have $Q_T(u)<1-\epsilon$. The upper bound follows from $\int d_T\le W_\rho T$. For \eqref{eq:onepeak} we can assume $\mu_T(J)\ge1/2$. By the upper bound in \eqref{eq:far}, $J$ meets $(1-3W_\rho T,1]$. It therefore misses $[0,1-2(s+3W_\rho T)]$. The lower bound in \eqref{eq:far} now gives \eqref{eq:onepeak} after decreasing the constant.

For \eqref{eq:manypeaks} take $0<2\delta<\kappa$ with $2C\delta<1$. Use
\[
 y_j=\delta L_{k-j+1}(T),\qquad 1\le j\le k.
\]
On $Ty_j<u<2Ty_j$, \eqref{eq:scale} puts $d_T(u)$ in $[c e^{-2Cy_j},C/y_j]$. These intervals are disjoint for small $T$, since $y_{j+1}=\delta e^{y_j/\delta}$. The last lower endpoint is $cT^{2C\delta}>2W_\rho T$. On $1/2<u<1$ we have $d_T(u)\le2W_\rho T$. This gives $k+1$ disjoint intervals of values, each carrying mass at least $\delta T L_k(T)$. At least one is missed by the image of $S$ under $r\mapsto1-r^2$. Decreasing $c_2$ if necessary proves the result.
\end{proof}

For sufficiently small fixed $\epsilon$, the probability of an absolute overlap at most $1-\epsilon$ is of order $T$. Equation \eqref{eq:onepeak} rules out a decomposition of the absolute law into one atom and a remainder of total mass $O(T)$. Even a peak of vanishing width leaves a remainder of mass growing faster than $T$ in relative terms. The lower bounds include any additional atoms. They do not identify how much of the remainder is continuous.

\section{The first-order distribution at zero temperature}\label{sec:joint}
We now keep $H$ fixed. We prove uniqueness of the measure in Corollary~\ref{cor:vague} and give a second formula, in terms of ground-state ties, for the first-order law on cooling. In this section $N\to\infty$ and $\beta\to\infty$ can be taken jointly at arbitrary relative speeds. Write $\mu_{N,T}$ for the physical law of $|q_{12}|$ and set
\[
 \nu_{N,T}(\dd r)=T^{-1}(1-r^2)\mu_{N,T}(\dd r).
\]
The symbol $\nu$ here denotes a finite measure on $[0,1]$, separate from the private field law in Section~\ref{sec:sampling}.

\begin{thm}\label{thm:first}
Fix $1<\rho<2$ and $H\ge0$. In either model there exists a unique locally finite measure $\Lambda$ on $[0,1)$ such that, jointly as $N\to\infty$ and $T\downarrow0$,
\begin{equation}\label{eq:first}
 \nu_{N,T}\ \Longrightarrow\ \nu=(1-r^2)\Lambda(\dd r)\quad\text{on }[0,1],
 \qquad \nu(\{1\})=0 .
\end{equation}
Here $\nu([0,1])=c_{\rho,H}$, whereas $\Lambda([0,1))=\infty$. For every continuous $f$ with finite left derivative at one,
\begin{equation}\label{eq:expand}
 \int f\,\dd\mu_{N,T}
  = f(1)+T\int_{[0,1)}(f(r)-f(1))\,\dd\Lambda(r)+o(T).
\end{equation}
Equations \eqref{eq:first} and \eqref{eq:expand} hold also with $\mu_T$ in place of $\mu_{N,T}$.
\end{thm}

\paragraph{Finite formula.}
Write $h_g(s)/\beta=u_s\cdot g$. At $H=0$ take one representative of each pair $s,-s$, and at $H>0$ take all configurations. Omit any zero-amplitude coordinates. For distinct representatives $s,t$, let $r_{st}=|N^{-1}s\cdot t|$ and
\[
 C_{st}=\{g:u_s\cdot g=u_t\cdot g=\max_v u_v\cdot g\}.
\]
With $\phi$ the joint standard Gaussian density and $\dd S$ Lebesgue measure on the tie hyperplane, define
\begin{equation}\label{eq:faces}
 \nu_{N,0}=\sum_{\{s,t\}}
 \frac{2(1-r_{st}^2)}{\|u_s-u_t\|}
     \left(\int_{C_{st}}\phi(g)\,\dd S(g)\right)\delta_{r_{st}} .
\end{equation}
The sum uses unordered pairs. Then $\nu_{N,0}\Rightarrow\nu$ as $N\to\infty$. Thus the first-order law can be computed using only finite Gaussian surface integrals. The formula is large even at moderate $N$.

\paragraph{Plan.}
It suffices to prove convergence of $\beta(1-\E_\base X_I)$ for every fixed even set $I$. At a fixed temperature Proposition~\ref{prop:local} retrieves $\E_\base X_I$ by evaluating densities. Its error estimates depend on $\beta$. Here we instead compare expected log partition functions in energy units. This avoids conditioning on an event of probability of order $T$.

\subsection{Changing a finite set of couplings}
For an energy $U$ define
\[
 \mathcal P_\beta(U)=\beta^{-1}\log\left(2^{-N}\sum_s e^{\beta U(s)}\right).
\]
It changes by at most $\|V\|_\infty$ on adding $V$. All couplings in this section are in energy units. Write $\mathcal H=h_g/\beta$ as before.

\begin{lem}\label{lem:finitechange}
For a fixed finite list of physical bonds, replace their couplings by prescribed real numbers. One may also set the fields at finitely many sites to zero. The expected change of $\mathcal P_\beta$ has a unique joint limit as $N,\beta\to\infty$.
\end{lem}
\begin{proof}
Let $D$ contain these coordinates, omitting fields if $H=0$. We first prove joint convergence of the gauged vector $Y_D$. Let $w$ be smooth and bounded with bounded gradient and $\bar w$ its translation average as in Section~\ref{sec:local}. For two physical replicas, condition on both spin configurations. The difference $\bar w(Y^1)-\bar w(Y^2)$ has conditional mean zero by the exchange of Section~\ref{sec:sampling}. Apply Brascamp--Lieb to that difference. In any translate the gradient vanishes when all the gauge signs agree for the two spins. Each coordinate is used at most $2|D|$ times. Therefore
\[
 \E_g\Var_G\bar w(Y)\le\frac{C_{D,w}}{N}
  \sum_{e\in D}\PP_\base\big(\chi_e(\sigma^1)\ne\chi_e(\sigma^2)\big)
 \le \frac{C_{D,w,H}}{N\beta}.
\]
For bonds the last inequality was proved in Section~\ref{sec:mass}. For a field with $H>0$, use $\beta H(1-\E_\base\tau_i)=\E_\base g_i\sigma_i^1\le\E|g_i|$. Applying the entropy integration in the proof of Theorem~\ref{thm:weight} with $\bar w$ in place of $Y_L$ gives
\[
 |\E_{\base,b'} w(Y_D)-\E_{\base,b} w(Y_D)|\le C_{D,w,H} b^{-1/2},
 \qquad b'>b\ge1.
\]
The fixed-$b$ limit exists by Lemma~\ref{lem:block}. Tightness follows from $|Y_e|=|g_e|$. Hence the joint limit exists. Under the physical law a single sampled spin configuration is uniform and independent of $Y$, by \eqref{eq:gauge}. Thus the original Gaussian coordinates in $D$ together with the sampled spins on their endpoints have a joint limit as well.

Interpolate from the energy coefficients $c_e g_e$ to fixed values $u_e$ by $(1-t)c_e g_e+tu_e$, $0\le t\le1$, where the $c_e$ have positive limits. At each $t<1$ change the integration variables to the interpolated coefficients divided by $c_e$. The expected derivative is an expectation in the original system of a sum of single-sample spin products times functions of the Gaussians in $D$. These functions are the Gaussian density ratio times $(u_e-c_e g_e)/(1-t)$ in the new variables. They converge uniformly on compacts, with uniformly integrable tails for each fixed $t<1$ by Gaussian integration. The preceding joint convergence applies. Before changing variables the expected absolute derivative is bounded by $\sum_e(|u_e|+c_e\E|g_e|)$ uniformly in $t,N,\beta$. Integrate in $t$ to conclude.
\end{proof}

\subsection{Controlling the bonds outside a prescribed neighborhood}
Let $A_0$ be a fixed number of auxiliary sites in a block of bounded size. Let $\mathcal H^\circ$ delete all terms meeting $A_0$. In the hierarchy use nested dyadic neighborhoods $B_L\subset B_M$ of that block. On the ring use concentric neighborhoods of radii $L,M$ around a site in it. Let $L\le M/4$ be sufficiently large and take $N\ge4M$. Select a reference site $i$ in the original bounded neighborhood outside $A_0$. For any choice of signs $d=(d_a)_{a\in A_0}$ define
\[
 U_d=\sum_{a\in A_0,\ j\notin B_M} d_a\sqrt{v_{aj}}\,g_{aj}\sigma_i\sigma_j .
\]
These are the remaining bonds from $A_0$ after restricting to $\sigma_a=d_a\sigma_i$. Their Gaussians are independent of $\mathcal H^\circ$.

\begin{lem}\label{lem:tail}
Uniformly in $\beta\ge1$, $N\ge4M$ and translates of the bounded neighborhood,
\begin{equation}\label{eq:tailsmall}
 \E\left|\mathcal P_\beta(\mathcal H^\circ+U_d)
         -\mathcal P_\beta(\mathcal H^\circ)\right|=o_M(1).
\end{equation}
The same holds on adding bounded deterministic shifts to finitely many surviving Gaussian bond coefficients of variances bounded away from zero. The Gaussian parts of these coefficients are retained. Uniformity then requires a bound on the number and size of these changes and a common positive lower variance bound.
\end{lem}
\begin{proof}
For any list of Gaussian bonds with energy variances $w_e$, multiply their amplitudes by $s\ge0$. The expected pressure $\Phi(s)$ is convex in $s$, nondecreasing, and concave in $s^2$. Indeed,
\[
 \Phi'(s)=s\beta\sum_e w_e(1-\E\chi_e(\sigma^1)\chi_e(\sigma^2)).
\]
For the last claim, conditional on the replicas apply the exchange and Brascamp--Lieb argument of Lemma~\ref{lem:derivative} to the difference of the two values of $\sum_e\sqrt{w_e}g_e\chi_e$. This gives $\Phi''(s)\le\Phi'(s)/s$. The argument applies to centered Gaussian systems with arbitrary subsets of terms absent and to repeated independent copies of the same bond. We use it before any deterministic shifts.

Removing all the terms incident to $A_0$ from the physical system costs at most a constant $C_{A_0}$ in expected pressure. Indeed the loss is bounded by the amplitude derivative at one by convexity. For each bond use $\beta(1-\E_\base\tau_i\tau_j)\le2W_\rho$, sum the bounded row variances, and for each local field use $H\E|g_i|$.

Consider now the bonds with $k\in B_L\setminus A_0$ and $j\notin B_M$. Double their amplitudes, writing $\Phi_\circ(s),\Phi(s)$ for the cavity and full expected pressures at multiplier $s$. By convexity in amplitude in the cavity and concavity in variance in the full system,
\begin{align*}
 \beta\sum_{k,j}v_{kj}(1-\E_\circ\tau_k\tau_j)
   &=\Phi_\circ'(1)\le\Phi_\circ(2)-\Phi_\circ(1)\\
   &\le\Phi(2)-\Phi(1)+C_{A_0}
    \le \tfrac32\Phi'(1)+C_{A_0}
    \le C(LM^{1-\rho}+1).
\end{align*}
Here $\E_\circ$ uses two replicas of $\mathcal H^\circ$. Adding back independent centered interactions can only increase expected pressure. The last step uses the physical bond bound and the row tail.

For these $j,k$ we have $v_{aj}\le C v_{kj}$. For $k\ne i$ the surviving bond $i,k$ gives
\[
 \beta(1-\E_\circ\tau_i\tau_k)
   =\E_\circ[g_{ik}\sigma_i^1\sigma_k^1]/\sqrt{v_{ik}}\le C L^{\rho/2}.
\]
Use $1-\tau_i\tau_j\le(1-\tau_i\tau_k)+(1-\tau_k\tau_j)$, average over $k$ and apply the last two bounds. This gives
\[
 \beta\sum_{a,j}v_{aj}(1-\E_\circ\tau_i\tau_j)
   \le C\left(L^{\rho/2}M^{1-\rho}+M^{1-\rho}+1/L\right).
\]
By concavity in the variance of the fresh terms this bounds twice the expected pressure increment from $U_d$. Conditional on the cavity disorder the mean increment is nonnegative by Jensen's inequality. Its conditional standard deviation is at most $(\sum_{a,j}v_{aj})^{1/2}\le C M^{(1-\rho)/2}$ by Gaussian Poincar\'e. Take $M\to\infty$ and then $L\to\infty$ to obtain \eqref{eq:tailsmall}.

On a fixed compact box of the shifted coordinates the translated Gaussian density is bounded by a fixed multiple of the original one, with the box enlarged to include the shifts. Outside the box, the absolute increment at shifted couplings is bounded by the absolute increment at the original couplings plus twice the sum of absolute shifts, by the pressure Lipschitz bound. Let the box grow after $M\to\infty$ to prove the last assertion.
\end{proof}

\subsection{Recovering a finite product in energy units}
Let $I$ be a fixed set of $p\ge2$ sites, $p$ even, with $I\cap A_0=\varnothing$. Write $\chi_I=\prod_{j\in I}\sigma_j$. We first compare the system after prescribing all terms meeting $A_0$ inside $B_M$ with a system on the remaining sites. We consider the following two prescriptions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item $I\subset B_M$. The only nonzero prescribed terms form an energy $D(s_{A_0},s_I)$ of bonds from $A_0$ to $I$.
\item All prescribed terms vanish. A fixed bounded function $D(s_I)$, invariant under reversal of all spins in $I$, may be added to the surviving energy. Here $I$ need not be near $A_0$.
\end{enumerate}
In both cases all fields on $A_0$ are set to zero. Let $v$ denote the pattern of spins on $I$ up to simultaneous reversal. Put $w_v=\max_{s_{A_0}}D(s_{A_0},s_I)$, interpreted as $D(s_I)$ in the second case. This only depends on $v$. Let $w$ be the resulting function on spins. The prescribed energy, including the original exterior bonds of $A_0$, is denoted by $\mathcal H^{\rm pres}$. We claim
\begin{equation}\label{eq:maxgate}
 \left|\E\mathcal P_\beta(\mathcal H^{\rm pres})
          -\E\mathcal P_\beta(\mathcal H^\circ+w)\right|
             \le C/\beta+o_M(1).
\end{equation}
In case (ii) the error is uniform over the positions of a translated bounded auxiliary set disjoint from $I$.

For the lower bound drop the exterior bonds by Jensen's inequality and use a maximizing auxiliary assignment at cost $|A_0|\log2/\beta$. For the upper bound choose $j_0\in I$, write $v_j=s_js_{j_0}$ and set
\[
 B_v(\sigma)=b\sum_{j\in I\setminus\{j_0\}}(v_j\sigma_j\sigma_{j_0}-1),
 \qquad 2b\ge\max w-\min w,\quad b\ge0.
\]
This vanishes at pattern $v$ and is at most $-2b$ elsewhere. In particular $w_v+B_v\le w$ pointwise. Split the spin sum according to $v$ and the relative signs $d_a=\sigma_a\sigma_i$. Within each class the exterior terms equal $U_d$ and $D\le w_v$. Inserting $B_v$ leaves this class unchanged. Dropping the restrictions then bounds its normalized sum by
\[
 \exp\{\beta[w_v+\mathcal P_\beta(\mathcal H^\circ+B_v+U_d)]\}.
\]
There are only finitely many classes, independently of $M,N$. Apply Lemma~\ref{lem:tail} to bound the expected maximum of the absolute increments by their sum. Since $w_v+\mathcal P_\beta(\mathcal H^\circ+B_v)\le\mathcal P_\beta(\mathcal H^\circ+w)$, this proves \eqref{eq:maxgate}.

\begin{lem}\label{lem:potential}
For every real $\lambda$ there is a unique joint limit of
\[
 D_{N,\beta}(\lambda)=\E[\mathcal P_\beta(\mathcal H+\lambda\chi_I)
                                  -\mathcal P_\beta(\mathcal H)].
\]
\end{lem}
\begin{proof}
First replace $\mathcal H$ in both terms by $\mathcal H^\circ$ for $2^{p-2}$ auxiliary sites in a fixed bounded block. Use the rows of \eqref{eq:parity} in energy units in case (i). On maximizing over the auxiliary signs the energy becomes
\[
 \sum_{\varepsilon}|r\,\varepsilon\cdot s_I|=a_r+b_r\chi_I(s).
\]
As in \eqref{eq:parity} there are only two pattern values. For $p=2h$, the coefficient of $\chi_I$ equals
\[
 b_r=2^{p-2}|r|\,2^{-p}\sum_{j=0}^p(-1)^j\binom pj|p-2j|
     =(-1)^{h-1}|r|\binom{2h-2}{h-1}.
\]
The last equality follows by symmetry about $h$ and the identity $(p-2j)\binom pj=p[\binom{p-1}j-\binom{p-1}{j-1}]$. Reversing one column flips the sign of $b_r$. Choose the scale and sign to obtain $b_r=\lambda$. Compare this prescription with the zero prescription on the same neighborhood. For fixed $M$ the expected pressure difference converges jointly by Lemma~\ref{lem:finitechange}. By \eqref{eq:maxgate}, subtracting the constant $a_r$ approximates the desired cavity difference up to $C/\beta+o_M(1)$. Take $M\to\infty$ after the joint limsups. This proves the claim for every fixed cavity of the indicated size.

To restore the original system, fix $M$ and take $k$ disjoint translates of the neighborhood avoiding $I$, all at fixed positions before taking the joint limit. Let $E_j$ be the event that all the physical energy coefficients prescribed to zero in neighborhood $j$ have magnitude at most $\eta$. The events are independent. At fixed $M,\eta>0$ their probabilities are bounded below by $p_{M,\eta}>0$ uniformly in $N$ and the translates. For the random pressure difference $D$ inside the expectation defining $D_{N,\beta}$ one has $|D|\le|\lambda|$, and hence
\[
 \left|\E D-k^{-1}\sum_j\E[D\mid E_j]\right|
  \le |\lambda|/\sqrt{k p_{M,\eta}}
\]
by Cauchy--Schwarz against the average of the normalized indicators. On $E_j$, replacing those coefficients by zero costs at most $C_M\eta$ in the difference. All remaining coordinates keep their original joint law. By case (ii) of \eqref{eq:maxgate} with added energies $\lambda\chi_I$ and zero, the resulting expected difference is within $C/\beta+o_M(1)$ of the corresponding cavity difference. Each fixed cavity difference has a joint limit by the first part of this proof, where a larger neighborhood can be used to reach $I$. After the joint limsups take $k\to\infty$, then $\eta\downarrow0$, then $M\to\infty$. This proves uniqueness for $D_{N,\beta}$.
\end{proof}

\subsection{Differentiating twice and passing to all moments}
\begin{lem}\label{lem:secondlocal}
For every fixed even $I$, the quantity $\beta(1-\E_\base X_I)$ has a unique joint limit as $N,\beta\to\infty$.
\end{lem}
\begin{proof}
The empty set is immediate. For $p=|I|\ge2$, let $p_v$ denote the Gibbs probability of pattern $v$ after adding $\lambda\chi_I$, and $f_v=\chi_I(v)\in\{-1,1\}$. Then
\[
 D_{N,\beta}''(\lambda)
 =4\beta\sum_{v:f_v=1,\ w:f_w=-1}\E p_vp_w,
 \qquad D_{N,\beta}''(0)=\beta(1-\E_\base X_I).
\]
We show that these second derivatives have a common Lipschitz bound. Conditional on all but the internal bond energies $y=(y_e)_{e\subset I,\,|e|=2}$ the probabilities are proportional to $\exp(\beta h_v)$ with
\[
 h_v=c_v+a_v\cdot y+\lambda f_v,\qquad (a_v)_e=\chi_e(v).
\]
All $c_v$ are independent of $y,\lambda$ under this conditioning. The $a_v$ are distinct vertices of a sign cube, and no three are collinear. All the Gaussian variances here have positive lower bounds for fixed $I$.

For a pair $v,w$ in the sum choose $e$ with $(a_v)_e\ne(a_w)_e$ and put $b=(f_v-f_w)/((a_v)_e-(a_w)_e)=\pm1$. The operator $D_*=\partial_\lambda-b\partial_{y_e}$ gives equal derivatives to $h_v,h_w$. Consequently
\[
 |D_*(p_vp_w)|\le8\beta\sum_{u\ne v,w}p_vp_wp_u .
\]
Write $\varphi_e$ for the Gaussian density of $y_e$. Conditional on the other coordinates, integration by parts gives
\[
 \left|\int \partial_{y_e}(p_vp_w)\varphi_e(y_e)\,\dd y_e\right|
 \le \|\varphi_e'\|_\infty\int e^{-\beta|h_v-h_w|}\,\dd y_e
 = \|\varphi_e'\|_\infty/\beta .
\]
Here $p_vp_w\le e^{-\beta|h_v-h_w|}$ and $|\partial_{y_e}(h_v-h_w)|=2$. Also
\[
 p_vp_wp_u\le \exp\left\{-\tfrac\beta2
                         (|h_v-h_w|+|h_v-h_u|)\right\}.
\]
The two differences have a joint Gaussian density uniformly bounded by noncollinearity, irrespective of their means. Thus the triple expectation is $O_I(\beta^{-2})$. Combining these estimates gives $|D_{N,\beta}'''(\lambda)|\le C_I$ for all $\lambda$. The centered second difference quotient at step $a>0$ approximates $D_{N,\beta}''(0)$ within $C_I a$. Apply Lemma~\ref{lem:potential} first, then take $a\downarrow0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:first} and the finite formula]
For fixed $j\ge1$, Taylor's inequality on $[-1,1]$ and averaging over translates, which cancels the linear term, give
\[
 \left|\beta\E_\base(q_{12,B}^{2j}-q_{12}^{2j})\right|
        \le j(2j-1)W_\rho L^{-\gamma}.
\]
For fixed $L$, expand $\beta(1-\E_\base q_{12,B}^{2j})$ as the average of the quantities in Lemma~\ref{lem:secondlocal} over ordered tuples, cancelling repeated indices modulo two. Letting $L\to\infty$ proves joint convergence of $\beta(1-\E_\base q_{12}^{2j})$ for every $j$. Consecutive differences give all even moments of $\nu_{N,T}$, including its mass. These measures have mass at most $W_\rho$, and polynomials in $r^2$ are dense in $C[0,1]$. This proves joint weak convergence to a unique finite measure $\nu$.

For each $T$ we already have the infinite-volume law. Taking $N$ large at each temperature shows that $\beta(1-r^2)\mu_T$ has the same limit. Theorem~\ref{thm:weight} gives $\nu(\{1\})=0$ and its total mass. Dividing by $1-r^2$ on compact subsets of $[0,1)$ gives the unique vague limit $\Lambda$, of infinite total mass by Corollary~\ref{cor:vague}. For \eqref{eq:expand} use the continuous test $(f(r)-f(1))/(1-r^2)$ extended by $-f'(1-)/2$ at $1$.

Finally hold $N$ fixed. The energy vectors $u_s$ are distinct and have the same norm. Thus no three are collinear. In the partition function over representatives, denote the probabilities by $p_s$. For a pair $s,t$ use the unit normal $n=(u_s-u_t)/\|u_s-u_t\|$ and write $g=y+zn/(\beta\|u_s-u_t\|)$, with $y\perp n$. Except on a hyperplane-null set of $y$, the two representatives are either the only maximizers at $y$, or strictly below some competitor. In the first case $p_sp_t$ tends to $e^z/(1+e^z)^2$ and in the second to zero. The bound $p_sp_t\le e^{-|z|}$ and $\phi(g)\le\phi(y)$ give domination. Since the first limiting function integrates to one, changing variables in $2\beta\E p_sp_t$ proves \eqref{eq:faces} as the fixed-$N$ limit of $\nu_{N,T}$. For each $N$ take $T_N\le1/N$ so that the latter two measures differ by at most $1/N$ in bounded Lipschitz distance. Joint convergence proves $\nu_{N,0}\Rightarrow\nu$.
\end{proof}

\begin{cor}\label{cor:profile}
For $y>0$ set
\[
 Q_*(y)=\inf\{r\in[0,1):\Lambda([0,r])\ge y\}.
\]
At every continuity point of $Q_*$,
\begin{equation}\label{eq:profile}
 \lim_{T\downarrow0} Q_T(Ty)=Q_*(y).
\end{equation}
The same holds with the finite-volume quantile in the joint limit. Extending $Q_T(Ty)$ by one when $Ty\ge1$, we also have
\[
 \int_0^\infty |Q_T(Ty)-Q_*(y)|\,\dd y\longrightarrow0,\qquad
 \int_0^\infty (1-Q_*(y)^2)\,\dd y=c_{\rho,H}.
\]
In particular $Q_*(y)<1$ for each finite $y$, and $Q_*(y)\uparrow1$ as $y\to\infty$.
\end{cor}
\begin{proof}
By \eqref{eq:first}, $T^{-1}\mu_T([0,r])\to\Lambda([0,r])$ at continuity points $r<1$ of the latter function. Its values grow without bound as $r\uparrow1$. At a continuity point $y$ of the generalized inverse one can bracket $Q_*(y)$ arbitrarily closely by continuity points of the cumulative mass with values strictly below and strictly above $y$, omitting the lower bracket if $Q_*(y)=0$. This proves \eqref{eq:profile}, including the joint version. The pushforward of Lebesgue measure on $(0,\infty)$ under $Q_*$ is $\Lambda$ by inversion. Hence the second integral equals $\int(1-r^2)\,\dd\Lambda$. The nonnegative functions $1-Q_T(Ty)^2$ converge almost everywhere and their integrals converge to that integral by \eqref{eq:first}, so convergence holds in $L^1$ by integrating the pointwise minimum. The same reasoning for $1-Q_T(Ty)$ uses \eqref{eq:expand} with $f(r)=r$. This proves the first integral as well.
\end{proof}

The profile describes a vanishing fraction of replica pairs. For each fixed $y$ it probes a probability of order $T$, while fixed positive ranks converge to one. It leaves open whether $Q_*$ has intervals of constancy or jumps. It also leaves open continuity of the overlap distribution at fixed low temperature.

\section{Finite error bounds and identification of atoms}\label{sec:error}
The infimum in Theorem~\ref{thm:formula} gives upper bounds on integrated quantiles. We show that an independent lower bound on just one moment turns these into a converging error bound for the whole law. The cost of evaluating the finite sums and integrals can be large. We claim no polynomial running time.

\subsection{A lower bound on the second moment}
Let $m$ and $L$ be powers of two with $1\le L\le m/2$. Set $U_{m,L}=\E_\base q_{12,B}^2$ at size $m$ for an admissible window of size $L$. This quantity can also be calculated from the one-sample expression \eqref{eq:windowtest} without extra terms. Define
\begin{equation}\label{eq:lower}
 \ell_{m,L}=\max\left\{0,\ U_{m,L}-W_\rho T L^{-\gamma}
       -\sqrt{2 C_\rho/\alpha}\,(L/m)^{(\rho-1)/2}-L/m\right\}.
\end{equation}
\begin{lem}\label{lem:second}
One has $\ell_{m,L}\le m_2:=\int r^2\,\dd\mu(r)$. For $L\to\infty$ and $L/m\to0$, $\ell_{m,L}\to m_2$.
\end{lem}
\begin{proof}
Take $N$ a multiple of $m$, and compare the physical and split systems using $T_K$ in \eqref{eq:windowtest}, keeping the weights in the test fixed at their physical values. By \eqref{eq:block}, \eqref{eq:lipschitz} and Lemma~\ref{lem:lipschitz} the difference of the expectations of the test is bounded by $\sqrt{2 C_\rho/\alpha}(L/m)^{(\rho-1)/2}$.

In the split expectation each term $1-\E\tau_i\tau_j$ is multiplied by the ratio $\tilde b_{ij}/b_{ij}$ of split to original amplitudes. In the hierarchy every length $L$ window stays inside a block and each such ratio is at most one. On the ring, for a window contained in one block every ratio is one since $L\le m/2$. At most a fraction $L/m$ of translates cross a cut. On those translates pairs crossing blocks have ratio zero and the remaining pairs have ratio one. Their total contribution per such window is at most one, since $0\le1-\E\tau_i\tau_j\le1$. Therefore the split expectation is at most $1-U_{m,L}+L/m$. In the original system the expectation equals $1-U_{N,L}$. Now use $0\le U_{N,L}-\E_\base q_{12}^2\le W_\rho T L^{-\gamma}$ from \eqref{eq:window} and translation invariance, and let $N\to\infty$. This proves the lower bound. Applying the same window estimate at size $m$ shows $U_{m,L}\to m_2$ under the stated growth conditions.
\end{proof}

\subsection{A finite discrete approximation}
Choose finitely many ranks $x_i\in(0,1)$, each with any upper bound $b_i$ from \eqref{eq:inf}. Set
\begin{equation}\label{eq:majorant}
 C(x)=\min\left\{1-x,\ \min_i[b_i+(x_i-x)_+]\right\},\qquad
 \widehat A=\text{least concave majorant of } C\text{ on }[0,1].
\end{equation}
The graph is obtained from the upper hull of finitely many vertices. Let $\widehat Q$ be the negative slope of $\widehat A$ off its vertices. Put mass equal to the horizontal length of each linear segment at its negative slope, giving a probability measure $\widehat\mu$.

\begin{thm}\label{thm:error}
The construction satisfies
\begin{equation}\label{eq:W2}
 \boxed{\displaystyle
 W_2^2(\mu,\widehat\mu)\le
 \int_0^1 \widehat Q(u)^2\,\dd u-\ell_{m,L}.}
\end{equation}
Here $W_2$ is the quadratic Wasserstein distance. Take increasingly fine rank grids, for example $x_i=i/k$ for $1\le i<k$. Use $m=2^k$, $t=m^{-(\rho-1)/2}$ in the bound for each $b_i$, and $L=2^{\lfloor k/2\rfloor}$. Then the right side of \eqref{eq:W2} tends to zero. A positive real $t$ works as well as rational $t$ by continuity.
\end{thm}
\begin{proof}
By monotonicity and the Lipschitz bound on $A$, $A\le C\le\widehat A$. Every slope of $C$ lies in $[-1,0]$ and $C(1)=0$. Chords of its graph have slopes in the same range, so $\widehat Q$ is nondecreasing with values in $[0,1]$, and $\widehat A(x)=\int_x^1\widehat Q$. Therefore
\[
 \int_0^1 Q(u)(\widehat Q(u)-Q(u))\,\dd u\ge0.
\]
Indeed write $Q(u)=\int_0^1\one_{\{Q(u)>r\}}\dd r$ and use $\widehat A\ge A$ on each upper interval. Expanding $\int(\widehat Q-Q)^2$ and using Lemma~\ref{lem:second} proves \eqref{eq:W2} by coupling both quantiles with the same uniform random variable.

To see convergence on the specified grids, $B_m(x,t)$ is nonincreasing in $x$ since $x^{-1}\log\E e^{xX}$ is nondecreasing. Theorem~\ref{thm:formula} gives pointwise convergence at fixed interior ranks and the correction in \eqref{eq:inf} tends to zero. Monotonicity and continuity of the limit give convergence at any ranks approaching a fixed interior point. Thus $C\to A$ there, and uniformly on $[0,1]$ by the common Lipschitz bound. If $C\le A+\epsilon$ then $\widehat A\le A+\epsilon$ by concavity of the right side. Uniform convergence of concave functions implies convergence of slopes at differentiability points of the limit, as seen by bounding slopes between difference quotients to the left and right. Bounded convergence and Lemma~\ref{lem:second} finish the proof.
\end{proof}

\paragraph{What an error bound gives.}
If the square root of \eqref{eq:W2}'s right side is $e$, the error for any $1$-Lipschitz test is at most $e$. For distribution functions $F,\widehat F$ of $\mu,\widehat\mu$ and $\eta>0$,
\[
 \widehat F(r-\eta)-e^2/\eta^2
 \ \le\ F(r)\ \le\ \widehat F(r+\eta)+e^2/\eta^2 .
\]
This follows by Markov's inequality in the quantile coupling. To bound individual atoms one must account for mass arbitrarily close to $r$. Formula \eqref{eq:inverse} handles this by using both endpoints of the maximizing interval. A plot of a finite approximation cannot by itself distinguish a narrow continuous component from an atom.

\paragraph{Finite integration.}
All quantities in \eqref{eq:W2} use finite spin sums and Gaussian integrals. The bound remains valid if $b_i$ are rounded up and $U_{m,L}$ is rounded down. For convergence the largest rounding error in these inputs should tend to zero. In \eqref{eq:response} the logarithm of the partition ratio has magnitude at most $\sqrt t\sum_i|z_i|$. The inner expectation is at least one by Jensen's inequality applied twice, first over spins and then over $z$. Truncating the Gaussian integrals to boxes thus allows explicit tail control by Gaussian exponential moments. Before taking logarithms one can improve any lower enclosure of the full inner expectation by taking its maximum with one. On compact boxes ordinary interval bounds on the finite sums converge under subdivision. This supplies arbitrarily accurate one-sided inputs in principle.

\subsection{Consequences for the shape question}
As an illustration, let $D_j$ be the smallest $W_2$ distance of $\mu$ to a probability measure on at most $j$ points of $[0,1]$. It is the minimum of
\[
 \left(\int\min_{\ell\le j}|r-a_\ell|^2\,\dd\mu(r)\right)^{1/2}
           \quad\text{over }(a_1,\ldots,a_j)\in[0,1]^j .
\]
The same finite minimization with $\widehat\mu$ in place of $\mu$ gives $\widehat D_j$ and $|D_j-\widehat D_j|\le e$ by the triangle inequality. Thus $\widehat D_2>e$ would exclude a two-point absolute overlap law at specified model parameters. Theorem~\ref{thm:levels} already gives the qualitative exclusion at sufficiently low temperature. This test is designed for a specified temperature.

In a different regime the classification is immediate. Under the sufficient concentration condition in \cite[Theorem 2]{FPRT}, $\beta^2 S_\infty\E\operatorname{sech}^4(\beta HZ)<1$ for $Z$ standard normal and $S_\infty$ the row-sum bound there, the signed overlap converges to a single point, equal to $A(0)$ for $H>0$ and to zero for $H=0$. Theorem~\ref{thm:levels} goes beyond the exclusion of a one-point absolute law at low temperature. It allows the number of atoms to be finite at each positive temperature and to grow without bound on cooling. The formula for $A$ does not yet settle whether its slope varies continuously over an interval there. The connected-support results for the mean-field Sherrington--Kirkpatrick model \cite{Lopatto} rely on a scalar Parisi equation which we have not established for these spatial models.

\section{The limit as the variance exponent decreases to one}\label{edge:sec1}
We return to the distribution $\mu=\mu_{\rho,T,H}$ of Theorem~\ref{thm:formula}. In this section and the next four sections the volume limit is always taken first. The row sum $S_\rho$ of Section~\ref{sec:intro} tends to infinity, so the effective inverse temperature changes even if $T$ is held fixed.
We use the SK convention with covariance $Nq^2/2$ up to an additive constant. Let $\gamma_*$ be the unique zero-field minimizer of the zero-temperature Parisi functional defined in Section~\ref{edge:secparisi}. Write $\nu_*=\dd\gamma_*$ on $[0,1)$, with $\gamma_*(0-)=0$, and define
\begin{equation}\label{edge:profile}
 q_*(y)=\inf\{r\in[0,1):\gamma_*(r)\ge y\},\qquad \inf\varnothing=1 .
\end{equation}
The variable $y$ is a rescaled probability rank. The normalization of the next result is essential since the unscaled law converges to $\delta_1$.

\begin{thm}\label{edge:main}
In either geometry take $\rho\downarrow1$, with $T>0$ and $H\ge0$ possibly depending on $\rho$, subject to
\[
 b=\frac{\sqrt{S_\rho+2}}{T}\ \longrightarrow\infty,\qquad
 H/\sqrt{S_\rho+2}\longrightarrow0 .
\]
Let $\mu=\mu_{\rho,T,H}$ and $Q$ be its increasing quantile, extended by one at ranks at least one. Then
\begin{align}
 \int_0^\infty |Q(y/b)-q_*(y)|^2\,\dd y&\longrightarrow0,\label{edge:L2}\\
 b\,\mu&\longrightarrow\nu_*\quad\text{vaguely on }[0,1).\label{edge:vague}
\end{align}
In particular, for $0<R<1$,
\begin{equation}\label{edge:cdf}
 \boxed{\displaystyle \sup_{0\le r\le R}
    \left|\frac{\sqrt{S_\rho}}{T}\,\mu([0,r])-\gamma_*(r)\right|
       \longrightarrow0.}
\end{equation}
Corollary~\ref{edge:corweight} gives the corresponding expansion for test functions on the closed interval, with no additional weighted mass at one. The extra $2$ in $b$ is a convenient diagonal completion. It can be dropped in the hypotheses and in \eqref{edge:vague}.
\end{thm}

By \cite[Theorem 1.3]{HBC}, $\nu_*$ has a smooth density, has no atoms and charges every open interval in $[0,1)$. In particular for any fixed $0\le a<c<1$, writing $p=\gamma_*(c)-\gamma_*(a)>0$, we obtain
\begin{equation}\label{edge:interval}
 \mu([a,c])\sim p\,T
 \begin{cases}
  \sqrt{(\rho-1)/2} &\text{on the ring},\\
  \sqrt{2\log(2)(\rho-1)} &\text{in the hierarchy}.
 \end{cases}
\end{equation}
Here $\sim$ denotes convergence of the ratio to one. For every $0<R<1$, the largest individual atom on $[0,R]$ is $o(T/\sqrt{S_\rho})$. The length of the largest open interval inside $[0,R]$ with zero mass tends to zero. These assertions follow by uniform convergence in \eqref{edge:cdf}, continuity and strict increase of $\gamma_*$. For the gap assertion, every interval of any prescribed minimum length contains a member of a fixed finite family of intervals with strictly positive limiting masses.

\begin{thm}\label{edge:positive}
If $\rho\downarrow1$, $b\to b_0\in(0,\infty)$ and $H/\sqrt{S_\rho+2}\to0$, then $\mu_{\rho,T,H}$ converges in quadratic Wasserstein distance to the ordinary zero-field SK Parisi probability measure at inverse temperature $b_0$. For $b_0>1$ this limiting measure has a smooth density on $[0,r_{b_0})$ of full support there and a single atom at the upper endpoint $r_{b_0}$ by Lopatto \cite[Theorem 1.1]{LopattoZero}.
\end{thm}

\paragraph{Scope.}
Theorem~\ref{edge:main} applies in particular at fixed physical $T,H$. For any finite list of disjoint nontrivial intervals strictly below one, all receive positive mass simultaneously for every $\rho$ sufficiently close to one. The threshold can depend on the intervals. The theorem does not allow us to fix $\rho$ first and then let their lengths tend to zero. Similarly, the vanishing of the largest rescaled atom on compact subsets does not bound the sum of all the atomic masses there.

\paragraph{Relation to other results.}
Aronow, Lopatto, Marinari and Parisi \cite{ALMP} consider the local high-dimensional limit for the Edwards--Anderson model. Goel \cite{Goel,GoelLocal} studies the ordinary pressure on weighted graphs and local overlaps. We need a comparison for a fractional moment, uniform in the variance of the additional field. Our proof builds on the finite-grid fluctuation estimates of Aronow and Lopatto \cite{AL} and the window interpolation of \cite[Appendix B]{FPRT}. We keep one specified height of the Gaussian recursion and control the error through the largest matrix entry. Section~\ref{edge:ident} then identifies the global quantile using the response and a second moment.

\section{A comparison uniform in the auxiliary variance}\label{edge:matrix}
Let $K$ be symmetric, nonnegative entrywise, positive semidefinite, stochastic and invariant under a transitive group of permutations of $N$ sites. Set $\delt=\max_{ij}K_{ij}$. Define
\[
 X_K(\sigma)=\sum_{ij}\sqrt{K_{ij}/2}\,g_{ij}\sigma_i\sigma_j,
 \qquad
 Q_K(\tau)=\frac1N\tau^\top K\tau,\qquad \tau_i=\sigma_i^1\sigma_i^2 .
\]
The ordered coordinates are independent, so the covariance is $NQ_K/2$. The diagonal adds only a centered Gaussian constant. For an unordered pair $i<j$, the two coefficients add to a centered Gaussian of variance $K_{ij}$. For $d>0$, $0<x<1$, $t\ge0$ let
\[
 F_K(d;x,t)=\frac{1}{Nx}\E_g\log\E_z
 \left(\sum_\sigma\exp\{d X_K(\sigma)+\sqrt t\,z\cdot\sigma\}\right)^x ,
\]
where $z$ is an independent standard Gaussian vector. The parameter $d$ in this section is an inverse temperature. We initially omit the physical field.

For a bounded, nonnegative, nondecreasing step function $v$ of $u\in(0,1)$ define $\psi(v)$ by a scalar recursion. At each jump of size $\Delta v$ and rank $u$, use the operation
\[
 T_{u,\Delta v}f(h)=u^{-1}\log\E\exp\{u f(h+\sqrt{\Delta v}\,Z)\},
 \qquad T_{0,a}f(h)=\E f(h+\sqrt a\,Z).
\]
Include the initial value as a jump from zero at rank zero. Start with $f(h)=\log(2\cosh h)$ and apply the operations in decreasing order of the ranks, evaluating the result at $h=0$. Subtract $v(1-)/2$ from the value thus obtained to define $\psi(v)$. This normalization makes the function invariant under an additional final jump at rank one, since that operation adds half its variance to the unnormalized log partition function. Let $e_x(u)=\one_{\{u>x\}}$. Put
\begin{equation}\label{edge:trial}
 \mathcal V_d(x,t)=\inf_{q}
 \left\{\psi(d^2 q+t e_x)+\frac{d^2+t}2-\frac{d^2}4\int_0^1(1-q(u)^2)\,\dd u\right\},
\end{equation}
where $q$ ranges over nondecreasing functions into $[0,1]$ up to null sets. The recursion extends continuously in $L^1$ as justified below.

\begin{prop}\label{edge:matrixprop}
For a numerical constant $C$ independent of all parameters,
\begin{equation}\label{edge:approx}
 0\le\mathcal V_d(x,t)-F_K(d;x,t)
       \le C d^2\min\{1,(\delt/d^2)^{1/3}\}.
\end{equation}
Moreover the scalar infimum has a minimizer $q$ satisfying
\begin{equation}\label{edge:boundq}
 d\int_0^1(1-q(u))\,\dd u\le \sqrt3 .
\end{equation}
\end{prop}

\subsection{The finite path and its derivatives}
Restrict $q$ first to a grid $0,\Delta,\ldots,1$ with $\Delta=1/J$. Set $c=s d^2$, $0\le s\le1$. Replace the scalar terminal function in the recursion by
\[
 \log\sum_\sigma \exp\{\sqrt{1-s}\,d X_K(\sigma)+h\cdot\sigma\}.
\]
Use independent $N$-dimensional Gaussian increments along the path $v=cq+t e_x$. Complete the path by a final jump at height one to total variance $c+t$. Use the unnormalized recursion, average the value at $h=0$ over $g$ and divide by $N$. Add the correction $-(c/4)\int(1-q^2)$ to define $\mathcal I_s(q)$. At $s=0$ this equals $F_K(d;x,t)$ for every $q$. At $s=1$ it is the objective in \eqref{edge:trial} by factorization. Repeated increments at the same height can be split or merged by the semigroup property of $T$.

Read the path in increasing order of ranks when sampling. Given $g$, at a step of height $a$ tilt the Gaussian increment by $\exp\{a(\Phi_{\rm next}-\Phi_{\rm current})\}$, where $\Phi$ denotes the value of the remaining recursion, evaluated at the field reached. Then sample a terminal spin vector $S$ from its Gibbs law. A node $i$ of positive mass corresponds to a rank interval $(a_i^-,a_i)$ of length $\pi_i$ on which $q=r_i$ is constant and the jump at $x$ is absent in the interior. We always split an interval at $x$ if necessary, so two adjacent nodes can have the same $r_i$. The total field variance already entered at the node is $c r_i+t e_x(u)$ for interior $u$ in the interval. Let $\mathcal F_i$ contain $g$ and all the increments entered there. Let
\[
 m_i=\E_i S,\quad C_i=\Cov_i S,\quad A_i=\nabla_h^2\Phi_i,\quad
 \Gamma_i=N^{-1}\E\|m_i\|^2 ,
\]
where $\E_i$ is conditional on $\mathcal F_i$ and the field derivative holds the incoming variables fixed. We may also insert intermediate nodes inside a Gaussian increment.

Differentiation of a step from $i$ to $j$ at height $a$ gives
\begin{equation}\label{edge:recur}
 m_i=\nabla_h\Phi_i=\E_i m_j,\quad
 A_i=\E_i A_j+a\Cov_i(m_j),\quad C_i=\E_i C_j+\Cov_i(m_j).
\end{equation}
The terminal Hessian is the terminal conditional covariance. Thus $a_i C_i\preceq A_i\preceq C_i\preceq N I$, and $\Gamma$ is nondecreasing along the path. Transitivity gives $\E m_{i,k}^2=\Gamma_i$ for every site $k$.

For independent continuations at node $i$ write $\tau_i$ for the vector of sitewise products of their spins. Gaussian differentiation gives
\begin{equation}\label{edge:derpath}
 \partial_s\mathcal I_s(q)=\frac{d^2}4
    \sum_i\pi_i\E\left[N^{-1}(\tau_i-r_i\one)^\top K(\tau_i-r_i\one)\right].
\end{equation}
Here $\one$ in a vector formula denotes the all-ones column. To verify this, the derivative in the common bond variance multiplier is
$(1-\sum_i\pi_i\E Q_K(\tau_i))/4$. Indeed apply the covariance recursion in \eqref{edge:recur} to the vector of bond features $\sqrt{K_{kl}/2}\,\sigma_k\sigma_l$ in place of the spins. Its squared norm is $N/2$. The averaged squared norm of its conditional mean at node $i$ is $N\E Q_K(\tau_i)/2$. Telescoping the expected Hessian trace and integrating the initial Gaussian by parts gives the asserted derivative.

For an incremental field variance at height $a$, differentiating its Gaussian kernel gives the derivative
$\E[\operatorname{tr}A_{\rm next}+a\|m_{\rm next}\|^2]/(2N)$ before the correction. By \eqref{edge:recur} this is $(1-\sum_{i:a_i^-\ge a}\pi_i\Gamma_i)/2$ when the step is between nodes, including the initial step at zero. Consequently a variation of the cumulative field variances $v_i$ at the nodes and final variance $v_{\rm end}$ gives $\frac12(\dot v_{\rm end}-\sum_i\pi_i\Gamma_i\dot v_i)$. The final term $\dot v_{\rm end}/2$ is removed in the definition of $\psi$. In particular $\psi$ is $1/2$-Lipschitz in $L^1$, by refining two step functions to common rank intervals and interpolating. Combining the field variation $\dot v_i=d^2r_i$, $\dot v_{\rm end}=d^2$, the bond derivative times $-d^2$, and the derivative of the correction proves \eqref{edge:derpath}. All these differentiations are finite dimensional. The terminal gradients in the field are bounded, Hessians have trace at most $N$, and for bounded parameter ranges the Gaussian weights grow at most exponentially in the sum of absolute coordinates. One-sided variance derivatives at zero follow by continuity.

\subsection{The two sides of a fixed jump}
At each $s>0$ choose a minimizing grid profile. The grid masses vary in a compact simplex and the objective is continuous, including at a crossing of the specified rank $x$. For a grid value $r$ with positive mass denote its first and last nodes by $i_-$ and $i_+$. They agree unless the fixed jump splits the mass. Write $\Gamma(v)$ for the mean squared conditional magnetization at cumulative field variance $v$, with the initial disorder always sampled. Write $v_-,v_+$ for the corresponding two node variances.

The grid optimality inequalities are
\begin{align}
 \frac1{c\Delta}\int_{v_+}^{v_++c\Delta}\Gamma(v)\,\dd v
     &\le r+\Delta/2\quad (r<1),\label{edge:right}\\
 \frac1{c\Delta}\int_{v_--c\Delta}^{v_-}\Gamma(v)\,\dd v
     &\ge r-\Delta/2\quad (r>0).\label{edge:left}
\end{align}
For the first, move the last $\eta$ units of mass at $r$ to $r+\Delta$. The first $c\Delta$ of the outgoing increment changes height from $a_{i_+}$ to $a_{i_+}-\eta$. If the outgoing height is $x$, merge the outgoing increments there first, taking the moved part before the prescribed increment. At height one the outgoing increment is available because we completed the path to total variance $c+t$.
For a segment of fixed variance length with endpoints $l,h$ and constant height $a$, the derivative with respect to that height in the recursion per spin equals $\frac12\int_l^h\Gamma(v)\,\dd v$. To see this, inside the segment the backward equation is
$\partial_v\Phi=-\tfrac12(\Delta_h\Phi+a|\nabla_h\Phi|^2)$, where the subscript on $\Delta_h$ denotes the field variables. Differentiate in $a$ with zero terminal derivative. The resulting linear equation has source $-|\nabla_h\Phi|^2/2$ and drift $a\nabla_h\Phi$. Its forward law is the tilted Gaussian transition, as follows by the heat kernel formula for $\exp(a\Phi)$. Averaging the source along this law and propagating through preceding steps gives the identity, including the one-sided derivatives at heights zero and one. The change of the explicit correction per unit mass moved is $c\Delta(r+\Delta/2)/2$. Nonnegativity of the directional derivative proves \eqref{edge:right}. Moving the first $\eta$ units of mass to the left changes the height on the last $c\Delta$ of the incoming increment upwards, including when the incoming height equals $x$. This gives \eqref{edge:left}. All these moves preserve the prescribed rank and variance of the private step. The common-height semigroup is essential at a coincidence of heights.

By monotonicity of $\Gamma$ and $0\le\Gamma\le1$,
\begin{equation}\label{edge:close}
 |\Gamma_i-r_i|\le\Delta/2
\end{equation}
at every occupied node, including both sides of a split. In addition, for each such node with $r_i<1$,
\[
 \frac1{c\Delta}\int_0^{c\Delta}
       (\Gamma(v_i+z)-\Gamma_i)\,\dd z\le\Delta.
\]
This follows by comparison with the last node at that same value $r_i$. If the fixed jump is shorter than $c\Delta$, the integral can cross a change of height. We next give a bound valid across such a change.

\begin{lem}\label{edge:trace}
If $cN\Delta\le1/2$, every occupied node satisfies
\begin{equation}\label{edge:tracebound}
 \E\operatorname{tr} A_i^2\le 3N/c,\quad
 \E\operatorname{tr} C_i^2\le 3N/(c a_i^2),\quad
 \E\operatorname{tr}(A_i C_i)\le 3N/(c a_i).
\end{equation}
\end{lem}
\begin{proof}
From an arbitrary starting node of variance $v_i$ follow the actual increments for time $z\le c\Delta$. The tilted field process on this interval has stochastic differential $\dd h_v=a(v)m_v\,\dd v+\dd W_v$, where $a(v)\in[0,1]$ is the step height. It\^o differentiation of the backward equation gives
\[
 \dd m_v=A_v\,\dd W_v,\qquad
 \dd A_v=(\nabla_h A_v)\,\dd W_v-a(v) A_v^2\,\dd v.
\]
The derivatives in the incoming field match across step boundaries. Bounded spins and the finite recursion justify these identities by integration separately on each step. Put $D(z)=\E\operatorname{tr}(A_{v_i+z}^2)$. The nonnegative quadratic variation term and $0\preceq A_v\preceq N I$ give $D'(z)\ge-2ND(z)$ off the boundaries. In particular
\[
 \Gamma(v_i+z)-\Gamma_i
    =N^{-1}\int_0^z D(u)\,\dd u
    \ge N^{-1}(z-Nz^2)D(0),
\]
using $e^{-2Nu}\ge1-2Nu$. Average over $0\le z\le c\Delta$ and use the preceding upper bound $\Delta$. The coefficient is at least $c\Delta/(3N)$. At $r_i=1$, $\E\operatorname{tr} A_i^2\le N^2(1-\Gamma_i)\le N^2\Delta/2$. This proves the first inequality. The other two follow by testing $A_i-a_i C_i\succeq0$ against $A_i$ and $C_i$.
\end{proof}

For use in \eqref{edge:boundq}, the trace recursion gives
\[
 N^{-1}\E\operatorname{tr}A_{\rm first}=1-\sum_i\pi_i\Gamma_i .
\]
The initial increment before the first occupied node, if present, has height zero. In the trace recursion it therefore contributes no multiple of a conditional covariance. Apply the first estimate in \eqref{edge:tracebound} at $s=1$ in the scalar problem ($N=1$) and use \eqref{edge:close}. By Cauchy--Schwarz this gives $1-\sum_i\pi_i\Gamma_i\le \sqrt3/d$ and thus $\int(1-q)\le\sqrt3/d+\Delta/2$. Compactness in $L^1$ of bounded monotone profiles and continuity of \eqref{edge:trial} give \eqref{edge:boundq} by taking fine grids.

\subsection{The fluctuation estimate in the matrix norm}
For $z\in\R^N$ use $\|z\|_K^2=z^\top Kz/N$, a squared seminorm dominated by $\|z\|^2/N$. With the same terminal spin at all nodes put
\[
 Y_{i,k}=S_k m_{i,k}-m_{i,k}^2/2,\qquad Z_i=Y_i-\E Y_i.
\]
For arbitrary real coefficients $l_i$ we claim
\begin{equation}\label{edge:score}
 \E\Big\|\sum_i\pi_i l_i Z_i\Big\|_K^2
   \le \frac1N\sum_i\pi_i l_i^2
          \sum_{k,j} K_{kj}\E[(A_i)_{kj}(C_i)_{kj}].
\end{equation}
To check it, first test a vector $w$ against $\sum_i\pi_i l_iY_i$. Let $\xi$ collect the common Gaussians and all the standardized field increments. Given $S=\sigma$, the tilted density relative to standard Gaussian is proportional to
$\exp\{\ell_\sigma-\sum_i\pi_i\Phi_i\}$ by telescoping, with $\ell_\sigma$ the affine terminal exponent. Hence the Hessian of the negative log density is $D=I+\sum_i\pi_i\nabla_\xi^2\Phi_i$. Each $\Phi_i$ is jointly convex in $\xi$ and an additional incoming field by log-sum-exp and H\"older. If $b$ is the gradient of the scalar test and $d_i=w\odot(\sigma-m_i)$, where $\odot$ denotes coordinatewise multiplication, these joint Hessians give
\[
 v^\top(D-I)v+2v^\top b+\sum_i\pi_i l_i^2d_i^\top A_i d_i\ge0
 \quad\text{for every }v.
\]
Choosing $v=-D^{-1}b$ bounds $b^\top D^{-1}b+\|D^{-1}b\|^2$ by the last sum. Apply Brascamp--Lieb \cite{BL} conditionally on $S$. The conditional mean of the scalar test is independent of $\sigma$ by simultaneous spin and Gaussian sign flips. On conditioning each term on $\mathcal F_i$, the upper bound for its variance becomes
$\sum_i\pi_i l_i^2\E\sum_{k,j}w_kw_j(A_i)_{kj}(C_i)_{kj}$. Decompose $K$ into a sum of outer products to obtain \eqref{edge:score}.

Using conditional independence of the two continuations, $\E Y_i=\Gamma_i\one/2$ and the row sums, expand
\begin{align}
 \E\|\tau_i-r_i\one\|_K^2
 &=N^{-1}\sum_{k,j}K_{kj}\E[(C_i)_{kj}^2]
   +2N^{-1}\E[m_i^\top(K\odot C_i)m_i]\notag\\
 &\hspace{8mm}+\E\|m_i^{\odot2}-\Gamma_i\one\|_K^2+(\Gamma_i-r_i)^2\notag\\
 &\le \frac{3\delt}{c a_i^2}+4\E\|Z_i\|_K^2+\Delta^2/4 .
 \label{edge:condvar}
\end{align}
Indeed $4\E\|Z_i\|_K^2$ contains the third term and twice the second, and $K\odot C_i$ is positive semidefinite.

Put $h=(\delt/c)^{1/3}$. If $h\ge1$ the path error is at most four. Otherwise the nodes with $a_i<h$ have total mass at most $h$. On the rest group nodes into at most $2/h$ bins by $r_i$, of width at most $h$. For a bin $I$ of mass $p>0$, \eqref{edge:score}, Cauchy--Schwarz and \eqref{edge:tracebound} give
\[
 \E\left\|p^{-1}\sum_{i\in I}\pi_i Z_i\right\|_K^2
 \le 3\delt/(chp).
\]
In detail, the sum over sites in \eqref{edge:score} is at most
$\delt(\E\operatorname{tr}A_i^2\,\E\operatorname{tr}C_i^2)^{1/2}\le3N\delt/(c a_i)$, which also allows negative individual products of entries. Use $l_i=\one_{\{i\in I\}}/p$ and $a_i\ge h$ on the bin.
For $i$ preceding $j$ in that bin, the martingale identity, the bound $|S_k-m_{i,k}|\le2$, and \eqref{edge:close} give
\[
 \E\|Z_i-Z_j\|_K^2\le4\E\|m_i-m_j\|^2/N
       =4(\Gamma_j-\Gamma_i)\le4(h+\Delta).
\]
The variance decomposition within each bin now bounds the contribution of the centered scores by $C(\delt/(ch^2)+h+\Delta)$. The first term of \eqref{edge:condvar} costs at most $3\delt/(ch^2)$ on the retained nodes. This proves a bound $C(\min(1,h)+\Delta)$ for the sum in \eqref{edge:derpath}.

Finally the minimum over grid masses is Lipschitz in $s$ since every path has derivative in $[0,d^2]$. At points of differentiability in the interior its derivative equals that of any minimizing path there, by touching from above. Take $\Delta\le1/(2d^2 N)$, integrate the last estimate in $s$, and send $\Delta$ to zero. Since $\int_0^1s^{-1/3}\dd s<\infty$, we obtain \eqref{edge:approx}. This completes the proof of Proposition~\ref{edge:matrixprop}.

\section{The scalar minimizers}\label{edge:secparisi}
For an increasing profile $q$ put $m_q(r)=|\{u\in(0,1):q(u)\le r\}|$, where the bars denote Lebesgue measure. Define
\[
 P_d(q)=\psi(d^2 q)+d^2/2-\frac{d^2}4\int_0^1(1-q^2),\qquad
 p(d)=\inf_q P_d(q).
\]
The final jump convention makes this the SK Parisi functional. In detail, in energy units,
\begin{equation}\label{edge:par}
 P_d(q)/d=U(0,0)-\tfrac12\int_0^1 r\gamma(r)\,\dd r,\qquad
 \gamma=d\,m_q,
\end{equation}
where $U_r=-(U_{zz}+\gamma U_z^2)/2$ and $U(1,z)=d^{-1}\log(2\cosh(dz))$. To see this for step profiles use the Gaussian recursion on each interval of constant $\gamma$, including the last interval with $\gamma=d$, and $\int 2r m_q(r)\dd r=\int(1-q^2)$. Approximation gives the general case. Let $q_d$ be the unique minimizing quantile \cite{AC}. At zero temperature replace the terminal value by $|z|$ and minimize over nonnegative nondecreasing right-continuous integrable $\gamma$ on $[0,1)$. Denote the minimum by $e_0$. We use the existence and uniqueness results in \cite{ACground,CHL}, recorded with the present normalization in \cite[Section 1]{HBC}.

We give the compactness details needed when the normalized temperature goes to zero. The scalar recursion on any interval $[l,r]$ with terminal function $f$ of Lipschitz constant one has the stochastic control representation
\[
 \sup_{\alpha}\E\left[
 f\left(z+W_r-W_l+\int_l^r\gamma(v)\alpha_v\,\dd v\right)
 -\frac12\int_l^r\gamma(v)\alpha_v^2\,\dd v\right],
\]
where the supremum is over adapted controls of absolute value at most one. For step functions this follows by It\^o's formula and completion of a square, with optimizer $U_z$. The bound $|U_z|\le1$ follows from the translation Lipschitz property of the recursion. Smooth terminal approximations and the $3/2$-Lipschitz bound of the display in $\|\gamma\|_1$ give the extension. In particular the operators are contractions for uniform differences of terminal values and commute with adding constants.

On $[r,1]$ the terminal value $|z|$ thus gives an incoming function between
\[
 |z|+\tfrac12\int_r^1\gamma
 \quad\text{and}\quad
 |z|+\tfrac12\int_r^1\gamma+\sqrt{1-r}.
\]
For the lower bound take the constant control with the sign of $z$, and for the upper bound use $|a|-a^2/2\le1/2$. Truncating $\gamma$ to zero on $[r,1]$ therefore changes the full zero-temperature functional by at most
$2\sqrt{1-r}+\frac12(1-r)\|\gamma\|_1$. At positive temperature replacing the terminal value by $|z|$ costs at most $(\log2)/d$.

\begin{lem}\label{edge:scalar}
One has $p(d)/d\to e_0$ as $d\to\infty$. Suppose $d_n\to\infty$ and profiles $w_n$ satisfy
\[
 P_{d_n}(w_n)/d_n\to e_0,\qquad
 \sup_n d_n\int_0^1(1-w_n)<\infty .
\]
Then $d_n m_{w_n}(r)\to\gamma_*(r)$ at continuity points in $(0,1)$ and $w_n(y/d_n)\to q_*(y)$ for almost every $y>0$.
\end{lem}
\begin{proof}
The lower bound for the minimum follows by the terminal comparison. For the upper bound use $\min(\gamma_*,d)$, completed by the remaining mass at one, and $L^1$ convergence. Under the displayed hypotheses $\gamma_n=d_n m_{w_n}$ have bounded integrals and are uniformly bounded on compact subsets of $[0,1)$. Every subsequence has a further subsequence converging locally in $L^1$ to an admissible coefficient by monotonicity and Fatou's lemma. Truncate at $r<1$, use the control bound on the initial interval, and then take $r\uparrow1$ using the tail estimate. The limit attains $e_0$, so equals $\gamma_*$. Inversion at continuity points of the generalized inverse follows by bracketing with levels $r$ of cumulative mass strictly on either side of $y$, using the endpoint one if the set in \eqref{edge:profile} is empty. Equivalently the assertion holds off the countably many plateau levels of the cumulative mass, including a possible limiting finite total mass.
\end{proof}

For the finite-$d$ argument we use
\begin{equation}\label{edge:pprime}
 p'(d)=\frac d2\left(1-\int_0^1 q_d^2\right),\qquad d>0.
\end{equation}
Here is a proof using the preceding grids. In the scalar grid minimum defining $p(d)$, the derivative of a fixed profile in $d$ is
$d(1-\sum\pi_i r_i\Gamma_i)-(d/2)(1-\sum\pi_i r_i^2)$ by the field derivative formula. Equation \eqref{edge:close} holds for every minimizing profile with $c=d^2$, $t=0$. The minima on grids of mesh $1/J$ are locally uniformly Lipschitz in $d$. At their common points of differentiability each derivative is within $d/J$ of $(d/2)(1-\sum\pi_i r_i^2)$ for a minimizing profile. By compactness and uniqueness, these profiles converge in $L^1$ to $q_d$, which also varies continuously in $d$ by the same argument. Integrate on compact intervals and pass to the limit by dominated convergence. This proves \eqref{edge:pprime}.

\paragraph{An exact change of profile.}
Let $a>0$, $D=d\sqrt{1+a}$ and
\[
 w=\frac{q+a e_x}{1+a}.
\]
The monotonicity and bounds on $q$ ensure that $w$ is admissible. The value of the objective in \eqref{edge:trial} at $q$, with $t=d^2a$, is exactly
\begin{equation}\label{edge:complete}
 \boxed{\displaystyle
 P_D(w)+\frac{d^2a}{4(1+a)}
 \left\{\int_0^1(1-q)^2+2\int_0^x q+a x\right\}.}
\end{equation}
Indeed the two recursions have identical field variances including their final completions. Subtract their corrections and expand the two squares. In particular the term in braces is nonnegative. If $x=y/d$ and $q$ satisfies \eqref{edge:boundq}, then
\begin{equation}\label{edge:wbound}
 D\int_0^1(1-w)\le(\sqrt3+a y)/\sqrt{1+a}.
\end{equation}

\section{From the spatial interaction to the scalar problem}\label{edge:spatial}
Complete the physical variance matrix on the diagonal by $v_{ii}=2$. Write $V_N=(v_{ij})$, $D_N^{\rm row}=\sum_j v_{ij}$ and $K=V_N/D_N^{\rm row}$. Thus $D_N^{\rm row}\to S_\rho+2$ and $\delt_N=2/D_N^{\rm row}$. We will use $\delt=2/(S_\rho+2)$ for its limit. These matrices are transitive. They also admit positive decompositions giving a useful comparison between bond and site overlaps.

For a length $m$ let $K_m=(N/m^2)\E_B\one_B\one_B^\top$ where $B$ ranges uniformly over translates of an admissible window. Thus $Q_{K_m}=\E_B q_{12,B}^2$. In the hierarchy, for each dyadic $2\le m\le N$ use coefficient $(1-2^{-\rho})m^{1-\rho}$ at $K_m$ and complete the diagonal with a nonnegative coefficient at $K_1$. Summing the common levels gives $V_N$ exactly. In the ring put $M=\lfloor N/2\rfloor$, $f_0=2$, $f_j=j^{-\rho}$ for $1\le j\le M$, $f_{M+1}=f_M$. Then
\begin{equation}\label{edge:tent}
 V_N=N f_M K_N+\sum_{m=1}^M m^2(f_{m-1}-2f_m+f_{m+1})K_m .
\end{equation}
Indeed for $m\le M$ the entries are $(m-r)_+/m^2$ at distance $r$. Two finite summations give the formula. All coefficients are nonnegative by convexity, including the two ends. Both decompositions show $K\succeq0$.

Write $\E_\base$ for physical averaging as before. Under \cite[Lemma 1.3]{FPRT}, for $1<\rho\le3/2$ the estimate
\[
 0\le\E_\base(Q_{K_m}-q_{12}^2)\le C T m^{-(1-\rho/2)}
\]
holds with a common $C$, by translation averaging. Indeed the constant displayed in \eqref{eq:window} is bounded on this range. The weighted sum of $m^{-(1-\rho/2)}$ against the coefficients of $V_N$ is bounded independently of $N,\rho$. In the hierarchy this follows by summing dyadic powers $m^{-\rho/2}$. In the ring the interior coefficients are $O(m^{-\rho})$, the last is $O(M^{1-\rho})$, and $Nf_M$ is bounded. Consequently
\begin{equation}\label{edge:bondsite}
 0\le\limsup_N b\,\E_\base(Q_K-q_{12}^2)
 \le C/\sqrt{S_\rho+2}.
\end{equation}

Let $h=H/T$. In the limit $N\to\infty$, the physical common Hamiltonian can be written in exponent units as $b X_K+h\,g'\cdot\sigma$, with independent standard Gaussian $g'$. The exact coefficient in finite volume is $\sqrt{D_N^{\rm row}}/T$. Replacing it by $b$ changes the expected pressure per spin by $o_N(1)$ at fixed parameters, even with a private field, by the Gaussian maximum bound $\E\max_\sigma|X_K(\sigma)|\le C N$. Equivalently one may always take the finite-volume coefficient and pass to its limit. The diagonal constant does not change expected log pressures.

Denote the physical pressure per spin by $p_\rho(b,h)$, with the field in exponent units held fixed, and its analogue with the private field by $F_\rho(b,h;x,t)$. Existence follows from the block comparison in Section~\ref{sec:thermo}. Let $M_2=\int r^2\,\dd\mu$. We claim
\begin{align}
 b(1-M_2)&\longrightarrow 2e_0 &&\text{under Theorem~\ref{edge:main}},\label{edge:energy0}\\
 M_2&\longrightarrow\int_0^1 q_{b_0}^2 &&\text{under Theorem~\ref{edge:positive}}.\label{edge:energypos}
\end{align}
In finite volume the derivative of the ordinary pressure in the normalized bond amplitude $b_N$ is $b_N(1-\E_\base Q_K)/2$ by Gaussian integration by parts, keeping $h$ fixed. The pressure is convex in that amplitude. In the finite-$b$ regime \eqref{edge:approx} at $t=0$ and the field cost $|h|\E|Z|$ imply convergence of the pressure to $p(d)$ at each fixed amplitude $d$. Apply the convex secant bounds at $b_N$ with two surrounding amplitudes, first taking the thermodynamic limits and then $\rho\downarrow1$. Shrinking the bracket and using \eqref{edge:pprime} and \eqref{edge:bondsite} proves \eqref{edge:energypos}.

For the other regime set
\[
 d=\min\{b,\delt^{-1/2}\},\qquad
 \eta=d^{-1}+(\delt d)^{1/3}+|h|/b .
\]
Then $d\to\infty$, $\eta\to0$. A normalized ordinary log partition function at inverse temperatures $b$ and $d$, with the same energy, differs per spin in energy units by at most $(\log2)/d$. This follows by comparison with the maximum. Removing the physical field costs at most $(|h|/b)\E|Z|$ in those units. Proposition~\ref{edge:matrixprop} yields
\begin{equation}\label{edge:ordinary}
 p_\rho(b,h)/b=p(d)/d+O(\eta)\longrightarrow e_0.
\end{equation}
The same limit holds with any fixed positive multiple of $b$ in place of $b$ while keeping $h$ fixed. Use the secants from $b/2$ and $2b$ to the finite-volume amplitude and pass to the limits as before. Both secants tend to $e_0$. This proves \eqref{edge:energy0} without interchanging a derivative and a thermodynamic limit.

\section{Identifying the two limiting Parisi measures}\label{edge:ident}
For each fixed $\rho,T,H$, $0<x<1$ and $t>0$ we have
\begin{equation}\label{edge:tail}
 1-\int_x^1 Q(u)\,\dd u\ \ge\
 \frac{2}{t}\left[F_\rho(b,h;x,t)-p_\rho(b,h)\right].
\end{equation}
It follows from \eqref{eq:tail} and monotonicity in Lemma~\ref{lem:derivative}. We need the inequality at a nonzero probe variance. Equality is required only in the limit of vanishing probe at fixed model parameters.

\subsection{Diverging normalized inverse temperature}\label{sec:diverging}
Assume the hypotheses of Theorem~\ref{edge:main}. Fix $y>0$ and take $x=y/b$ for $b>y$. For $a>0$, the quantity $F_\rho(b,h;y/b,b^2a)/b$ is the thermodynamic limit of
\[
 \frac1{Ny}\E_g\log\E_z
 \exp\left\{y\,b^{-1}\log
 \sum_\sigma \exp\big[b\{X_K(\sigma)+(h/b)g'\cdot\sigma+\sqrt a z\cdot\sigma\}\big]\right\},
\]
where $\E_g$ also includes $g'$. Removing $g'$ and replacing the inner inverse temperature $b$ by $d$ costs $O(|h|/b+1/d)$. Indeed the pointwise bounds on the inner log sum in energy units are independent of $z$, so they pass through the outer logarithmic average. By \eqref{edge:approx}, uniformly in $a$,
\begin{equation}\label{edge:enriched}
 \frac{F_\rho(b,h;y/b,b^2a)}b
  =\frac{\mathcal V_d(y/d,d^2a)}d+O(\eta)
\end{equation}
once $d>y$. Keeping $y$ fixed in this comparison changes the fractional order from $y/b$ to $y/d$.

Take $a=\sqrt\eta$ so that $\eta/a\to0$. For each $\rho$ choose a minimizing $q$ as in \eqref{edge:boundq} with $x'=y/d$, $t'=d^2a$. Use $D,w$ from \eqref{edge:complete}, with $x'$ in place of $x$. We claim
\[
 P_D(w)/D\longrightarrow e_0,\qquad
 q(v/d)\longrightarrow q_*(v)\quad\text{for almost every }v>0 .
\]
For the first assertion, the lower bound is $p(D)/D$. For the upper bound \eqref{edge:complete} gives $P_D(w)\le\mathcal V_d(x',d^2a)$. At the matrix level the private increment costs at most $C\sqrt a+ya/2$ in energy units, since the change of the inner log sum is at most $\sqrt a\sum_i|z_i|$ and
$\log\E e^{u|Z|}\le u\E|Z|+u^2/2$ for $u\ge0$. Apply \eqref{edge:ordinary} and \eqref{edge:enriched}. This proves the first assertion. The bound \eqref{edge:wbound} gives the compactness needed in Lemma~\ref{edge:scalar}. Since $D/d\to1$ and $\|q-w\|_\infty\le a$, monotone bracketing at continuity points proves the second assertion.

Let
\[
 f_\rho(v)=1-Q(v/b),\qquad f_*(v)=1-q_*(v),\qquad v>0.
\]
They are nonnegative and nonincreasing. By \eqref{edge:energy0}, $\int f_\rho$ is uniformly bounded near the limit, since $1-r\le1-r^2$. Also $\int f_*=\int_0^1\gamma_*(r)\dd r<\infty$ by Tonelli. Inequality \eqref{edge:tail} gives
\begin{align}
 y+\int_y^\infty f_\rho
 &\ge\frac{2}{da}\big[\mathcal V_d(y/d,d^2a)-p(d)\big]-O(\eta/a)\notag\\
 &\ge\frac{2[p(D)-p(d)]}{da}
 +\frac{d}{2(1+a)}
  \left\{\int_0^1(1-q)^2+2\int_0^{y/d}q + a y/d\right\}-O(\eta/a).
 \label{edge:boundlim}
\end{align}
We have $0\le p(d)-de_0\le\log2$. Indeed apply Proposition~\ref{edge:matrixprop} with every matrix entry equal to $1/N$ and $t=0$. At any fixed $D>d$ the finite log partition functions per spin divided by $d$ and $D$ differ by a number in $[0,(\log2)/d]$, by the inequalities for power sums. First take $N\to\infty$ and then $D\to\infty$, invoking Lemma~\ref{edge:scalar}. Thus the first term on the last line tends to $e_0$ since $da\to\infty$. For the square term change variables to $v=du$ and apply Fatou's lemma. On the bounded interval $[0,y]$ use bounded convergence. We obtain
\begin{equation}\label{edge:limtail}
 \liminf_{\rho\downarrow1}\int_y^\infty f_\rho
    \ \ge\ e_0+\tfrac12\int_0^\infty f_*^2-\int_0^y f_* .
\end{equation}

\paragraph{Why a one-sided comparison suffices.}
Take any sequence of exponents approaching one. By monotonicity and the uniform integral bound, pass to a subsequence along which $f_\rho$ converges almost everywhere to $f$. This is also strong convergence in $L^2(0,\infty)$, since $f_\rho(v)\le\min(1,C/v)$. No uniform integrability in $L^1$ at infinity is needed. We have the exact identity
\[
 2\int_0^\infty f_\rho-\int_0^\infty f_\rho^2=b(1-M_2).
\]
Use \eqref{edge:energy0} and subtract the bound in \eqref{edge:limtail} to get, for every $y>0$,
\begin{equation}\label{edge:prefix}
 \int_0^y(f-f_*)\le\frac12\int_0^\infty(f^2-f_*^2)=:B.
\end{equation}
Taking $y\downarrow0$ gives $B\ge0$. Each set $\{v:f(v)>r\}$ for $0<r<1$ is an initial interval, possibly empty. Integrate \eqref{edge:prefix} over these intervals by the layer-cake identity. This yields
\[
 \int f(f-f_*)\le B,\qquad
 \int(f-f_*)^2=2\int f(f-f_*)-2B\le0.
\]
Hence $f=f_*$ almost everywhere along every convergent subsequence. This proves \eqref{edge:L2}.

For $0<r<1$ the scaled mass $b\mu([0,r])$ is the length of the set $\{v>0:Q(v/b)\le r\}$. The analogous length for $q_*$ is $\gamma_*(r)$. The sets lie in a fixed bounded interval for each $r<1$ by the integral bound. Since $\nu_*$ has no atoms by \cite[Theorem 1.3]{HBC}, convergence in measure on that interval yields convergence of these lengths. At $r=0$ use the same argument or take $r\downarrow0$ in the upper bound. Monotonicity gives uniform convergence on each compact interval by partitioning the range of the continuous limit. Since $\sqrt{S_\rho}/(Tb)\to1$, this proves \eqref{edge:vague} and \eqref{edge:cdf}, completing Theorem~\ref{edge:main}.

\subsection{A weighted limit including the endpoint}\label{edge:fullmass}
We strengthen \eqref{edge:vague} by recording a normalization of the SK measure which rules out extra weighted mass at one. The following argument uses the positive-temperature SK structure theorem of Lopatto \cite[Theorem 1.1]{LopattoZero} and the endpoint estimates of Hong-Bin Chen \cite[Theorem 1.2 and Section 2]{HBC}.

\begin{lem}\label{edge:skmass}
In the present normalization,
\[
 \int_{[0,1)}(1-r^2)\,\dd\nu_*(r)=2e_0 .
\]
\end{lem}
\begin{proof}
Let $\gamma_d=d\,m_{q_d}$ at finite inverse temperature $d>1$, with upper support point $r_d$. We have $r_d\to1$. In the energy variables of \eqref{edge:par}, write $m=U_z$ and $C=U_{zz}$. Use $X_0=0$ and $\dd X_r=\gamma_d(r)m(r,X_r)\,\dd r+\dd W_r$. Throughout the support interval $[0,r_d]$ the self-consistency identity is $\E m(r,X_r)^2=r$. Its derivative in the interior gives $\E C(r,X_r)^2=1$. These are \cite[Eqs.~(2.1), (2.5)]{HBC} with the field divided by $d$. The differentiated backward equation gives
\[
 \frac{\dd}{\dd r}\E C(r,X_r)=-\gamma_d(r)\E C(r,X_r)^2 .
\]
At $r_d$ the remaining coefficient equals $d$, so $m(r_d,z)=\tanh(dz)$ and $\E C(r_d,X_{r_d})=d(1-r_d)$. It follows that
\[
 \int_r^1\gamma_d(s)\,\dd s=\E C(r,X_r),\qquad 0<r<r_d .
\]

The density of $X_r$ is bounded by $(2\pi r)^{-1/2}$. Indeed condition on the Brownian bridge on $[0,r]$ and vary its independent endpoint $W_r$. The drift is nondecreasing in the spatial argument by convexity of $U$. For two endpoint values differing by $h>0$ the two solutions differ by at least $hv/r$ at time $v$, by comparison in the integral equation. The endpoint map therefore expands distances by at least one. Taking inverse images of intervals and averaging the conditional Gaussian bound proves the assertion.

For $0<\lambda<1$ the event $|m(r,X_r)|\le1-\lambda$ has probability at most $(1-r)/\lambda$. By Cauchy--Schwarz its contribution to $\E C$ is at most $\sqrt{(1-r)/\lambda}$. On the complement integrate $C=\partial_z m$ using monotonicity and $|m|\le1$. The density bound makes this contribution at most $2\lambda/\sqrt{2\pi r}$. With $\lambda=(1-r)^{1/3}$ we obtain
\[
 \limsup_{d\to\infty}\int_r^1\gamma_d(s)\,\dd s\le C'(1-r)^{1/3},\qquad 1/2<r<1 .
\]
By \eqref{edge:boundq} at $t=0$, uniqueness, and Lemma~\ref{edge:scalar}, the coefficients converge locally in $L^1$ to $\gamma_*$. The last inequality allows passage to the limit in $\int_0^1 s\gamma_d(s)\,\dd s$. This integral equals $p'(d)$ by \eqref{edge:pprime} and Tonelli. Since $p$ is the limit of convex SK pressures and $p(d)/d\to e_0$, the derivative tends to $e_0$. Tonelli for $\gamma_*$ proves the result.
\end{proof}

\begin{cor}\label{edge:corweight}
In Theorem~\ref{edge:main}, one also has
\begin{align}
 b(1-r^2)\mu(\dd r)&\ \Longrightarrow\ (1-r^2)\nu_*(\dd r)
        &&\text{on }[0,1],\label{edge:weak}\\
 \int_0^\infty|Q(y/b)-q_*(y)|\,\dd y&\longrightarrow0.\label{edge:L1}
\end{align}
The measure on the right of \eqref{edge:weak} assigns zero mass to one. For any continuous $f$ with finite left derivative at one,
\begin{equation}\label{edge:expand}
 \int f\,\dd\mu=f(1)+\frac{T}{\sqrt{S_\rho}}
      \int_{[0,1)}(f(r)-f(1))\,\dd\nu_*(r)+o(T/\sqrt{S_\rho}).
\end{equation}
\end{cor}
\begin{proof}
By \eqref{edge:energy0} the masses converge to $2e_0$. Any weak limit on the compact interval must agree with $(1-r^2)\nu_*$ on $[0,1)$ by \eqref{edge:vague}. Lemma~\ref{edge:skmass} accounts for the entire mass. For \eqref{edge:expand} test \eqref{edge:weak} with $(f(r)-f(1))/(1-r^2)$, extended by $-f'(1-)/2$ at one. Taking $f(r)=r$ gives convergence of $\int f_\rho$ to $\int f_*$ in the notation of Section~\ref{sec:diverging}. Combine local $L^1$ convergence from \eqref{edge:L2} with nonnegativity and convergence of these integrals to prove \eqref{edge:L1}.
\end{proof}

\subsection{Bounded normalized inverse temperature}
Assume now $b\to b_0>0$ as in Theorem~\ref{edge:positive}. Put $d=b$, $\eta=(\delt b)^{1/3}+|h|/b$ and $a=\sqrt\eta$. For fixed $x\in(0,1)$ apply \eqref{edge:tail} at $t=b^2a$. By \eqref{edge:approx} and the field comparison,
\[
 1-\int_x^1 Q
 \ \ge\ \frac{2[p(D)-p(b)]}{b^2a}
 +\frac1{2(1+a)}
  \left\{\int_0^1(1-q)^2+2\int_0^x q + a x\right\}-o(1),
\]
where $q$ minimizes \eqref{edge:trial} and $D=b\sqrt{1+a}$. Continuity in $L^1$ and compactness imply $q\to q_{b_0}$ in $L^1$, by uniqueness at $a=0$. The first term tends to $p'(b_0)/b_0$. Substituting \eqref{edge:pprime} and expanding the square gives
\[
 \limsup_{\rho\downarrow1}\int_x^1 Q\le\int_x^1 q_{b_0}.
\]
Every subsequential $L^2$ limit $\widetilde Q$ of the monotone bounded quantiles therefore satisfies $\int\widetilde Q(q_{b_0}-\widetilde Q)\ge0$ by layer cake on upper intervals. But their second moments agree by \eqref{edge:energypos}. Expanding the squared distance proves $\widetilde Q=q_{b_0}$. Compactness and the quantile coupling prove Theorem~\ref{edge:positive}.

\paragraph{The issue at fixed parameters.}

For example, rounding a continuous increasing quantile down to multiples of $1/n$ gives purely atomic distributions whose quantiles converge uniformly. This remains an obstruction for the rescaled conclusion \eqref{edge:L2}. To approximate $q_*$ there, round on $[0,M]$ and set the approximant equal to one thereafter. Its squared error is at most $M/n^2+\int_M^\infty(1-q_*)^2$. This tends to zero with $M=n\to\infty$, although every approximant has finite range.

\clearpage
\appendix
\section{What converges for a single disorder sample}\label{sec:size}
Let $\mathcal K=[-1,1]^{\{(i,j):1\le i<j\}}$ and let $\Xi_N\in\mathcal P(\mathcal K)$ be the conditional law of the whole overlap array given the disorder. Write $\mathcal M$ for the limiting law of $\Xi_N$. It exists by Theorem~\ref{thm:main}. Indeed products of integrals against continuous cylinder functions are obtained by sampling disjoint blocks of replicas. Their expectations therefore converge. They determine a law on the compact space $\mathcal P(\mathcal K)$ by Stone--Weierstrass. The distinction between a distributional limit and convergence at fixed disorder is important in view of the metastate analysis of Newman and Stein \cite{NS}.

For this section, realize all volumes by restricting one infinite family of independent standard normals $g_{ij},g_i$ to the labels in $V_N$ and applying the amplitudes in \eqref{eq:model} at size $N$. This specifies the coupling across volumes, including the bonds that wrap around a ring. Let $\mathcal N$ be the set of admissible sizes. Put $w_N=1/N$ on the ring and $w_N=1$ on the hierarchy.

\begin{cor}\label{cor:sizes}
At fixed parameters, for almost every common disorder sample,
\begin{equation}\label{eq:empirical}
 \frac{\sum_{N\in\mathcal N,\,N\le M}w_N\delta_{\Xi_N}}
      {\sum_{N\in\mathcal N,\,N\le M}w_N}
 \ \Longrightarrow\ \mathcal M\qquad(M\to\infty).
\end{equation}
If $\Var(U_{12}^2)>0$, the conditional law of $|q_{12}|$ has no subsequence converging in probability along deterministic sizes. This holds in particular at sufficiently low temperature for any fixed $H$.
\end{cor}
\begin{proof}
For $m\le N$, the disorder on $V_m$ has $\lfloor N/m\rfloor$ independent copies on disjoint translates inside $V_N$, using ordinary intervals or aligned blocks. In each copy compute the size-$m$ observable with its own size-$m$ amplitudes. For a continuous real function $\Phi$ on $\mathcal P(\mathcal K)$, set $X_N=\Phi(\Xi_N)$. By translation invariance of $X_N$ and of the disorder law, its covariance with each copy of $X_m$ is the same. Averaging the copies gives
\begin{equation}\label{eq:covsize}
 |\Cov(X_m,X_N)|\le \frac{\|\Phi\|_\infty^2}{\sqrt{\lfloor N/m\rfloor}}
 \le \sqrt{2m/N}\,\|\Phi\|_\infty^2 .
\end{equation}
In both geometries $\sum_{m\in\mathcal N,\,m\le N}w_m\sqrt{m/N}$ is bounded. Hence the variance of the weighted average of $X_N$ through $M$ is $O_\Phi(1/W_M)$ for $W_M=\sum_{N\in\mathcal N,\,N\le M} w_N$. Its mean tends to $\mathcal M(\Phi)$. Apply Chebyshev and Borel--Cantelli at the first sizes for which $W_M\ge j^2$, $j=1,2,\ldots$. The gaps in total weight are $O(j)$, so boundedness fills the gaps. A countable dense family of tests proves \eqref{eq:empirical}.

Take $\Phi(\Xi)=\int r_{12}^2\,\dd\Xi(r)$. Its limiting variance is positive by \eqref{eq:third}. Along any unbounded subsequence one can find arbitrarily late pairs with $m/N\to0$, and hence vanishing covariance by \eqref{eq:covsize}. The bounded variables cannot be Cauchy in probability, since that would make them Cauchy in $L^2$.
\end{proof}

\paragraph{Notation for the remaining appendices.}
We write $s$ for a spin configuration, $z_i$ for the site Gaussians $g_i$ in \eqref{eq:model}, and $v_{ij}^{(N)}=v_{ij}$ to indicate dependence on the volume. Temperature and the exponent are fixed throughout. We continue to denote the joint expectation of the physical law by $\E_\base$.

\section{The scale of a vanishing Gaussian field}\label{sec:field}
We now take $H_N\to0$ and set $c_N=\beta H_N\sqrt N$. Write $R^0$ for the limiting signed zero-field array and $U^0=|R^0|$. The prediction that a field of order $N^{-1/2}$ reweights a zero-field tree appears in \cite{AJ}. We give an array formulation for the two long-range models. It uses only finite Gaussian vectors and applies also to atomic overlap laws.

Given $R^0$, draw $(Y_1,\ldots,Y_k)$ centered Gaussian with covariance $(R^0_{ij})_{i,j\le k}$, including the diagonal one. For $c\ge0$ define $p_i=e^{cY_i}/\sum_{j=1}^k e^{cY_j}$. Conditional on these data, draw $J_1,\ldots,J_n$ independently with probabilities $(p_i)_{i\le k}$. For a continuous test $f$ set
\begin{equation}\label{eq:tilt}
 \mathcal T_c(f)=\lim_{k\to\infty}
 \E f\big((R^0_{J_aJ_b})_{1\le a<b\le n}\big).
\end{equation}

\begin{thm}\label{thm:field}
For every sequence $H_N\to0$, the absolute array converges to $U^0$. The signed array has the following limits.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em,itemsep=3pt]
\item If $c_N\to c<\infty$, the limits \eqref{eq:tilt} exist and specify the limiting array law. At $c=0$ this is the law of $R^0$.
\item If $c_N\to\infty$, the limiting array has the law of $U^0$.
\end{enumerate}
Let $a=\E U^0_{12}$. If $a>0$, the mean signed overlap $m(c)$ under \eqref{eq:tilt} satisfies $0<m(c)<a$ for $0<c<\infty$. It is nondecreasing and tends to $a$ as $c\to\infty$.
\end{thm}

\begin{proof}
Lemma~\ref{edge:GG} and the reconstruction of $U$ in Section~\ref{sec:signs} give the absolute limit along every such sequence. Lemma~\ref{lem:positive} proves (ii).

\emph{A finite scaled field.}
Let $\nu$ be the original size-$N$ Gibbs law at zero field, and independently draw the Gaussian field $z$. Write
\[
 Y(s)=N^{-1/2}\sum_i z_i s_i,\qquad w(s)=e^{c_NY(s)},\qquad D=\nu(w).
\]
At field $H_N$ the Gibbs law is $w\,\nu/D$. Spin-flip symmetry gives $D\ge1$. For $k$ independent samples from $\nu$, let $\nu_k$ be their empirical measure and $D_k=\nu_k(w)$. Put
\[
 B=\nu^{\otimes n}\Big(f(q^{[n]})\prod_{a=1}^n w(s^a)\Big),
 \qquad B_k=\nu_k^{\otimes n}\Big(f(q^{[n]})\prod_{a=1}^n w(s^a)\Big).
\]
For bounded $c_N$, uniformly in the volume,
\begin{equation}\label{eq:emp}
 \E|B_k-B|+\E|D_k^n-D^n|\le C_{n,f,\sup c_N}k^{-1/2},
\end{equation}
where the expectation includes the empirical samples. To see this, write $B_k-B$ as an average over ordered $n$-tuples of indices with $B$ subtracted from each term. In the second moment, a pair of tuples with all $2n$ indices distinct gives zero conditional on the disorder and $z$. The other pairs have proportion $O_n(k^{-1})$. Their expected products are bounded by Cauchy--Schwarz and the Gaussian bound
$\E_z\prod_{a\le 2n}w(s^a)\le\exp(2n^2\sup_N c_N^2)$ for any fixed spins. The same argument with $f=1$ proves the other estimate. Since $|B_k|\le\|f\|_\infty D_k^n$ and $D\ge1$,
\[
 \left|\frac{B_k}{D_k^n}-\frac{B}{D^n}\right|
 \le |B_k-B|+\|f\|_\infty|D_k^n-D^n|.
\]
For fixed $k$ the conditional covariance of the $k$ field evaluations is precisely the zero-field overlap matrix. The average of the normalized empirical expression over these Gaussian evaluations is a bounded continuous function of the matrix and $c_N$, by continuity of the positive semidefinite square root. Theorem~\ref{thm:main} therefore gives the finite-$k$ expression in \eqref{eq:tilt} as $N\to\infty$. By \eqref{eq:emp} this expression is Cauchy as $k\to\infty$ and its limit equals the desired Gibbs expectation in the limit. At $c=0$ the chance of an index collision goes to zero.

\emph{The endpoints and the strict inequalities.}
Write $M_N(x)$ for the mean overlap with field coefficient $\beta H=\sqrt{x/N}$. The derivative of the expected log partition function in $x$ is $(1-M_N(x))/2$ by Gaussian integration by parts. Concavity in the interaction variances \cite[Lemma 1.1]{FPRT} therefore makes $M_N$ nondecreasing. Uniformly in $N$,
\begin{equation}\label{eq:weakfield}
 M_N(x)=x\,\E\langle q_{12}^2\rangle_{H=0}+O(x^2),\qquad 0\le x\le1 .
\end{equation}
Indeed, for deterministic field coordinates $y_i$ in the exponent, Gaussian differentiation applies the operator $(2N)^{-1}\sum_i\partial_{y_i}^2$. At zero field spin-flip symmetry gives
$\partial_{y_i}^2\langle q_{12}\rangle=2\langle q_{12}s_i^1s_i^2\rangle$.
All fourth partial derivatives are uniformly bounded, since each differentiation adds a bounded spin sum over at most one extra replica. This proves \eqref{eq:weakfield} with its uniform remainder. As $\E (U^0_{12})^2>0$ when $a>0$, the limiting mean $m(c)=\lim_N M_N(c^2)$ is positive for small positive $c$ and hence for all $c>0$.

Apply the Jensen bound \eqref{eq:deletion} with $V=cY$, $a=0$ and $k=2$ to $(-q_{12})_+$. The zero-field expectation of this test is half the mean absolute overlap. Since the limiting absolute law is unchanged, this gives $a-m(c)\ge e^{-c^2}a$. Finally for any $c_j\to\infty$ choose increasing admissible $N_j$ such that $c_j/\sqrt{N_j}\to0$ and $|M_{N_j}(c_j^2)-m(c_j)|\to0$. Part (ii) then gives $m(c_j)\to a$.
\end{proof}

\section{A range of deterministic uniform fields}\label{sec:uniform}
Replace $\beta H\sum_i z_i s_i$ in \eqref{eq:model} by $h\sum_i s_i$, with $h=h_N=\beta H_N\ge0$. A gauge change by independent fair signs $\eta_i$ turns this field into $h\sum_i\eta_i s_i$ and preserves the overlap array. The transformed bonds are still independent Gaussians independent of the signs. Subscripts $\pm$ and $\mathrm G$ indicate joint laws with sign and Gaussian fields of the same amplitude $h$.

\begin{thm}\label{thm:uniform}
If $N^{\rho-1}h_N^4\to0$, the absolute and signed arrays in the deterministic uniform field have the limits of Theorem~\ref{thm:field}. In particular if $h_N\sqrt N\to\infty$ and $h_N N^{(\rho-1)/4}\to0$, the signed array converges to $U^0$.
\end{thm}

A direct replacement in a bounded observable costs $O(Nh^4)$. We obtain the larger range by comparing the two pressures and their directional derivatives.

\subsection{Transferring the window estimate}
For a window of length $L$, average over its translates under the group in Section~\ref{sec:local}, counting repetitions. Let $\one_B$ be the column indicator and put
\[
 K=\frac{N}{L^2}\E_B[\one_B\one_B^\top],\qquad P=\one\one^\top/N .
\]
Both matrices are symmetric with nonnegative entries and row sums one. For $\tau_i=s_i^1s_i^2$,
\[
 N^{-1}\tau^\top(K-P)\tau=\E_B(q_{12,B}-q_{12})^2.
\]
Each entry of $K$ is at most $1/L$, and a nonzero off-diagonal entry has distance at most $L$. Put $w_{ij}=\beta^2 v_{ij}^{(N)}$, $\lambda=\beta^2 N^{1-\rho}$, and $d_{ij}=\lambda(P_{ij}-K_{ij})$ for $i<j$. Then $|d_{ij}|\le C(\rho) w_{ij}$ and $\sum_{i<j}|d_{ij}|\le N\lambda$. The first bound uses $N^{1-\rho}/L\le L^{-\rho}$ and the factor $1-2^{-\rho}$ in the hierarchical lower bound.

Write $F_\pm(s)$ and $F_{\rm G}(s)$ for $N^{-1}\E\log Z$ with bond variances in exponent units $w_{ij}+s d_{ij}$, $0\le s\le s_0(\rho)$, where $s_0>0$ ensures the variances remain at least $w_{ij}/2$. Gaussian integration by parts and the row sums give, for either field law,
\begin{equation}\label{eq:pressureD}
 F'(0)=\frac1{2N}\sum_{i<j}d_{ij}\E_\base(1-\tau_i\tau_j)
       =\frac{\lambda}{4}\E_\base(q_{12,B}-q_{12})^2 .
\end{equation}
Here $\E_\base$ refers to the chosen field law. The last equality uses $\sum_{i,j}(P-K)_{ij}=0$ and $1-\tau_i^2=0$. The right side is the same for every translated window. Diagonal entries contribute zero. The Gaussian pressure is concave in $s$ by \cite{PeiVar} or \cite[Lemma 1.1]{FPRT}. Joint concavity on variance segments applies here because all the interpolated variances stay positive, even though the entries of $d$ need not have the same sign. For the sign field we have
\begin{equation}\label{eq:semi}
 F_\pm''(s)\ge -\frac1{4N}\sum_{i<j}\frac{d_{ij}^2}{w_{ij}+s d_{ij}}\ge-C(\rho)\lambda .
\end{equation}
Indeed the second derivative through the bond amplitudes includes a nonnegative Gibbs variance. For each amplitude $a_{ij}=\sqrt{w_{ij}+sd_{ij}}$ the remaining term is $N^{-1} a_{ij}''a_{ij}(1-\E\langle s_i s_j\rangle^2)$ by integration by parts.

Uniformly on the segment, $|F_\pm(s)-F_{\rm G}(s)|\le C h^4$. Replace the site variables one at a time and expand $\log Z$ through degree three at zero in each field coordinate. The first three moments match and the fourth derivative in the physical coefficient is a bounded fourth cumulant of a single spin. Combining the lower tangent bound \eqref{eq:semi} for $F_\pm$ with the upper tangent bound for $F_{\rm G}$ gives
\[
 F_\pm'(0)\le F_{\rm G}'(0)+C(\rho)\lambda s+C h^4/s.
\]
For $h>0$ take $s=h^2/\sqrt\lambda$, which tends to zero under the hypothesis. Combining \eqref{eq:window} and \eqref{eq:pressureD} yields
\begin{equation}\label{eq:uniformlock}
 \E_\pm(q_{12,B}-q_{12})^2
 \le C(\rho) T L^{-(1-\rho/2)}+ C(\rho) h^2/\sqrt\lambda .
\end{equation}
For $h=0$ this follows directly from \eqref{eq:window}.

\subsection{Transferring the local tests}
We explain the two limits needed to use \eqref{edge:pinF} and \eqref{eq:restore} with a sign field. For a fixed list of bonds $D$ let $w$ be smooth with compact support, and let $\bar w$ be its translation average as in Section~\ref{sec:local}. At zero field, $\bar w(Y)$ has exponentially small tails about its mean at each fixed positive deviation. Indeed the coordinate count gives $\|\nabla\bar w\|^2\le C/N$ and $\|\nabla^2\bar w\|_{\rm op}\le C/N$. For the latter, test the Hessian on a vector and sum its squared restrictions to the translated lists. The negative log density in \eqref{eq:gauge} tilted by $\exp(t\bar w)$ has Hessian at least $\tfrac12 I$ for $|t|\le cN$. Brascamp--Lieb bounds the second derivative of the log moment generating function by $2C/N$ on that interval. Integrating twice and taking $t$ a sufficiently small signed multiple of $N$ proves the tail bound.

Relative to the zero-field joint law with independent extra signs, the density for one sample in the sign field is
\[
 \frac{\exp(h\sum_i\eta_i s_i^1)}{\langle\exp(h\sum_i\eta_i s_i)\rangle_{H=0}} .
\]
The denominator is at least one by spin reversal. Averaging the squared numerator over $\eta$ gives $(\cosh(2h))^N\le e^{2Nh^2}$. Since $h\to0$, Cauchy--Schwarz transfers the exponential tail at every fixed deviation. Boundedness gives convergence in $L^1$ to the zero-field limiting mean. Consequently translation averaging gives the factorization in \eqref{edge:pinF} after smoothing. The uniform probability ratio bound for prescribed bonds allows removal of the smoothing. This proves both the factorization and convergence of the one-sample bond density to the zero-field limit at every fixed prescription.

The preceding convergence of local laws also applies to a fixed union of $k$ disjoint lists. The gauged coordinates are tight since their magnitudes equal those of the original Gaussians. Hence, for fixed $M,\eta,k$, the first two moments of $k^{-1}\sum_j w_\eta(Y_{D_j})$ converge to the same limits as at zero field. In particular the limiting variance is at most $\Lip(w_\eta)^2/k$ by the zero-field bound. This gives \eqref{eq:restore} in the limsup in $N$, which is sufficient because the number of copies tends to infinity only afterwards.

In the even prescription \eqref{eq:parity} use only bonds. Removing the sign fields on $A_0$ changes each product of $n$ Gibbs probabilities by a factor between $e^{-2n|A_0|h}$ and $e^{2n|A_0|h}$. This costs $o(1)$ under the fixed prescription. The common Gaussian bond deletion estimate uses derivatives of Gibbs weights with fixed site fields and remains valid. Thus \eqref{eq:mixture} for physical replicas yields the zero-field even local moments, and \eqref{eq:unpin} gives the local identities. Using \eqref{eq:uniformlock} to pass to global overlaps as in Lemma~\ref{edge:GG} identifies the limit of the absolute array as $U^0$. Lemma~\ref{lem:sign} applies because the conditioning in \eqref{eq:gg} includes the signed history.

\subsection{Selecting the signs}
If $h\sqrt N$ has a finite limit, direct site replacement in the Gibbs expectation of a bounded overlap test costs $O_{n,f}(Nh^4)=o(1)$ by the same Taylor expansion as for the pressure. Derivatives through order four are bounded as in \eqref{eq:weakfield}. This proves the finite-$c$ assertion.

Suppose $h\sqrt N\to\infty$. We establish \eqref{eq:linear} for the sign field. With field coordinates $x_i$, let $S=\sum_i x_i s_i^1$ and $m_{\rm G}=\E_{\rm G}S$. In the Gaussian model $S$ is a linear function of the gauged disorder with squared gradient $N$. Applying \eqref{eq:BL} also after a linear tilt and integrating twice gives $\E_{\rm G}e^{t(S-m_{\rm G})}\le e^{Nt^2/2}$. We claim
\begin{equation}\label{eq:mgf}
 \E_\pm e^{t(S-m_{\rm G})}
 \le\exp\{Nt^2/2+CN(2h+|t|)^4\},\qquad 2h+|t|\le1 .
\end{equation}
For fixed disorder, the uncentered Gibbs moment is $Z_{h+t}(x)/Z_h(x)$, with the subscript denoting the field amplitude. Regard this positive ratio as a function $u(y)$ of one site coordinate. With $d=2h+|t|$, the first four derivatives of $\log u$ have bounds $C_j d^j$ by the spin cumulant formulas, with $C_1=1$. Consequently $|u^{(4)}(y)|\le C d^4 e^{d|y|}u(0)$. Taylor expansion through order three gives a replacement error at most $C d^4u(0)$, and the Gaussian average is at least $u(0)\E e^{-|z|}$ for standard normal $z$. Each replacement costs a factor at most $1+Cd^4$. Iterating and centering proves \eqref{eq:mgf}.

Take $t=h^2+N^{-1/2}=o(h)$ and use both signs of $t$ in \eqref{eq:mgf}. Jensen's inequality yields
\[
 \E_\pm |S-m_{\rm G}|
 \le t^{-1}\big(\log 2+Nt^2/2+CN(2h+t)^4\big)=o(Nh).
\]
Thus $\E_\pm[(S-\E_\pm S)f]=o(Nh)$ for every bounded spin test. For each site,
$\E_\eta[\eta u(\eta)]=\E_\eta u'(\eta)+O(\sup_{[-1,1]}|u'''|)$ for a fair sign $\eta$, by Taylor expansion. Apply this to $u(y)=\langle s_i^1 f(q_{12})\rangle$ as a function of the site variable $x_i=y$. The error is $O(h^3\|f\|_\infty)$. Differentiating the two Gibbs factors and summing gives
\[
 \E_\pm[Sf]=Nh\,\E_\pm[f(1+q_{12}-2q_{13})]+O(Nh^3\|f\|_\infty).
\]
Subtract the identity at $f=1$ multiplied by $\E_\pm f$ and divide by $Nh$. This gives \eqref{eq:linear} in the limit, so Lemma~\ref{lem:positive} finishes the proof of Theorem~\ref{thm:uniform}.

\paragraph{Joint sampling at bounded scaled fields.}
Formula \eqref{eq:tilt} extends to a fixed number of replicas at different field strengths $c_a/(\beta\sqrt N)$ with common disorder and a common field direction. Use the \emph{same} Gaussian vector $Y$ for every draw and probabilities proportional to $\exp(c_aY_i)$ for draw $a$. In the proof of \eqref{eq:emp} use the product of the separate normalizers in place of $D^n$. Each is at least one and the collision bound uses only $\max_a|c_a|$. For uniform fields, the direct site replacement in Section~\ref{sec:uniform} costs $O_{n,f}(\max_a|c_a|^4/N)$ since differentiation acts on at most a fixed number of bounded spin factors. This includes an overlap between a zero-field sample and a sample in a field of order $N^{-1/2}$.

\paragraph{Scope.}
Theorem~\ref{thm:uniform} leaves a fixed nonzero uniform field open. Strictly positive bond variance at every fixed distance is essential to the prescription in Section~\ref{sec:local}. A nearest-neighbor model does not provide those coordinates. The joint comparison just given assumes bounded scaled fields. We leave open the cross overlap at two different field strengths in the same direction with diverging scaled separation.

\section{Correlated disorder and the loss of large overlaps}\label{sec:chaos}
Consider two systems with the same $(\rho,T,H)$ and geometry. Give corresponding standard Gaussian bonds correlation $t_N\in[0,1]$ and corresponding site fields correlation $r_N\in[0,1]$. Take all coordinate pairs mutually independent. From the two Gibbs laws draw conditionally independent sequences $(s^a)$ and $(\tilde s^b)$, and write
\[
 C_{ab}=N^{-1}\sum_i s_i^a\tilde s_i^b,\qquad
 d_N=\beta^2 N\big[(1-t_N)+H^2(1-r_N)\big].
\]
Put $q_-=\inf\supp\mu$ and $q_+=\sup\supp\mu$. Here $\mu$ is the absolute overlap law within a single system. Earlier results on disorder chaos for mean-field models include \cite{Ch,CP,GoelChaos}. We use the geometric comparison of two families of replicas as in \cite{CP}. For bond perturbations the natural comparisons initially concern products of two spins at a bounded distance. A window converts them to a bound on the ordinary site overlap.

\begin{thm}\label{thm:chaos}
If $d_N\to\infty$, then for every $u>q_-$,
\[
 \PP(|C_{11}|>u)\longrightarrow0 .
\]
For every $u\in(q_-,q_+)$ the converse holds. In fact, if $\sup_N d_N<\infty$, then $\liminf_N\PP(|C_{11}|>u)>0$. If $d_N\to0$, the law of $C_{11}$ tends to the law of $R_{12}$.
\end{thm}

Thus when $q_-<q_+$, for instance at sufficiently low temperature, the scale in $1-t_N$ with the site fields held identical is $N^{-1}$. The assertion concerns loss of overlaps above the bottom of the support. It does not identify a constant limit below that threshold when $q_->0$.

\begin{proof}
\emph{Bounded noise.}
Represent each pair of correlated coordinates of correlation $t$ by a common Gaussian with variance $t$ plus independent Gaussians with variance $1-t$. Conditional on all the common parts, denote the corresponding base Gibbs law by $\nu$. Each copy adds a Gaussian exponent $V(s)$ of constant variance
\[
 v=\beta^2(1-t_N)\sum_{i<j} v_{ij}^{(N)}
       +\beta^2 H^2(1-r_N)N\le C(\rho) d_N.
\]
Compare two ways of sampling a pair. Use independent extra exponents for the two samples, or use identical extra exponents. In either case the density of the resulting pair, after averaging the extra Gaussians, relative to $\nu^{\otimes2}$ lies between $e^{-v}$ and $e^{8v}$. For the lower bound use Jensen's inequality as in \eqref{eq:deletion} with $a=0$. For the upper bound use $\log\nu(e^V)\ge\nu(V)$ separately for each sample. Each centered difference $V(s)-\nu(V)$ has variance at most $4v$, so the sum of the two has variance at most $16v$. The Gaussian exponential moment gives the bound. Hence the probability of any event of the pair is between $e^{-9v}$ and $e^{9v}$ times the probability with identical disorder. This proves the bounded-noise conclusions by Theorem~\ref{thm:main} and the open-set lower bound for weak convergence.

\emph{A comparison valid for either type of noise.}
Assume $d_N\to\infty$. Work along a subsequence on which either $N(1-t_N)\to\infty$ or $Nh^2(1-r_N)\to\infty$, with $h=\beta H$. Every subsequence has a further one of this kind. For two configurations $s,\tilde s$ write $q(s,\tilde s)=N^{-1}\sum_i s_i\tilde s_i$. In the field case use $Q(s,\tilde s)=q(s,\tilde s)$. In the bond case fix a dyadic $L$ and use
\[
 Q(s,\tilde s)=Q_L(s,\tilde s)=\E_B q_B(s,\tilde s)^2
   =\frac1L+\sum_{i<j}\frac{2K_{ij}}N s_i s_j\tilde s_i\tilde s_j
   \ \ge\ q(s,\tilde s)^2 ,
\]
where $K$ is the window matrix in Section~\ref{sec:uniform}. Both kernels are positive semidefinite with diagonal one, by their expansions. We show that in any joint limit all cross entries of $Q$ are equal almost surely.

In either expansion write $Q=Q_0+\sum_e a_e\chi_e(s)\chi_e(\tilde s)$ with constant $Q_0$. Let $\xi_e$ be the independent standard Gaussians private to the first system for these coordinates, and $b_e'$ their amplitudes. In the field case $a_i=1/N$, $b_i'=h\sqrt{1-r_N}$. For bonds $b_{ij}'=\beta\sqrt{(1-t_N)v_{ij}^{(N)}}$ and we include only nonzero $a_{ij}=2K_{ij}/N$. With $Q_{ab}^{\times}=Q(s^a,\tilde s^b)$ define
\[
 S=\sum_e \frac{a_e}{b_e'}\,\xi_e\chi_e(\tilde s^1).
\]
Since $\tilde s^1$ is independent of the private Gaussians, $\E S^2=\sum_e a_e^2/(b_e')^2$. This equals $1/[Nh^2(1-r_N)]$ in the field case and is at most $C_{\rho,T,L}/[N(1-t_N)]$ in the bond case. Indeed, all contributing bonds have distance at most $L$, and $\sum_{i<j}a_{ij}^2\le 2/(NL)$. Both bounds tend to zero. Integration by parts in $\xi$ gives
\[
 \tfrac12\E(Q_{11}^{\times}-Q_{21}^{\times})^2
 =\E[Q_{11}^{\times}(Q_{11}^{\times}-Q_{21}^{\times})]
 =\E[S Q_{11}^{\times}]\longrightarrow0 .
\]
The derivative acts only on the first Gibbs law and introduces the second replica of that system. Interchanging the systems handles the other index.

\emph{Passing to arbitrarily large windows.}
Take a joint subsequential limit of both internal arrays, the cross overlaps, and, for bond noise, the full arrays of $Q_L$ for every dyadic $L$. All coordinates are bounded. In the bond case take a further weak limit of the resulting joint laws of the overlap arrays and the single kernel array $Q_L$ as $L\to\infty$. Within each system,
\[
 0\le \E_\base(Q_L-q^2)=\E_\base(q_{12,B}-q_{12})^2
       \le C(\rho) T L^{-(1-\rho/2)}
\]
before either limit by translation invariance and \eqref{eq:window}. Thus the limiting positive semidefinite kernel has internal entries $R_{ab}^2$ and $\tilde R_{ab}^2$ and a common cross entry $D$ satisfying $D\ge C_{11}^2$, where $C_{11}$ now denotes its limit. In the field case the kernel has internal entries $R_{ab},\tilde R_{ab}$ and a common cross entry $D=C_{11}$.

\emph{Selecting many replicas.}
For each $b>q_-$, either internal array almost surely contains arbitrarily many labels with pairwise absolute overlap below $b$. Indeed the relation $U_{ij}\ge b$ for distinct labels, with the diagonal included, defines equivalence classes. If there are $k$ classes among the first $n$ labels, \eqref{eq:gg} and disjointness give conditional probability $k\mu([0,b))/n$ of a new class. The probability of never seeing another class is zero by divergence of the harmonic series. This argument applies to each marginal, so the two almost sure statements hold together.

Select $m$ such labels on each side. The squared norms of the two averages of their Gram vectors are at most $1/m+(1-1/m)b^\alpha$, with $\alpha=2$ for bonds and $\alpha=1$ for fields. Their inner product equals $D$. Cauchy--Schwarz, followed by $m\to\infty$ and $b\downarrow q_-$, gives $|D|\le q_-^\alpha$. In both cases $|C_{11}|\le q_-$ in every limit, as desired. If $d_N$ fails to diverge it has a bounded subsequence, to which the first part applies. This proves the converse.
\end{proof}

\paragraph{Use of AI and numerical checks.}
ChatGPT (OpenAI) was used to develop the mathematical arguments, write and revise the manuscript, and prepare and run the accompanying Python checks. The checks cover finite identities and examples. The scripts \emph{parity.py}, \emph{response.py} and \emph{threshold.py} use Python~3 and NumPy. The script \emph{boundaries.py} also uses SciPy. The proofs of the limiting statements are mathematical arguments and have not been formally verified.

\end{document}